\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,geometry,xcolor,tikz}
\DisableLigatures[-]{encoding=T1,family=lmtt}
\definecolor{ink}{RGB}{21,59,86}
\definecolor{sea}{RGB}{0,113,113}
\definecolor{clay}{RGB}{163,66,34}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={From continuous potentials to matrix multiplication},pdfauthor={Alexander Kolpakov}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\F}{\mathrm F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert #1\rVert_{\F}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\chaptermarking}[1]{\clearpage\noindent{\color{sea}\large\bfseries #1}\par
  \vspace{.4em}{\color{sea}\hrule}\medskip}
\title{\color{ink}From continuous potentials to matrix multiplication}
\author{Alexander Kolpakov --- Thanksgiving 2026}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Given a bilinear operation in unknown coordinates, can we recognize
a matrix product, recover its sizes and masks, and choose a circuit?

Starting with the voltage on three spokes, we derive three
quadratic potentials whose zeros determine all uniform rectangular
matrix factors. For independent entry masks they also recover a
weighted index graph up to a precise ambiguity at disconnected
links. We apply the recovery to tridiagonal times dense and
tridiagonal times upper triangular products.

A distance potential selects a regular simplex and gives seven
products at order two and twenty-five at order three. We construct
a thirteen-product formula for a structured order-three example.
For unrestricted measurements we prove a selection theorem for
shortest exact formulas, invert a spatial scan and show what a
logarithmic limit can lose.

At order 10,240 on Apple M5 and NVIDIA RTX A6000 GPUs, with
a block tridiagonal left matrix, we saved about 58\%, 76\% and
87\% of GPU time over dense two-strip Strassen for general, upper
triangular and tridiagonal right matrices. Against a control that
also skips forbidden paths, the first saving was 5.94\% and
3.27\%, respectively. For every dense order from 8,192 we improve
the arithmetic saving against standard Strassen trees from
24.17\% to 24.73\%. For arbitrary supports of full square blocks
of power-of-two side at least 2,048, a weighted grid saves at
least 23.24\% of arithmetic against every common depth of Strassen
with shared maps. In 72 paired rounds on RTX A6000 GPUs, the
selected grids saved 60.88\% and 57.27\% of GPU time at dense
orders 16,384 and 20,480 and 32.88\% on a block-sparse cycle of
order 32,768 against fused Strassen at its arithmetic-minimizing
depth. They won all 36 such rounds. Direct cuBLAS or direct
block paths won all 36 comparisons against the same grids.
\end{abstract}

\noindent\textbf{A small experiment to keep in mind.}
A tridiagonal three-by-three matrix times an upper triangular one has
seven left entries, six right entries and eight potentially nonzero
answers. Fourteen terms enter those answers. If each entry is replaced
by a dense two-by-two block, a stranger sees three spaces of dimensions
$28,24,32$. In Section~\ref{str:examples} we shall recover the two and
the three from the disguised operation. In Section~\ref{cir:tile}
we shall find eight of the fourteen terms that can be bought for
seven multiplications. These are different uses of the word \emph{size}.

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\bigskip
\noindent\textbf{Routes through the paper.}
For the example above follow Sections~\ref{inv:dictionary},
\ref{str:inverse} and~\ref{cir:tile}. Section~\ref{inv:mass} starts
the passage from a distribution to gates. The unrestricted problem
begins in Section~\ref{scan:selection} and the six-coordinate
construction in Sections~\ref{sec:inverse}--\ref{sec:indep}.

\medskip
\noindent\textbf{Experimental guide.}
\begin{center}\small
\begin{tabular}{@{}lr@{}}
Recovered block circuits and mask-aware comparisons & \pageref{gpu:pairs}\\
D2 and two-strip Strassen, counts and crossover & \pageref{gpu:counts}\\
Shared maps on sparse supports & \pageref{gpu:sparse}\\
Which implementation realizes the selected carrier? & \pageref{gpu:selected}\\
Device traffic and the cost model & \pageref{gpu:dram}\\
On-chip projections on the sparse cycle & \pageref{gpu:projection}\\
Dense projection and fresh-input comparisons & \pageref{gpu:prefix}\\
Accuracy and changes of basis & \pageref{sec:mean}\\
\end{tabular}
\end{center}

\chaptermarking{I \quad What is given to the inverse problem?}
\section{A mean, a product and a missing vertex}

Join three terminals at voltages $f_1,f_2,f_3$ to a center at $f_0$
by unit resistors. Each spoke carries its voltage drop in current.
A voltage is \emph{harmonic} when the net current at each interior
point is zero. Here the center takes the mean,
\[
 -3 f_0+f_1+f_2+f_3=0,
\]
the same constraint that cancels unwanted terms on one digit
in our multiplication circuit~\cite{tt}.

\begin{center}
\begin{tikzpicture}[scale=.93,thick,ink]
\coordinate (o) at (0,0);
\foreach \i/\x/\y in {1/-1.4/-.65,2/0/1,3/1.4/-.65}{
 \draw (o)--(\x,\y);
 \fill (\x,\y) circle (2.5pt) node[anchor=west,xshift=4pt] {$\i$};
}
\fill[clay] (o) circle (3pt) node[right=3pt] {$0$};
\node at (3,0) {$\longrightarrow$};
\begin{scope}[xshift=6cm]
\draw (-1.4,-.65)--(0,1)--(1.4,-.65)--cycle;
\foreach \i/\x/\y in {1/-1.4/-.65,2/0/1,3/1.4/-.65}{
 \fill (\x,\y) circle (2.5pt) node[anchor=west,xshift=4pt] {$\i$};}
\node[sea] at (0,-.1) {$1/3$};
\end{scope}
\end{tikzpicture}\\
{\small The same terminal currents. Every edge on the right has conductance $1/3$.}
\end{center}

The star and triangle have identical terminal currents. For example,
$x_1-(x_1+x_2+x_3)/3=(x_1-x_2)/3+(x_1-x_3)/3$ for terminal
data $x$. Boundary measurements alone cannot detect the center.

Keeping the center, however, turns the energy pairing of two
harmonic voltages into a sum of pointwise products,
\[
 \sum_{j=1}^3(f_j-f_0)(g_j-g_0)
 =\sum_{j=1}^3 f_jg_j-3f_0g_0 .
\]
Why pay for a fourth product? Several sums can share a point, and
the same mean constraint can cancel many terms at once. We exploit
both facts in six coordinates in Section~\ref{sec:cycle}.

\section{From the continuum to a finite network}\label{sec:resp}

For a smooth positive conductivity $\gamma$ on a smooth bounded
region $\Omega$, extend boundary voltage $f$ to a solution $u_f$
of $\nabla\cdot(\gamma\nabla u_f)=0$. The boundary response
$\Lambda_\gamma f=\gamma\partial_\nu u_f$ uses the outward normal.
Integration by parts gives~\cite{calderon}
\[
 \langle \Lambda_\gamma f,g\rangle
 =\int_\Omega \gamma\,\nabla u_f\cdot\nabla u_g .
\]
Differentiating in direction $\eta$ replaces $\gamma$ by $\eta$
in the integral. The two solution variations have zero boundary
data, so their terms vanish by harmonicity. The finite analogue
exhibits the same products directly.

Let $B$ be the terminals of a finite undirected network, $I$ its interior
and $L$ its Laplacian. An edge $uv$ of conductance $c$ contributes
$c(e_u-e_v)(e_u-e_v)^\T$. Unless otherwise stated conductances are
positive and the graph is connected. In the signed case assume that
$D=L_{II}$ is invertible. Put
\[
 H=\begin{pmatrix}I_B\\ P\end{pmatrix},\quad
 P=-D^{-1}L_{IB},\qquad
 \Lambda=L_{BB}-L_{BI}D^{-1}L_{IB}.
\]
Here $I_B$ is the identity matrix on boundary data. Multiplying out gives
$LH=(\Lambda,0)^\T$ in block notation, $H\one=\one$ and
$\Lambda=H^\T LH$. This elimination is Kron reduction \cite{kron}.
For positive conductances each row of $P$ is a probability vector by
the maximum principle. An interior maximum greater than every boundary
value would propagate along every edge to the boundary.

\paragraph{Two variations.}
Write $K,J$ for symmetric changes of edge conductances, represented
as Laplacians. Differentiating the interior equation gives
$H'[K]_I=-D^{-1}(KH)_I$, with zero boundary variation. Consequently
\begin{align}
 \Lambda'[K]&=H^\T K H,\label{eq:first}\\
 \Lambda''[K,J]&=- (KH)_I^\T D^{-1}(JH)_I
                 -(JH)_I^\T D^{-1}(KH)_I .\label{eq:second}
\end{align}
Thus the mixed derivative contains a matrix product through an interior
Green operator. In particular, it has rank at most $2|I|$. In the
bipartite example below the two summands occupy transposed blocks.

\subsection{An arbitrary product read from a passive network}

Take real $A$ of size $r\times k$ and $B'$ of size $k\times s$.
Use two terminals for every row and every column, and one interior
vertex for every inner index $h$. Choose $d$ strictly larger than
the absolute value of every entry. Join the two row terminals $i^\pm$
to $h$ with conductances $d\pm A_{ih}$ and the two column terminals
$j^\pm$ to $h$ with conductances $d\pm B'_{hj}$. All edges are passive.
Every interior vertex has the same degree $\sigma=2d(r+s)$.

\begin{proposition}\label{prop:passive}
Let $U,V$ have columns $e_{i^+}-e_{i^-}$ and $e_{j^+}-e_{j^-}$ in the
two respective terminal groups. Then
\[
                     U^\T\Lambda V=-4AB'/\sigma .
\]
In a network with no direct row-to-column edges, reading out a product
of rank $k$ this way requires at least $k$ interior vertices.
\end{proposition}
\begin{proof}
The rectangular off-diagonal block of $L_{BB}$ is zero. The Schur term
has middle factor $\sigma^{-1}I_k$. The two differences give $2A$ and
$2B'$. In the general case the same block factors through the interior,
which proves the lower bound.
\end{proof}

Replace the two data arrays by $xA,yB'$. The degree stays fixed and
the contrast is exactly bilinear in $x,y$, so the mixed derivative at
zero gives the entire answer. For example, take $d=4$ and
\[
 A=\begin{pmatrix}1&2\\3&-1\end{pmatrix},\quad
 B'=\begin{pmatrix}2&-1\\1&2\end{pmatrix}.
\]
The four measured contrasts are
$\left(\begin{smallmatrix}-1/2&-3/8\\-5/8&5/8\end{smallmatrix}\right)$.
Multiplying by $-8$ gives
$\left(\begin{smallmatrix}4&3\\5&-5\end{smallmatrix}\right)$.
This describes an exact realization. Computing that Schur complement
by ordinary elimination still asks for the original multiplication.

\section{What information is in a product?}\label{inv:dictionary}

Mix the terminal contrasts of Proposition~\ref{prop:passive}
by invertible linear maps and erase the labels. To ask what
survives, encode the output by a freely chosen test matrix $C$
of transposed shape. Then
\[
 T(A,B,C)=\tr(ABC)=\sum_{i,h,j} A_{ih}B_{hj}C_{ji}.
\]
The trace sums the diagonal. Taking $C=E_{ji}$, the matrix unit
with a one at $(j,i)$ and zeros elsewhere, reads $(AB)_{ij}$. Testing all three slots on matrix units gives
the coefficient array, or \emph{tensor}. In general a real
trilinear form describes a bilinear map into the dual of the
third slot. An input mask withholds coordinates and a test mask
selects the requested outputs. Tying two entries together imposes
a different constraint.

\paragraph{What is one multiplication?}
Take a linear form $a$ on the first input, $b$ on the second and $c$
on the test space. Their simple tensor $a\otimes b\otimes c$ takes
the value $a(A)b(B)c(C)$. For instance
\[
       (A_{11}+A_{22})(B_{11}+B_{22})(C_{11}+C_{22})
\]
tells us to compute one product and add it to both diagonal outputs.
It also introduces unwanted terms. The other gates must remove them.
A length-$r$ formula is an equality
\begin{equation}\label{inv:gates}
       T=\sum_{\ell=1}^r a_\ell\otimes b_\ell\otimes c_\ell .
\end{equation}
The least possible $r$ is its real tensor rank. It prices the bilinear
products. We will charge additions, storage and time separately. Since
each multiplication has the left input first, expanding the same
identity on compatible square blocks also works when the blocks do
not commute.

\paragraph{From a point sum to a distribution.}
In declared orthonormal coordinates, use the inner product obtained by
summing entrywise products. Its norm on arrays is the Frobenius norm.
Write the $\ell$th nonzero summand as $w_\ell u_\ell$ with
$w_\ell=\|a_\ell\|\|b_\ell\|\|c_\ell\|$ and $u_\ell$ of norm one.
A negative sign belongs to the direction. We distinguish $u$ from
$-u$. Formula~\eqref{inv:gates} says exactly
\[
      \int u\,d\mu(u)=T,\qquad
      \mu=\sum_\ell w_\ell\delta_{u_\ell},
\]
where $\delta_u$ is unit mass at $u$. Allowing any finite positive
measure on unit simple tensors with this first moment leaves the
number of products open. We seek conditions that recover a finite list.

Weights require a metric. Replacing $x$ by $100x'$ in the form
$a(x)=x$ changes its coefficient to $100$. Transporting the metric
preserves the norm, whereas declaring $x'$ a unit coordinate changes
the price. We price gates in the entrywise matrix metrics.

\paragraph{Three graphs.}
The star is a physical network. The \emph{index graph} records
a triangle for each term $A_{ih}B_{hj}C_{ji}$. A \emph{measurement
graph}, when it exists, represents a circuit's linear forms as
differences of free potentials. One measurement may feed several
gates, so the graph alone does not specify the pairings.

\section{Which index graph does the product determine?}\label{str:inverse}

The identity $(AP)B=A(PB)$ lets us move an operator between
two slots. A mask can admit a row copy while forbidding its reverse.
For a tridiagonal four-by-four $A$ and dense $B$, $E_{21}A$
copies row one into row two of a zero matrix, still tridiagonal, and
\[
                 \tr((E_{21}A)BC)=\tr(AB(CE_{21})).
\]
The reverse copy $E_{12}A$ would put $A_{23}$ in the forbidden
position $(1,3)$. Both diagonal selectors $E_{11},E_{22}$ also
pass the transfer test. We will use traces to separate one-way
copies from the reversible structure, even after independent
changes of basis in the three slots.

\subsection{Moving an operator between two slots}\label{str:transfer}

Let $T$ act on finite-dimensional real spaces $U_0,U_1,U_2$.
Quotient each slot by its kernel, for example the $x$ with
$T(x,y,z)=0$ for all $y,z$. For each slot, use its index for the columns
and the other two for the rows. Find the kernel by elimination
and record its dimension.
Each quotient injects into the bilinear forms on the other slots.
We call this property \emph{conciseness} and work with the nonzero
concise form. A zero form has no active entries.

Use cyclic subscripts modulo three. Index type $v$ is shared by slots
$v-1$ and $v$. For matrix multiplication these types are the row $i$,
the contracted index $h$ and the column $j$, in that order. For
$P\in\operatorname{End}(U_v)$ and $Q\in\operatorname{End}(U_{v-1})$ set
\begin{equation}\label{str:potential}
 D_v(P,Q)=\norm{T\circ_v P-T\circ_{v-1}Q}^2,
 \qquad E_v=\{(P,Q):D_v(P,Q)=0\}.
\end{equation}
Here $\circ_v$ denotes insertion in slot $v$. In any positive
definite metrics the zeros solve the same linear equations,
one per coefficient of $T$. Thus a distribution's first moment
suffices to compute these adjoint algebras~\cite{First}.

Transferring first one map and then another reverses their order
on the receiving slot. Thus $E_v$ is an associative algebra with unit
$(I,I)$ and multiplication
\[
           (P,Q)(P',Q')=(PP',Q'Q).
\]
The first slot action is a left action and the second a right action.
Both are faithful. For example if $P=0$, inserting $Qu$ on the other
side always gives zero, hence $Q=0$ by conciseness. On $U_v$ the
two actions from $E_v$ and $E_{v+1}$ commute. To check this, take
their operators $P,R$ on this shared slot. Inserting $PR$ in $T$
lets us transfer $P$ to its other slot and $R$ to the third slot.
There the two operations can be made in either order. Transferring
back gives $RP$, and conciseness gives equality on $U_v$. A unit
$(P,Q)$ also gives a change of variables preserving $T$, by applying
$P$ and $Q^{-1}$ in the two incident slots. Such a change commutes
with operators from the other index types on their shared slots.

\subsection{Extracting a uniform dense block}\label{str:sizes}

Write $M_{a,b,c}$ for the trilinear form $\tr(ABC)$ on matrices of
sizes $a\times b,b\times c,c\times a$. We say these sizes factor out
if $T$ is equivalent by independent invertible slot changes to
$M_{a,b,c}\otimes S$ for some trilinear form $S$. In this tensor
product the corresponding slots are grouped together. It is an
identity for all inputs in the new coordinates.

Matrix units satisfy $e_{ij}e_{k\ell}=\delta_{jk}e_{i\ell}$
and $\sum_i e_{ii}=1$. The diagonal units project onto coordinates
and $e_{ij}$ identifies the $j$th coordinate with the $i$th.
A module is a space on which the algebra acts by linear maps
respecting products and the identity. In a division algebra every nonzero
element has a two-sided inverse.

For a finite-dimensional algebra $E$, its radical
$\operatorname{rad}E$ is the largest nilpotent ideal. A fixed
product length kills all strings of its elements. The ideal
condition matters since full matrix algebras also contain
nilpotent elements. Artin--Wedderburn gives
\[
          E_v/\operatorname{rad}E_v\simeq
                  \prod_{s\in V_v} M_{d_s}(D_s)
\]
for finite-dimensional real division algebras $D_s$~\cite{Wedderburn}.
The Wedderburn--Malcev theorem gives a subalgebra of $E_v$ mapping
isomorphically onto this quotient, and any two such complements are
conjugate by a unit~\cite{Malcev}. Its separability hypothesis holds
over $\R$. We use it to multiply actual operators satisfying matrix
unit identities exactly.

\begin{theorem}[Uniform dense factors]\label{str:factor}
Let $g_v=\gcd_{s\in V_v}d_s$ for the three transfer algebras of a
nonzero concise real trilinear form. The possible uniform factors
$M_{a,b,c}$ are exactly those with $a\mid g_0$, $b\mid g_1$ and
$c\mid g_2$. The greatest common square side is $\gcd(g_0,g_1,g_2)$.
\end{theorem}
\begin{proof}
A dense row factor of size $a$ gives a unital copy of $M_a(\R)$ in
$E_0$, by left multiplication on $A$ and right multiplication on
$C$, leaving the residual coordinates alone. In a given simple
quotient block its diagonal units split the column space $D_s^{d_s}$
into $a$ summands. The unit $e_{kl}$ carries summand $l$ to summand
$k$ with inverse $e_{lk}$ there. Their dimensions over $D_s$ are
equal and sum to $d_s$. This proves the first divisibility, and
cyclic permutation proves the other two.

Conversely assume the three divisibilities. In each block at the
row type, place the same real $a\times a$ matrix down the diagonal
$d_s/a$ times. Taken across all blocks this gives a unital embedding
of $M_a(\R)$ into the quotient. The chosen complement lifts all its
matrix units to $E_0$. Make the corresponding choices for $M_b(\R)$
and $M_c(\R)$ in the other algebras. The actions commute wherever
they share a slot.

Denote the three systems of units by $e,f,g$ in cyclic order.
Consider $F_0=e_{11}U_0 f_{11}$. For any $x\in U_0$ define
$x_{ih}=e_{1i}x f_{h1}\in F_0$. Resolution of both identities gives
\[
       x=\sum_{i=1}^a\sum_{h=1}^b e_{i1} x_{ih} f_{1h}.
\]
The formula for $x_{ih}$ recovers each coefficient separately, so
this is an invertible coordinate change. The other slots similarly
have corners $F_1=f_{11}U_1g_{11}$ and $F_2=g_{11}U_2e_{11}$.
For instance, in a product of entries with contracted indices $h,h'$
move the right unit $f_{1h}$ off $x$ onto the left unit $f_{h'1}$
on $y$. Their product is $\delta_{hh'}f_{11}$. Apply the same step
at the column and row indices. With $S$ the restriction of $T$ to
the three corners, only matched entries survive and
\begin{equation}\label{str:contraction}
              T(x,y,z)=\sum_{i,h,j}S(x_{ih},y_{hj},z_{ji}).
\end{equation}
This is the claimed dense factor.
\end{proof}

Taking $a=g_0,b=g_1,c=g_2$ leaves a residual form with no further
ordinary dense factor exceeding one in any index. Otherwise successive
contractions in~\eqref{str:contraction} would multiply the two sizes
in that index, contradicting necessity. The number $d_s$ counts
coordinates over $D_s$. For a concrete check, quaternion multiplication
has four real coordinates per slot, as does $M_{2,2,2}$. In the
quaternions a transfer at the middle index has the form
$(xh)y=x(hy)$ for a quaternion $h$. To see that this exhausts the
possibilities in $P(x)y=xQ(y)$, set $x=1$ and then $y=1$.
Using the form $\operatorname{Re}(xyz)$ gives the cyclic statement.
Each quotient block thus has $d_s=1$. Also every nonzero quaternion
has an invertible multiplication map, whereas a rank-one real
two-by-two matrix induces a singular map. Both checks distinguish
the two operations.

\subsection{The graph with residual coefficients}\label{str:residuals}

Keep a separate system of real $d_s$-by-$d_s$ matrix units in
each simple factor of a complement. Give its vertex $s$ the
weight $d_s$ and the label $D_s$. For consecutive vertices
$s\in V_v,t\in V_{v+1}$ put
\[
                  F_{st}=e^{s}_{11}U_v e^{t}_{11}.
\]
The corresponding central summand of the slot has dimension
$d_s d_t\dim_{\R}F_{st}$, by the same expansion into corners.
Join $s,t$ when this is positive. For $s,t,u$ in cyclic order retain
the trilinear restriction on $F_{st},F_{tu},F_{us}$ whenever it is
nonzero. To recover $T$, sum these forms over triangles, contracting
the repeated matrix indices on each triangle as in
\eqref{str:contraction}. The edge spaces are shared by the triangles
using that edge. In particular even the full list of edge dimensions
can leave coefficients of the operation undetermined.

These data are intrinsic up to relabeling quotient factors and
compatible basis choices on the edge spaces. To see what a choice
changes, first conjugate one complement to the other. Within a
block, a full system of matrix units picks $d_s$ division-algebra
lines and identifies each with the first. Choose a generator of
the first and transport it along the units. The change between the
two resulting bases conjugates their real matrix units. These
conjugations act by tensor-preserving transformations on the two
incident slots and leave the other type actions fixed. Changing all
three systems therefore identifies all edge spaces and triangle
forms simultaneously.

\paragraph{An input with tied entries.}
Let the left variable range over symmetric $n\times n$ matrices
and the right variable over all square matrices, $n\ge2$. For the
row transfer, written in bilinear notation, the equation is
$P(A)B=L(AB)$ with $P(A)$ symmetric. Taking $A=I$ gives
$L(B)=DB$ for $D=P(I)$, hence $P(A)=DA$. Symmetry requires $DA=AD$
for every symmetric $A$. The diagonal tests force $D$ to be
diagonal. Testing $E_{ih}+E_{hi}$ then equates its $i$th and $h$th
diagonal entries. In the inner transfer the equation is
$P(A)B=AQ(B)$. The same substitution gives $Q(B)=DB$ and $P(A)=AD$,
again forcing a scalar. For a column transfer, $AQ(B)=L(AB)$ gives
$Q=L$, commuting with all left multiplications by symmetric matrices.
These generate all matrix units, since
$E_{ii}(E_{ih}+E_{hi})=E_{ih}$ for $i\ne h$. Evaluating $Q$ at $I$
then gives $Q(B)=BQ(I)$. The three algebras are consequently
$\R,\R,M_n(\R)$ up to opposite multiplication. Their vertex
weights are $1,1,n$ and their successive edge multiplicities are
$n(n+1)/2,n,n$. The residual operation is symmetric matrix times
vector and the uniform factor $M_{1,1,n}$ supplies the independent
columns. Treating $A_{ih}$ and $A_{hi}$ as independent would change
the very first transfer equation.

\subsection{Recovering independent matrix entries}\label{str:mask}

Suppose the two inputs and the requested output entries have arbitrary
zero masks, with all allowed entries independent. Draw a graph with
one layer each for $i,h,j$. The edge $ih$ denotes $A_{ih}$, $hj$
denotes $B_{hj}$ and $ji$ denotes $C_{ji}$. Write $\mathcal P$ for
the set of triples with all three edges present. The operation is
\begin{equation}\label{str:paths}
                    T=\sum_{(i,h,j)\in\mathcal P} A_{ih}B_{hj}C_{ji}.
\end{equation}
Delete edges on no triangle. Distinct remaining entries in a slot
have disjoint nonempty slice supports, so the remaining form is
concise. We now give the exact ambiguity when the edge coordinates
have been hidden.

The \emph{link} of a vertex is the bipartite graph on its neighbors,
with one edge across them for each triangle at that vertex. If its
link is disconnected, split the vertex into a copy for each component.
An incident edge has one particular neighbor, so it goes to exactly
one copy. This split changes the name of that vertex in each
neighbor's link, without disconnecting any further link. Indeed all
triangles on the fixed incident edge use the same copy. Finally call
vertices of the same type twins if they have the same neighbor sets
on both sides. Merge twins and record their class size.

\begin{theorem}[Recovery of the active pattern]\label{str:mask-theorem}
For a tensor of the form~\eqref{str:paths}, the graph with vertex
weights obtained by splitting links and merging twins is determined
up to permutations preserving the three types. Each present edge has
real multiplicity one, and each triangle of the class graph contributes
the dense contraction on its three class indices. Conversely this
weighted graph determines the concise tensor up to independent
invertible changes of slot coordinates.
\end{theorem}
\begin{proof}
Fix the row type for clarity. Regard each right coordinate $B_{hj}$
as a slice from the space of $A$ into the dual of the space of $C$.
At row $i$ this slice takes the coordinate indexed by $h$ into the
coordinate indexed by $j$ when the triangle is present. Its other
entries on that row are zero. Thus all the slice maps are direct
sums over $i$, and within a row they split once more over its link
components. For the other two types use cyclic permutation.

A pair of domain and target maps $(P,Q^{\T})$ on any component must
intertwine every slice. A nonzero slice there is one matrix unit
$e_j e_h^{\T}$. Its equation is
\[
            (Q^{\T}e_j)e_h^{\T}= e_j(e_h^{\T}P).
\]
So $Q^{\T}e_j=\alpha e_j$ and $e_h^{\T}P=\alpha e_h^{\T}$ for a
common number $\alpha$. Every coordinate belongs to an edge.
Connectivity makes $\alpha$ the same on the whole component. Its
only endomorphisms are scalars, hence it cannot be a direct sum of
two nonzero systems. The projection to one summand would give a
nonscalar endomorphism.

Two components can be isomorphic as systems of labeled slices only
if their nonzero slice labels agree. Conversely each such label is
an edge $hj$ of the opposite layer pair, and identifies the domain
and target endpoint of its matrix unit. Equality of the label sets
therefore gives an isomorphism. It is also exactly the twin condition
after splitting. In one direction identical labels give identical
neighbors. Indeed two copies at $i,i'$ incident with the same $hj$ are
connected through $j$ in the link at $h$, and through $h$ in the
link at $j$. Thus they still meet the same split $h$ and $j$.
In the other direction, common neighbor sets give common labels,
because every triple whose edges exist is present in
\eqref{str:paths}. Splitting preserves this last property. A
triangle of split edges projects to one original triangle, and at
each vertex that triangle places its two edges in the same component.

It remains to see which of these classes survive passage to the
algebra quotient. Group isomorphic components into classes.
Within a class of $d$ components the endomorphisms form
$M_d(\R)$ by the scalar calculation. Suppose a string of maps
between individual components starts and ends at one isomorphism
type and visits a different type. Its composite is zero. Otherwise,
after identifying the endpoints it is a nonzero scalar. The part
of the string leading to the other type would then have a left
inverse. The composite in the other order would be a nonzero
idempotent on that type, hence its identity, forcing an isomorphism.

Taking just the within-class diagonal blocks is consequently an
algebra homomorphism onto the product of the $M_d(\R)$. Its kernel
consists of off-class maps and is nilpotent. In a long enough chain
some isomorphism type repeats after an intervening different one.
The quotient is semisimple, so this kernel is precisely the radical.
The vertices and weights of the general construction are therefore
the stated classes and sizes. In the coordinate frame all members
of adjacent twin classes are joined, with one entry per pair. Their
corner space is one-dimensional and every triangle has coefficient
one. Expanding the classes recovers~\eqref{str:paths}, proving the
converse.
\end{proof}

For instance $a_1b_1c_1+a_2b_2c_2$ can come from two rows each
supporting one triangle, or from a single row with two components
in its link. The tensors agree exactly after naming the six entries.
Thus one cannot count an original identification across disconnected
links. Ambient dimensions can retain the number of inactive directions
discarded earlier, though their assignment to originally forbidden
or unreachable positions can also be lost.

\subsection{Computing the graph from traces}\label{str:trace}

Here is an exact procedure when the semisimple factors split over
the coefficient field. This includes rational changes of basis of
a pattern tensor over $\mathbb Q$. After removing the kernels,
solve the linear systems~\eqref{str:potential}. Write $X_1,\ldots,X_m$
for a basis of one resulting transfer algebra $E$, represented on
one incident slot by its left action. Keep each operator's partner
on the other slot. The partner action reverses products and respects
polynomials in a single operator.

\paragraph{Remove the one-way maps.}
Form $G_{kl}=\tr(X_k X_l)$. For $N$ in the radical, $NX_l$ belongs
to the same nilpotent ideal and has zero trace. In a semisimple
complement the trace pairing on a factor $M_d(\mathbb R)$ is a
positive integer times its usual pairing $(X,Y)\mapsto\tr(XY)$.
Indeed the diagonal units decompose its module into $d$ equal
corners. Identifying these by the off-diagonal units makes it a
sum of copies of the usual column representation. There is at least
one copy by faithfulness. The usual pairing is nondegenerate, as
testing against $e_{ji}$ reads the $(i,j)$ entry. Distinct quotient
factors have zero cross terms. Consequently $\ker G$ is exactly
the radical. In the introductory row example the allowed map
$E_{21}$ returns no diagonal contribution after multiplication by
any transfer, because the inverse arrow $E_{12}$ is forbidden.

\paragraph{Find and separate the class directions.}
Solve for all $Z\in E$ such that $\tr(Z[X_k,X_l])=0$ for every
basis pair, with $[X,Y]=XY-YX$. Cyclicity makes the left side
$\tr([Z,X_k]X_l)$, so this condition says that $Z$ commutes with
everything modulo the radical. Keep a basis of these solutions
modulo $\ker G$. Their number $g$ is the number of split simple
factors. Taking the actual center of $E$ before removing its
radical could force equal values at the two ends of a one-way map.

Let these center lifts be $Z_1,\ldots,Z_g$. Choose
$Z=\sum_{l=1}^g t^{l-1} Z_l$ with distinct scalars $\lambda_s$
on the $g$ classes. Each pair of classes gives a nonzero difference
polynomial of degree at most $g-1$, so testing more than
$(g-1)\binom{g}{2}$ distinct $t$ is sufficient. No hidden labels
are needed for the test. The eigenvalues on the slot are the
scalars in the quotient. In fact $Z-\lambda I$ is a unit if its
image modulo the nilpotent ideal is a unit, by lifting an inverse
and summing a finite geometric series. The converse follows by
projection to the quotient. In the faithful slot representation
an invertible matrix has its inverse in the represented unital
algebra by Cayley--Hamilton. Thus stop at $g$ distinct roots. In
rationally split data they are rational. Evaluate the polynomials
\[
                     H_s(Z)=\prod_{r\ne s}
                            \frac{Z-\lambda_r I}{\lambda_s-\lambda_r}
\]
on both incident slots with their matching representatives of $Z$.
They equal the central class projectors modulo radical. Their
possible errors as projectors do not affect the following traces.

\paragraph{Read the weights and edges.}
The rank of $[\tr(H_s(Z) X_kX_l)]_{kl}$ is $d_s^2$, since in the
quotient it is a nondegenerate pairing on the one selected factor
and zero on the others. On a slot shared by two types let $H_s,H_t$
be the corresponding class representatives there. Then
\begin{equation}\label{str:edge}
                   \tr(H_s H_t)=d_s d_t\dim_{\R}F_{st}.
\end{equation}
To see this, replace each lift by its projector in a semisimple
complement. The difference belongs to a nilpotent ideal and
commutes with the operator of the other type. Their product is
nilpotent and has zero trace. The product of the actual projectors
is a projector onto the joint class space, whose dimension was
computed in Section~\ref{str:residuals}. In the pattern case a
positive value thus gives the whole complete bipartite connection.
The full mask theorem recovers all active triangles under its
independent-entry promise. For general trilinear data, one also
needs the residual coefficients. Edge counts by themselves cannot
certify membership in the pattern model.

\paragraph{Making an edge visible on a logarithmic scale.}
For positive class weights $x_s,y_t$ let
\[
 Z(x,y)=\tr\!\left[\left(\sum_s x_s H_s\right)
                   \left(\sum_t y_t H_t\right)\right]
          =\sum_{s,t} d_s d_t\dim_{\R}F_{st}\ x_s y_t .
\]
Set $x_s=\exp(L\alpha_s)$ and $y_t=\exp(L\beta_t)$. The largest
exponential among the occupied edges bounds this expression below
up to its positive coefficient, and the sum of all coefficients
times that exponential bounds it above. Hence
\[
       \lim_{L\to\infty} L^{-1}\log Z
                 =\max_{F_{st}\ne0}(\alpha_s+\beta_t).
\]
To ask for one edge, put a one at its two proposed endpoints and
zeros elsewhere. The slope is two precisely when the edge is
present. In that case $\lim e^{-2L}Z$ gives its dimension in
\eqref{str:edge}. The slope distinguishes edges while the leading
coefficient retains their size. These observations require distinct
probes of the recovered class directions.

\subsection{Three products with different symmetries}\label{str:examples}

For dense rectangular multiplication every layer is one twin class.
If the three slot dimensions are $u,v,w$, solving
$u=ab,v=bc,w=ca$ gives $a=\sqrt{uw/v}$, $b=\sqrt{uv/w}$,
$c=\sqrt{vw/u}$. This shortcut uses the dense hypothesis. Now fix a
square order $n\ge3$ and compare three masks. Rows, contracted indices
and columns are distinguished roles. The orders of the index labels
themselves are hidden.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Inputs & Class sizes by type & Active triangles & Index permutations\\
\midrule
Dense, dense & $(n),(n),(n)$ & $n^3$ & $S_n^3$\\
Tridiagonal, dense & $1^n,1^n,(n)$ & $n(3n-2)$ & $C_2\times S_n$\\
Tridiagonal, upper & $1^n,1^n,1^n$ & $(n+1)(3n-2)/2$ & identity\\
\bottomrule
\end{tabular}
\end{center}
Here $1^n$ denotes $n$ singleton classes, and the last column counts
permutations of expanded vertices preserving roles and edges. There
are also continuous changes of basis preserving a tensor, so this
last column records a specific discrete symmetry.

\begin{center}
\begin{tikzpicture}[x=.93cm,y=.67cm]
\foreach \g/\captiontext/\paths/\sym in {0/{Dense by dense}/64/{13\,824},1/{Tridiagonal by dense}/40/48,2/{Tridiagonal by upper}/25/1}{
\begin{scope}[xshift=\g*4.95cm]
  \node[ink,font=\small\bfseries] at (1.7,1.4){\captiontext};
  \foreach \x/\var in {0/i,1.7/h,3.4/j}{\node at (\x,.55){$\var$};}
  \foreach \i in {0,...,3}{
    \foreach \j in {0,...,3}{
      \pgfmathtruncatemacro{\aok}{(\g==0)||(abs(\i-\j)<=1)}
      \pgfmathtruncatemacro{\bok}{(\g<2)||(\i<=\j)}
      \ifnum\aok=1\draw[sea,opacity=.75] (0,-\i)--(1.7,-\j);\fi
      \ifnum\bok=1\draw[clay,opacity=.75] (1.7,-\i)--(3.4,-\j);\fi
    }}
  \foreach \i in {0,...,3}{\foreach \x in {0,1.7,3.4}{\fill[ink] (\x,-\i) circle (2.3pt);}}
  \node[font=\small] at (1.7,-3.8){$\paths$ paths};
  \node[font=\small] at (1.7,-4.45){$\sym$ \ifnum\g=2 symmetry\else symmetries\fi};
\end{scope}}
\end{tikzpicture}

\parbox{.95\linewidth}{\small\emph{Order four, with every output requested.}
A path takes one green edge and one red edge. Its endpoints name
the output, so we suppress the returning test edge. Slots are held
fixed when counting permutations. Follow the bottom row in the
rightmost diagram. It can reach only columns three and four.}
\end{center}

For the tridiagonal left input the neighbors at $h$ are the rows
$i$ with $|i-h|\le1$. The degrees are $2,3,\ldots,3,2$ and sum to
$3n-2$. A dense right input lets every left edge meet all $n$
columns. With an upper triangular right input it meets $n-h+1$
columns. The degree at $h$ equals that at $n+1-h$, and the two
column counts sum to $n+1$. This gives the triangle counts in the
table. A column $j$ can be reached from row $i$ exactly when
$i\le j+1$. Thus requesting every output introduces a kernel of
dimension $(n-1)(n-2)/2$ in the upper case. For instance at $n=4$
the test at $(i,j)=(4,2)$ annihilates every product.

All links used in this comparison are connected. At an inner vertex
the link is complete bipartite on its eligible rows and columns.
At a row of the upper example all its inner neighbors meet the last
column. In a column its inner neighbors are $1,\ldots,j$, and consecutive
ones have a common eligible row. These observations also show
connectivity when every right entry is allowed. The mask theorem
therefore recovers the original active pattern. Two rows have exactly
two common inner neighbors precisely when they are consecutive. This
recovers the path on the row indices. With a dense right input the
path can be reversed and the $n$ columns can be permuted freely.
The row neighborhoods determine the inner vertices once the rows
are named. With an upper triangular right input the inner vertices
have mutually distinct right degrees, and the columns have mutually
distinct inner degrees. These degrees name both ordered sets. The
left neighborhoods then name the rows, fixing the orientation.

The trace calculation distinguishes these cases even in scrambled
coordinates. At $n=4$ the three ranks of $G$ are $(4,4,16)$ for
tridiagonal times dense and $(4,4,4)$ for tridiagonal times upper.
The first case has a single column class of weight four. The ranks
at the other types count four scalar classes each. In the second
case each of its three center quotients has four directions and
each selected trace pairing has rank one. The corresponding uniform
rectangular factors are $M_{1,1,4}$ and $M_{1,1,1}$. In contrast,
both patterns contain a dense coordinate square of side two. Take
rows $1,2$, inner indices $1,2$ and columns $2,3$. They contain no
such square of side three since distinct rows have at most two
common inner neighbors. A subproduct on selected entries and a
uniform factor of the whole operation can thus have different sizes.

\paragraph{Two tridiagonal factors.}
The output now has $|i-j|\le2$, leaving $(n-2)(n-3)$ inactive
test coordinates for $n\ge3$. Each inner link is again complete
bipartite. At a row $i$ every eligible inner index meets column
$i$, and symmetrically for a column. Thus all links are connected.
Two rows share two inner neighbors precisely when consecutive.
Recover their path, then name the inner indices by their distinct
row neighborhoods and the columns by their inner neighborhoods.
Only simultaneous reversal remains. For $n=4$ there are 26 paths,
one more than in the upper case, but both admit a 24-product
circuit by Proposition~\ref{cir:nested}.

\paragraph{A genuinely hidden block side.}
Start with three outer row, inner and column indices. Make the left
outer mask tridiagonal and the right outer mask upper triangular.
Replace every allowed entry by an unrestricted two-by-two block.
There are seven left blocks, six right blocks and eight reachable
output blocks. The active slot dimensions are consequently
$(28,24,32)$, and the fourteen outer paths give $14\cdot 2^3=112$
scalar paths. Each outer vertex now has two scalar copies with
identical neighbors. Distinct outer vertices stay distinguishable by
the preceding argument. In an unrelated basis for each slot, the
solver finds three classes in each type and each class trace pairing
has rank four. Its square root recovers the weight two. The greatest
uniform square factor is therefore two and the recovered outer order
is three. The largest dense coordinate subproduct has side four. Take both scalar copies in the side-two box of the outer pattern.
Any larger selection would touch at least three row and three
inner classes, exceeding their common neighborhoods.

More generally $k\ge3$ outer indices with full $b\times b$ blocks
and these two masks give $k$ classes of size $b$ in each layer.
Changing the right mask to dense leaves $k$ classes of size $b$ at
the row and contracted indices and one column class of weight $kb$.
If equal square blocks were used, this is consistent with $k$
column blocks of side $b$. Any partition of those columns into
the specified sizes gives the same tensor. Even dense order six
permits uniform square factors of sides $1,2,3,6$. Selecting a
particular implementation from these possibilities requires a
price for its gates or other circuit information.

\paragraph{Exact checks.}
The tests in \code{check_structure.py} relabel coordinates, apply
integer shears in all slots and give \code{structure_inverse.py}
only dimensions and coefficients. They check the recovered
triangles and weights up to permutation for all three tridiagonal
examples, hidden kernels, a hidden block size, a split link and
the tied symmetric case through order five. Fitting noisy data
would also require tolerances and conditioning estimates.

\subsection{Returning the answer in the supplied coordinates}\label{str:lift}

To recover actual coordinates for an independent mask, proceed as follows.
Keep both members of every transfer pair. For each type solve for
elements $e^s_{ij}$ of its transfer space with
\[
 e^s_{ij}e^t_{k\ell}=
 \begin{cases}e^s_{i\ell}&s=t,\ j=k,\\0&\text{otherwise},\end{cases}\qquad
 \sum_{s,i}e^s_{ii}=1,\qquad
 \sum_i e^s_{ii}-H_s(Z)\in\ker G .
\]
These are finite quadratic and linear constraints on the
coordinates in the computed basis. A complement gives a solution. For algebraic input the
existence and sample-point algorithms for real polynomial systems
give a finite method~\cite{Coste}, though potentially a very slow
one. In a known frame ordinary coordinate selectors suffice.

Choose a nonzero vector $f_{st}$ on each one-dimensional corner.
The vectors $e^s_{i1}f_{st}e^t_{1h}$ are a basis of the corresponding
edge block. Solve for input coordinates in these bases by linear
elimination. On every triangle the contraction acquires just one
scalar $\alpha_{stu}=T(f_{st},f_{tu},f_{us})$. We may rescale the
edge vectors by nonzero $r_{st}$ to make these scalars one. Solve
\[
 r_{st}r_{tu}r_{us}=\alpha_{stu}^{-1}
\]
by a linear system on $\log|r|$ and a second system modulo two on
the signs. Consistency follows from the pattern promise and the
simultaneous equivalence of corner systems proved above. A vanishing
required scalar or inconsistent scales would invalidate that model.

Write $L_A,L_B,L_C$ for the resulting maps from supplied coordinates
to entry lists, including the initial quotient maps. If the recovered
circuit produces a vector $w$ of coefficients on the test list
$L_C z$, the requested output in the original coordinates is
$L_C^\T w$, since $w^\T L_C z=(L_C^\T w)^\T z$. This last transpose
is easy to miss when the change of basis is a shear. All three maps
have a cost. Our GPU tests start with the matrices already in the
named block coordinates.

\chaptermarking{II \quad How a distribution becomes a circuit}
\section{The first concentration experiment}\label{inv:mass}

In the recovered frame of the opening example we see fourteen
outer paths. Minimizing the total mass $H=\int d\mu$ tells us
which of them can belong to a common dense subproduct.

\begin{theorem}[Minimum mass for independent masks]\label{inv:calibration}
Use the Frobenius metrics in the masked coordinates of~\eqref{str:paths}.
Write $N=|\mathcal P|>0$. Among all positive measures of unit simple
tensors with first moment $T$ the minimum mass is $N$. The directions
which can occur in a minimizer are exactly
\begin{equation}\label{inv:aligned}
       u=(xy^\T)\otimes(yz^\T)\otimes(zx^\T),
       \qquad \|x\|=\|y\|=\|z\|=1,
\end{equation}
where the Cartesian product of the three supports is contained in
$\mathcal P$. Write $v=x\otimes y\otimes z$. A measure on these
directions is a minimizer precisely when
$\int vv^\T\,d\mu=I$ on the coordinate space of the paths.
\end{theorem}
\begin{proof}
Identify coefficient matrices with linear forms using the entrywise
inner product. For unit Frobenius factors $A,B,C$,
\[
 |\tr(ABC)|\le \norm{A}\|B\|_{\rm op}\norm{C}\le1.
\]
The operator norm is the largest stretch of a unit vector, or the
largest singular value. The Frobenius norm squares and sums all
singular values before taking the square root. Since
$N=\ip{T}{T}=\int\ip{T}{u}\,d\mu\le H$, the coordinate products
already attain the bound. Equality forces $\ip{T}{u}=1$ throughout
the support by continuity. Cycle the inequality through all three
positions. Each factor has just one nonzero singular value. Substituting
unit rank-one factors into the trace leaves a product of three scalar
inner products of unit vectors. Their absolute values must all be
one, and their signs multiply to one. Absorb these signs to obtain
\eqref{inv:aligned}. Its three rectangular supports give exactly the
stated condition on the box.

Rearrange the moment equation by
\[
 E_{ih}\otimes E_{kj}\otimes E_{\ell m}
       \longmapsto e_{(i,k,\ell)}e_{(m,h,j)}^\T .
\]
Use zero entries outside the masks. This permutation of coefficients
sends $T$ to the diagonal projector of the path space and $u$ to
$vv^\T$. The desired identity follows in both directions, and tracing
it gives the mass. This is the tight frame identity, meaning that
every vector $z_0$ in the path space can be reconstructed by integrating
$v\ip{v}{z_0}$.

Finally, take any allowed $x,y,z$. Complete each to an orthonormal
basis on its coordinate support. Use all products of these bases
inside the box, and the individual coordinate vectors outside. This
orthonormal basis of the path space realizes the prescribed direction.
\end{proof}

\paragraph{A potential that makes the support discrete.}
Keep the minimum mass and maximize
\[
             Q=\iint\ip{u}{u'}^2\,d\mu(u)\,d\mu(u').
\]
By the rearrangement $\ip{u}{u'}=\ip{v}{v'}^2$ is in $[0,1]$.
Replacing its square by its first power bounds $Q$ by
$\ip{T}{T}=N$. Equality holds for the coordinate formula.
At equality, every pair of support points must be identical or
orthogonal. Indeed the gap is the integral of a continuous
nonnegative function, which must vanish on the product support.
Only finitely many mutually orthogonal vectors fit in a finite
space. Testing the moment against each one gives weight one.
Thus the complete list of maximizers consists of orthonormal
product bases of the path space, with precisely $N$ terms.
No support size was imposed. Equivalently one can minimize the
single nonnegative expression
\[
 H-N+\iint\ip{u}{u'}^2(1-\ip{u}{u'})^2\,d\mu(u)\,d\mu(u').
\]
Its zero set gives exactly the same answer.

\paragraph{Why symmetry of the answer can be misleading.}
In dense order two use $x=e_i$, $y=e_h$, and choose the two $z$'s
from an orthonormal basis depending on $i$. Every such selection
satisfies the theorem. If both bases are the coordinate basis, each
slot has four different measurement directions up to nonzero scale.
Rotate just the second basis through $\pi/4$. The counts become
$(4,8,4)$. The second slot now sees four different $z$ directions
at each $h$. Invertible transformations preserve the number of
directions. These two solutions are inequivalent even if one permits
permutations of the slots. All admissible boxes taken together
recover the paths in a named coordinate system, whereas any
particular optimizer can exhibit less symmetry.

\paragraph{Why the fastest algebra may cost more mass.}
Every atom in a minimum-mass representation weighs at most one,
by evaluating the tight frame identity on its own $v$. For a
finite such representation the price $\sum w_\ell^p$ is therefore
at least $N$ for $0<p<1$. As $p$ decreases toward zero this price
tends to the number of nonzero products of a fixed formula. The
moment constraint still permits negative contributions through
orientations. Using them to cancel unwanted terms lets us leave
the minimum-mass family. We next build a formula in which these
cancellations arise directly from averages of differences.

\section{How the triangle and tetrahedron enter}\label{inv:simplex}

The single entry $A_{ih}$ can be written $e_i^\T A e_h$.
What happens if the vectors become random and we measure a
difference instead? Suppose we know the square side $n$, perhaps
from Section~\ref{str:sizes}. Use one probability law $\rho$ on
$\R^n$ in all three index spaces. We require
\[
                    \E X=0,\qquad \E XX^\T=I_n .
\]
These conditions say that the balance point is zero and the mean
square projection in any unit direction is one. They permit a
Gaussian cloud. They also permit finitely many points, with their
probabilities still to be found.

For independent $X,Y,Z$ drawn from this law, with finite third
absolute moment, we have the identity underlying the construction
of Grochow and Moore~\cite{Grochow},
\begin{align}
 \tr(ABC)={}&\tr(A)\tr(B)\tr(C) \label{inv:rho}\\
 &+\E\big[(X^\T A(Y-X))(Y^\T B(Z-Y))(Z^\T C(X-Z))\big].\nonumber
\end{align}
To check it, take the first endpoint of each difference. Integrating
out $Y$ in $X^\T AY Y^\T BZ$ gives $X^\T ABZ$. Integrating out
$Z$ and then $X$ gives the trace. Taking all three second endpoints
subtracts the product of the traces. In every mixed choice some
independent vector occurs just once, and centering kills the term.
No quadrature nodes have been specified.

\subsection{Choosing a potential from the coefficients}

One of the forms in~\eqref{inv:rho} has coefficient norm
$\|X\|\|Y-X\|$. Multiply the three such norms and take the expectation.
Cauchy--Schwarz separates the three vertex lengths from the three
edge lengths. Independence gives $\E\|X\|^2\|Y\|^2\|Z\|^2=n^3$.
Hölder's inequality with exponents $3,3,3$ on the squared edge
lengths now gives
\[
 \E\!\left[\|X\|\|Y\|\|Z\|\ \|X-Y\|\|Y-Z\|\|Z-X\|\right]
       \le n^{3/2}\big(\E\|X-Y\|^6\big)^{1/2}.
\]
The left side is the mass contributed by the expectation before
combining any terms. This calculation suggests minimizing the
sixth moment of the distance. We can solve a little more.

\begin{theorem}[Selection of the index law]\label{inv:simplexlaws}
For every $q>4$, the minimum of $\E\|X-Y\|^q$ over centered laws
of identity covariance is
\[
                 \frac{n}{n+1}[2(n+1)]^{q/2}.
\]
The only minimizers are uniform laws on centered regular simplices,
up to an orthogonal transformation.
\end{theorem}
\begin{proof}
Let $U=\|X-Y\|^2$, $a=2(n+1)$ and $s=q/2$. We may assume finite
energy. Conditional Jensen applied to $X-Y$ at fixed $X$ gives
$\E\|X\|^q<\infty$. Expand the first two moments, using
$\E(X^\T Y)^2=n$ and centering the cross terms, to get
\[
 \E U=2n,\qquad
 \E U^2=2\E\|X\|^4+2n^2+4n
        =a\,\E U+2\operatorname{Var}(\|X\|^2).
\]
Weight each observation by $U/\E U$. In this new probability law
the mean of $U$ is at least $a$. Jensen's inequality for the strictly
convex increasing function $u^{s-1}$ yields
$\E U^s\ge2n a^{s-1}$. Equality requires $\|X\|^2=n$ almost surely.
All positive distances squared must equal $a$. The weighting allowed
zero distances to escape this condition, which is exactly where
atoms can appear.

By continuity these properties hold on the support. Any two
distinct points have inner product $-1$. The Gram matrix of any
$k$ of them is $(n+1)I_k-\one\one^\T$. Testing it on $\one$ shows
that $k\le n+1$. Spanning $\R^n$ while admitting the centering
relation needs at least $n+1$ points. At equality the Gram kernel
is the line through $\one$, so the probabilities must be equal.
Such points exist. Take the $n+1$ vectors
$\sqrt{n+1}(e_i-\one/(n+1))$ in the hyperplane $\one^\perp$.
Their covariance is the identity there. Their Gram matrix determines
them up to isometry.
\end{proof}

\paragraph{What near equality means.}
At $q=4$ the radius alone is forced, and a uniform sphere works.
At $q=6$ the exact excess $\Delta$ is
\[
 \E U^3-2na^2=\E[U(U-a)^2]+4a\operatorname{Var}(\|X\|^2).
\]
In particular the event $U\ge\eta$ and $|U-a|\ge\eta$ has probability
at most $\Delta/\eta^3$. It is hard to have many distances in the
middle. For a sequence with $\Delta\to0$, the sixth moments are
bounded, so arbitrarily little mass lies outside a sufficiently large
ball, uniformly along the sequence. Extract a weakly convergent
subsequence. The bound also makes the second moment tails uniformly
small, so the limit retains both constraints. Truncating the cost
from above and then increasing the truncation proves that the limit
minimizes the energy. It must be a simplex law. This concentration
statement concerns the sampling law. It leaves its orientation free.

\subsection{Turning the selected points into gates}

Let $x_i$ be the recovered points, $y_i=x_i/(n+1)$, and put
$b_{ij}(A)=y_i^\T A(x_j-x_i)$. Each repeated index in a cycle of
three kills one difference. The integral becomes the finite formula
\begin{equation}\label{inv:simplexgates}
 \tr(ABC)=\tr(A)\tr(B)\tr(C)+
 \sum_{\substack{i,j,k\\\text{pairwise distinct}}}
                  b_{ij}(A)b_{jk}(B)b_{ki}(C).
\end{equation}
The probabilities are already in the $y_i$. There are
$1+(n+1)n(n-1)=n^3-n+1$ products. At order two this gives seven.
At order three take
\[
  x_1=(1,1,1)^\T,\quad x_2=(1,-1,-1)^\T,\quad
  x_3=(-1,1,-1)^\T,\quad x_4=(-1,-1,1)^\T .
\]
For the cycle $(1,2,3)$ the first form is minus half the sum of
columns two and three of $A$ over all rows. The next form is
$x_2^\T B(-1,1,0)^\T/2$. The product of those two numbers is
distributed to the answer with coefficient matrix
$(x_1-x_3)y_3^\T$, since its pairing with $C$ by trace is $b_{31}(C)$.
The other 23 cycles use the same rule. The trace product adds a
multiple of the identity. This constructs all 25 gates.

Even an unequal positive integration rule on $n+1$ points satisfying
the same moment equations gives a closely related circuit. Write its
probabilities as $q_i$, now put $y_i=q_i x_i$, and stack the columns
$\sqrt{q_i}(1,x_i^\T)^\T$ in a square matrix. The rows are orthonormal,
so the columns are too. Consequently
\[
 x_i^\T x_j=\delta_{ij}/q_i-1,\qquad
 y_\ell^\T(x_j-x_i)=\delta_{\ell j}-\delta_{\ell i}.
\]
The only dependence of the $y_i$ is their zero sum, up to scaling.
One invertible map $S$ therefore takes the regular list of $y_i$'s
to this list. The pairing forces the differences to transform by
$S^{-\T}$. Thus all these rules give equivalent measurements.
The distance potential singled out a particular Euclidean geometry.

\section{Recovering the graph and the cost of measurements}\label{inv:channels}

Group the products by the measured form $b_e(B)$, absorbing
nonzero scales into the other factors. This gives
\[
                 R_B(A)=AB=\sum_e b_e(B)F_e(A).
\]
Each $F_e$ is a linear operator from the first input to the output.
We call it the current on that measurement. Its rank is the least
number of products needed there. Indeed a single product contributes
a map $A\mapsto a(A)D$ of rank at most one. Conversely take a
basis of the image of $F_e$ and write its coefficients as linear
forms on $A$. Multiplying each by $b_e(B)$ attains that rank.
In particular, the number of edges and the cost of a circuit can
be quite different.

\paragraph{Why scalar diffusion misses the saving.}
Take full $n$-by-$n$ inputs. Suppose all the currents themselves
have the form $F_e(A)=AM_e$. Their ranks are $n\rank M_e$.
The $M_e$ must span all $n^2$ matrices, by evaluating at $A=I$.
The bill is at least $n^3$. Any construction using only scalar
linear combinations of right multiplication operators stays
in this space. To save a product we need some currents with a
different action, whose surplus contributions cancel in the sum.
On a graph this freedom is concrete. If $b_e=P_v-P_u$, collecting
coefficients of the potentials gives the sum of incoming currents
minus the outgoing ones at each vertex. Adding the same operator
round an oriented cycle leaves all these differences unchanged.

\subsection{Reading a graph from the simplex}

For fixed $j$ we have
\[
                 \sum_{i\ne j} y_i(x_j-x_i)^\T=-I.
\]
This follows by centering and the covariance identity. Give one
vertex potential zero and a second the trace of $B$. Use a path
of $n$ edges between them for each $j$, integrating the differences
$-b_{ij}(B)$ in any order. The displayed sum guarantees that each
path ends at the trace. Add a direct edge reading that trace.

\begin{center}
\begin{tikzpicture}[scale=.85,thick]
\foreach \x/\n in {0/2,8/3}{
 \begin{scope}[xshift=\x cm]
 \coordinate (p) at (0,0);\coordinate (q) at (5.8,0);
 \draw[clay,line width=1.3pt] (p)--(q);
 \ifnum\n=2
   \foreach \y in {1.4,.55,-1}{
    \draw[sea](p)--(2.9,\y)--(q);\fill[sea] (2.9,\y) circle(2.5pt);}
 \else
   \foreach \y in {1.4,.55,-.55,-1.4}{
    \draw[sea](p)--(2,\y)--(3.8,\y)--(q);
    \foreach \u in {2,3.8}\fill[sea](\u,\y) circle(2.5pt);}
 \fi
 \fill[ink] (p) circle(3pt) node[left] {$0$};
 \fill[ink] (q) circle(3pt) node[right] {$\tr$};
 \node[ink] at (2.9,-2){$n=\n$};
 \end{scope}}
\end{tikzpicture}

{\small The trace is the common edge. Internal vertices store partial sums.}
\end{center}

How much of this drawing could we recover if somebody shuffled
the measurements? For each $i$ the $n$ differences $x_j-x_i$ form
a basis. The $y_i$ span, so the measurements together span dimension
$n^2$. There are $1+n(n+1)$ forms, hence just $n+1$ independent
relations. The path relations account for all of them, since each
has its own disjoint set of $n$ peripheral forms. Any linear
combination using at least two paths involves at least $2n$ such
forms. For $n\ge2$ the shortest dependencies thus identify the
common trace direction and the individual paths. They leave the
order along a path free. The $1+(n+1)(n-1)=n^2$ potentials besides
ground are independent because their differences span. At order
three we have recovered ten vertices and thirteen edges.

\begin{proposition}[Price of the simplex measurements]\label{inv:price}
For $n\ge2$ the least number of products allowing just these right
directions and arbitrary left and output forms is $n^3-n+1$.
\end{proposition}
\begin{proof}
Restrict $B$ to $u y_j^\T$ with $u\perp y_j$. Its trace vanishes.
The pairing identity above makes every measurement zero except on
path $j$, where the readings $y_i^\T u$ range over the entire
zero-sum hyperplane. The required operator is
$A\mapsto(Au)y_j^\T$. As $u$ ranges over a basis of $y_j^\perp$,
the values $Au$ can be prescribed independently. The joint span
$L_j$ of the rows of these operators has dimension $n(n-1)$.
The path currents must supply these rows. Thus each path costs at
least $n(n-1)$.

If the total equaled $(n+1)n(n-1)$, the trace current would be zero
and the row spaces on each path would form a direct sum equal to
$L_j$. Pass to the output quotient by
$W_j=\{v y_j^\T:v\in\R^n\}$. All zero-sum combinations of the
projected currents vanish, so they are equal. Their rows lie in
disjoint summands of $L_j$, forcing the common projection to be zero.
Every path current would take values in $W_j$ and depend only on
$A$ evaluated on $y_j^\perp$. Thus it would be a sum of operators
$A\mapsto D A(u y_j^\T)$ for $u$ in a basis of that hyperplane.

Group matrix entries by column and add the diagonal blocks of an
operator. For $A\mapsto DAM$ this partial trace is $(\tr M)D$,
as seen by sending one column through the map. Every term above
has $y_j^\T u=0$, so every path current has zero partial trace.
At $B=I$ we need the identity operator, whose partial trace is
$nI$. This contradiction costs one more product.
Equation~\eqref{inv:simplexgates} attains the bound.
\end{proof}

\subsection{A graph test without a proposed drawing}\label{cir:tree}

Take a shuffled list $f_1,\ldots,f_m$ of nonzero forms of rank $r$,
allowing repeats and arbitrary individual nonzero scales. A
free-potential realization means that $f_j=s_j(P_v-P_u)$ on some
edge $uv$, with $s_j\ne0$ and all potentials independent after
grounding one vertex in each component. We may join the grounds.
Thus a connected realization has $r+1$ vertices.

Choose any basis $b_1,\ldots,b_r$ of the list and write
$f_j=\sum_e c_{je}b_e$. Basis edges cannot contain a cycle, since
the signed sum around the cycle would vanish. They must give a
spanning tree. Enumerate trees whose $r$ edges bear these labels,
orient them, and apply two tests.
\begin{enumerate}
\item The support of each coefficient row must be exactly the edges
of a simple path in the tree. Record traversal signs
$\sigma_{je}=\pm1$ along it.
\item If $z_e b_e$ is the actual tree difference, we need
$c_{je}=s_j\sigma_{je}z_e$. For any reference edge $h$ in this path
propagate the ratios
\[
             \frac{z_e}{z_h}=
             \frac{c_{je}\sigma_{je}}{c_{jh}\sigma_{jh}} .
\]
Set one scale to one in each connected group of ratio constraints.
Reject any contradictory value.
\end{enumerate}
These tests suffice. Integrate the scaled basis differences from
the ground to construct the potentials. They are independent
because the differences form a basis. Recover $s_j$ from one edge
of the path and the other coefficients agree. This argument also
proves completeness of finite exhaustive rejection. Rational input
allows exact rational arithmetic. For a small failure example, take
$x,y,x+y,x+2y$. The last two forms both need the entire two-edge
path. Their ratios disagree.

One can keep this search small when the co-occurrence relation on
basis edges has many components. The paths in any one component
have connected union by successive common edges, so their union
is a subtree. Conversely independently realized subtrees can be
joined at the ground. Even with this simplification the search
can be expensive. In the structured constructions below every
component tested through order nine has rank at most four.

\subsection{A shorter order-three formula and what information it uses}\label{cir:bilr}

It would be tempting to make free voltage differences an axiom for
every algorithm. The following example explains the cost of doing
so. We give enough data to reconstruct the computation, including
its signs. Use $ij$ inside the table for the linear form $X\mapsto
X_{ij}$, with signs separating terms of a sum. Thus $-22+32$
means $-X_{22}+X_{32}$. Begin with the two cubes of $22+33$ and
$11$, using the same form on each of $A,B,C$. For each row add
$(a,b,c),(b,c,a),(c,a,b)$ in that order, where each triple means
the product of its forms in the three slots. This is the example in
Appendix A.3 of Ballard, Ikenmeyer, Landsberg and Ryder~\cite{BILR}.
\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
First term & $a$ & $b$ & $c$\\ \midrule
2  &$33$ &$-22+32$ &$22+23$\\
5  &$21+22$ &$-11-13$ &$-12$\\
8  &$-31$ &$12$ &$-22-23$\\
11 &$-13$ &$12-31-32$ &$21-31$\\
14 &$12+13-32-33$ &$31$ &$11-21+31$\\
17 &$32+33$ &$22$ &$-11-13+21+23-31-33$\\
20 &$-22-31$ &$11+13-21+31$ &$12-32-33$\\
\bottomrule
\end{tabular}
\end{center}
The cubes have indices $0,1$. There are $2+7\cdot3=23$ terms.
For a direct coefficient check form a zero array indexed by three
matrix entries. For each triple add the product of the three signed
coefficients at every choice of one entry from each form. The resulting
array has ones at $(ih,hj,ji)$ and zeros at the other 702 positions.
We give a second, inverse check below.

\paragraph{Why no drawing works.}
Write $f_{ih}$ for the coefficient on entry $(i,h)$ of a right form.
Take the quotient by right forms $2,3,6,7,10,11,16$. Reading the
table shows that they span the kernel of
$f\mapsto (f_{11},f_{13}+f_{33})$. For instance the seven forms
supply the coordinates $12,21,22,23,31,32$ and the difference of
$13$ and $33$ by elimination. Forms $0,1,5,18$ map respectively to
$(0,1),(1,0),(-1,-1),(-1,-2)$. This gives four different directions
in a plane. In a realization, quotienting by independent edge
differences identifies the endpoints of forest edges. Deleting the
unused edges then leaves a graph of rank two. It could have one
three-vertex component or two two-vertex components, apart from
isolated vertices. Either gives at most three nonparallel directions.
The four displayed directions rule this out in every basis.

\paragraph{What the right measurements alone force.}
Identify proportional right forms by their first occurrence in the
table. There are twenty. Require all twenty to be used, and allow
the other slots to vary freely. At fixed $B$ every surviving gate
contributes at most one to the rank $3\rank B$ of $R_B$. Try
\[
 B_1=\begin{pmatrix}-1&0&0\\0&0&-1\\0&0&0\end{pmatrix},\qquad
 B_2=\begin{pmatrix}0&-1&0\\1&-1&1\\1&-1&0\end{pmatrix}.
\]
The first gives just the five nonzero directions $1,3,5,15,20$
and needs six products. The second gives $0,6,10,11,17,18,19$
and needs nine. These sets are disjoint. The other eight directions
still cost at least one each. Thus $6+9+8=23$ is optimal under this
support hypothesis. The calculation does not bound a formula free
to replace the measurements.

\subsection{Recovering the pairings by continuous optimization}\label{cir:lp}

Here is an inverse that starts with more information than the bare
tensor and less than the table. Keep the twenty one-slot directions
just found. Adjoin all nine coordinate forms and the trace, deleting
duplicates. Normalize each to coprime integers and positive first
nonzero coefficient in row-major order. This leaves 24 forms
$v_i$. Discard the triples, their order, and all coupling signs.
There are now $24^3=13\,824$ ordered candidates
$d_{ijk}=v_i\otimes v_j\otimes v_k$. They include the ordinary
27-product solution. Minimize the continuous convex function
\[
          \sum_{ijk}|x_{ijk}|\quad\text{subject to}\quad
                    \sum_{ijk}x_{ijk}d_{ijk}=T_3
\]
over real coefficients, where $T_3$ is the order-three trace tensor.
Replacing each variable by a difference of two nonnegative variables
and minimizing their sum gives a linear program. Here the objective
uses the stated integer normalization. Scaling the forms to unit
norm would change the objective.

\begin{proposition}
The unique minimum recovers precisely the 23 signed gates above,
after moving the normalization signs into their coefficients.
\end{proposition}
\begin{proof}
We supply a small integer certificate so that the calculation can
be repeated without a numerical optimizer. Number the nine entries
of each slot from zero through eight in row-major order. In the
following array a three-digit string $ijk$ indexes an \emph{entry}
of the tensor $60Y$, followed by its value. Copy the value to all
cyclic rotations once, setting unlisted entries to zero.
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$000$ & $60$ & $083$ & $5$ & $152$ & $-4$ & $278$ & $5$ & $457$ & $54$\\
$001$ & $16$ & $084$ & $-2$ & $156$ & $54$ & $284$ & $-1$ & $488$ & $-3$\\
$002$ & $-27$ & $087$ & $1$ & $157$ & $-6$ & $286$ & $48$ & $566$ & $6$\\
$006$ & $-28$ & $088$ & $-4$ & $163$ & $-22$ & $367$ & $-1$ & $568$ & $6$\\
$008$ & $-16$ & $136$ & $-1$ & $183$ & $-10$ & $375$ & $6$ & $576$ & $-6$\\
$013$ & $54$ & $142$ & $6$ & $237$ & $-15$ & $378$ & $-6$ & $578$ & $-6$\\
$016$ & $5$ & $143$ & $54$ & $265$ & $2$ & $444$ & $54$ & $587$ & $54$\\
$026$ & $44$ & $144$ & $-6$ & $266$ & $-11$ & $446$ & $-6$ & $678$ & $2$\\
$067$ & $1$ & $146$ & $6$ & $273$ & $49$ & $448$ & $-6$ & $888$ & $33$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the entire finite check can be made by these operations.
\begin{enumerate}
\item Sum the entries of $60Y$ on the 27 trace positions. The sum
is $1\,380$.
\item For each ordered triple of forms sum
$(60Y)_{abc}(v_i)_a(v_j)_b(v_k)_c$ over the nonzero entries of
$60Y$. There are 23 scores of absolute value 60. The largest
remaining absolute score is 54.
\item Start a length-729 zero vector and an empty row list. For each
score of magnitude 60 add its sign times the flattened candidate
to the vector and append that candidate to the list. The vector
has the 27 unit entries of $T_3$ and zeros elsewhere. Eliminate
each row against the previous pivot rows, dividing by its first
nonzero coefficient. All 23 rows give pivots.
\end{enumerate}
Now $23=\ip{Y}{T_3}=\sum x_{ijk}\ip{Y}{d_{ijk}}\le\sum|x_{ijk}|$.
The signed construction attains equality. The strict gap excludes
every other column and independence fixes the remaining coefficients.
Moreover, excess at most $\delta$ permits at most $10\delta$ of
absolute coefficient sum off the selected support.
\end{proof}

The known solution supplied the twenty directions. The certificate
recovers the pairings conditional on that choice.

\section{Choosing which blocks to multiply}\label{cir:tile}

Given the recovered graph and a library of formulas, when should
we use a two-by-two block instead of a three-by-three block? For now
each product costs one, whether its inputs are scalars or square
matrices of a fixed side.

\subsection{An exact rule for a given library}

In a recovered coordinate pattern, a cube of side $s$ is a set
$U\times V\times W\subseteq\mathcal P$ with $s$ indices on each
axis. Theorem~\ref{inv:calibration} identifies exactly these boxes
through the supports of minimum-mass directions. With every output
requested we can enumerate them simply by intersecting the row
neighborhoods of $h\in V$ and then the column neighborhoods of
the same $h$'s. For a restricted output also check $W\times U$
in the test mask.

Give a candidate circuit $K$ on this cube price $C(K)$. It saves
$s^3-C(K)$ relative to the individual paths. Require that no path
be purchased twice. This permits two circuits to read the same
input or add into the same output. For a remaining path set $P$
and any $p_0\in P$, its optimal bill is
\[
 F(P)=\min\left\{1+F(P\setminus\{p_0\}),\
    \min_{\substack{(Q,K)\\p_0\in Q\subseteq P}}
                        \big[C(K)+F(P\setminus Q)\big]\right\},
 \qquad F(\varnothing)=0 .
\]
The alternatives are exhaustive by inspecting who pays for $p_0$.
Recording the minimizing choices returns the block sizes and the
algorithm in the recovered labels. This finite search can take
exponential time. The additive price assumes separately evaluated
circuits. Sharing intermediates across tiles can change the answer.

For dense order three any two side-two cubes intersect, since two
two-element subsets of a three-element set meet in each axis.
With classical terms and Strassen alone the best bill is 26.
Add the previous order-three circuit and the optimizer chooses
the full cube at 23. The simplex rule alone on that cube gives 25.
The data in the three slots stayed fixed. The choice of gates
changed with the library.

\subsection{A complete thirteen-product calculation}

Let $A$ be tridiagonal and $B$ upper triangular at order three.
The inner indices $1,2,3$ contribute $2\cdot3,3\cdot2,2\cdot1$
terms. A dense patch has rows and inner indices $1,2$ and columns
$2,3$. Write its two blocks as
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}=
 \begin{pmatrix}A_{11}&A_{12}\\A_{21}&A_{22}\end{pmatrix},
 \qquad
 \begin{pmatrix}e&f\\g&h\end{pmatrix}=
 \begin{pmatrix}B_{12}&B_{13}\\B_{22}&B_{23}\end{pmatrix}.
\]
Here $h$ is a local entry. Use Strassen's seven products~\cite{strassen}
in the following convention,
\[
 \begin{array}{lll}
 p_1=(a+d)(e+h), & p_2=(c+d)e, & p_3=a(f-h),\\
 p_4=d(g-e), & p_5=(a+b)h, & p_6=(c-a)(e+f),\\
 p_7=(b-d)(g+h). &&
 \end{array}
\]
Then
\[
 L=\begin{pmatrix}
 p_1+p_4-p_5+p_7 &p_3+p_5\\
 p_2+p_4 &p_1-p_2+p_3+p_6
 \end{pmatrix}
 =
 \begin{pmatrix}ae+bg&af+bh\\ce+dg&cf+dh\end{pmatrix}.
\]
For instance in the top left entry the mixed terms $ah,de,dh,bh,dg$
cancel, leaving exactly $ae+bg$. Six further products give
\[
 AB=\begin{pmatrix}
 A_{11}B_{11}& L_{11}& L_{12}\\
 A_{21}B_{11}& L_{21}& L_{22}+A_{23}B_{33}\\
 0&A_{32}B_{22}&A_{32}B_{23}+A_{33}B_{33}
 \end{pmatrix}.
\]
The structural zero at $(3,1)$ costs nothing. The entry $(2,3)$
receives contributions both from the dense patch and from its
complement. For a numerical check put ones in every allowed entry.
Then $(p_1,\ldots,p_7)=(4,2,0,0,2,0,0)$ and the rows of the answer
are $(1,2,2),(1,2,3),(0,1,2)$. All displays remain identities with
the entries replaced by equal-sized square blocks. In the opening
example they give thirteen products of two-by-two blocks. Expanding
each of those by the same seven-product rule would give 91 scalar
products, compared with the 112 scalar paths. Stopping early is
a legitimate implementation choice.

\subsection{How many substitutions fit the recovered graph?}\label{cir:packing}

Let $A$ be tridiagonal at outer order $q\ge3$. Write $J_h$ for the
columns present in row $h$ of $B$ and $d_h$ for the number of
nonzero blocks allowed in column $h$ of $A$. Thus $d_1=d_q=2$ and
the other $d_h$ are three. With every output requested there are
$N=\sum_h d_h|J_h|$ paths. A path is one multiply before any
substitutions. Let $M$ be the maximum number of path-disjoint
side-two cubes. The shortest bill in our library of single paths
and independent seven-product substitutions is $N-M$.

\begin{proposition}\label{cir:nested}
For nested rows $J_1\supseteq J_2\supseteq\cdots\supseteq J_q$ one has
\[
 M=\sum_{v\ {\rm even}}\left\lfloor |J_v|/2\right\rfloor .
\]
In particular the following counts hold. The last line, with a
tridiagonal right factor as well, does not require nesting.
\[
\begin{array}{lccc}
 B & N & \text{Candidate cubes} & M\\ \hline
 \text{General}&q(3q-2)&(q-1)\binom q2&\lfloor q/2\rfloor^2\\
 \text{Upper triangular}&(q+1)(3q-2)/2&\binom q3&\binom{\lceil q/2\rceil}2\\
 \text{Tridiagonal}&9q-10&q-1&\lfloor q/2\rfloor
\end{array}
\]
\end{proposition}
\begin{proof}
Distinct inner indices $s<t$ have common rows
$[t-1,s+1]\cap[1,q]$. Two common rows require $t=s+1$ and then
the rows themselves are $s,s+1$. Three inner indices have at most
one common row. Hence a cube has just one choice left, a pair of
columns in $J_s\cap J_{s+1}$. For general and upper triangular
right factors, summing the numbers of pairs gives the first two
candidate counts.

Every adjacent pair contains a unique even $v$. A cube charged
to $v$ uses two paths $(v,v,j)$, with distinct $j\in J_v$.
This gives the upper bound for arbitrary rows. For nested rows
take $(v-1,v)$ for every even $v$ and pair off the columns of
$J_v$. These cubes attain every bound simultaneously. In the
upper case sum $\lfloor(q-2i+1)/2\rfloor$ over
$1\le i\le\lfloor q/2\rfloor$.

For two tridiagonal factors, $N=\sum_h d_h^2=9q-10$.
The column pair must be $s,s+1$. Consecutive cubes share the
diagonal path at their common endpoint. Alternating cubes are
disjoint and attain $\lfloor q/2\rfloor$.
\end{proof}

For a general right mask there is a small state description even
when nesting fails. At pair $s,s+1$ select an even subset $S_s$ of
$J_s\cap J_{s+1}$ and pair its members arbitrarily. The only
conflict across pairs is $S_s\cap S_{s-1}\ne\varnothing$, since
only neighboring pairs share a possible row and inner index.
Starting with $f_0(\varnothing)=0$, take
\[
 f_s(S)=|S|/2+\max_{R\cap S=\varnothing} f_{s-1}(R).
\]
Maximizing the last row gives $M$. This can take exponentially
many states in the width of a common neighborhood. It also gives
an independent check on the three closed formulas.

\subsection{Trading one product for accuracy and storage}\label{cir:trade}

How many of the available cubes should we use? Let $D$ count the
reachable output blocks. Give each gate the squared weight
$\|a\|^2\|b\|^2\|c\|^2$ from Section~\ref{inv:dictionary}, and
write $\Phi$ for the sum. In Section~\ref{sec:weights} this quantity
will measure sensitivity to independent errors in the products.
All norms here use ordinary block coordinates.

\begin{proposition}\label{cir:frontier}
Use $m\le M$ independent seven-product formulas on path-disjoint
cubes, evaluating the other paths separately. For $N-m$ gates
the least attainable $\Phi$ in this model is $N+128m/9$.
The signed stencil has $\Phi=N+24m$ and needs $N-D+14m$ block
additions if each input form is evaluated separately and each
destination accumulated once.
\end{proposition}
\begin{proof}
A coordinate product has squared weight one. Eight of these leave
the list for each substitution. Each real seven-term formula on
the cube contributes at least $200/9$ by~\cite{xie}. The regular
triangle in~\eqref{inv:simplexgates} attains it, since
$8+6(8/(3\sqrt3))^2=200/9$. Extending its forms by zero preserves
their norms. Contributions add even if two cubes read the same
entry. For the signed stencil the contribution is $8+6\cdot4=32$.
It makes ten input additions and sends twelve contributions to
outputs in place of eight. Summing a nonempty list uses one
addition fewer than its length. The set of nonempty destinations
stays fixed, giving the extra fourteen.
\end{proof}

For a coefficient budget $P\ge N$ the largest affordable number
of substitutions is therefore
$\min(M,\lfloor9(P-N)/128\rfloor)$ with triangles and
$\min(M,\lfloor(P-N)/24\rfloor)$ with signed forms. Every
intermediate count is realized by a subset of a maximum packing.
For instance, at $N=14$ a budget of 30 admits thirteen products
with the triangle ($\Phi=254/9$), while the signed thirteen
would cost 38. A bound on $\Phi$ is a choice of model. It gives
no deterministic floating-point error guarantee.

For classical side-$k$ leaves a signed substitution saves
$k^2(2k-1)-14k^2=k^2(2k-15)$ scalar operations, counting a
multiply and an addition separately. The saving starts at $k=8$.
In a materialized batch it also removes three FP32 tiles, or
$12k^2$ bytes. At $k=1,024$ this is 12 MiB per substitution.
The measured crossover can be much later because the saved
products and the extra additions use the machine differently.

\paragraph{General times general.}
At order three the full cube permits two further choices.
The following prices use the actual gate lists in
Sections~\ref{inv:simplex} and~\ref{cir:bilr}. The addition column
counts signed sums before any sharing, with scales charged separately.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Circuit & Products & Block additions & $\Phi$\\\midrule
Individual paths & 27&18&27\\
One signed cube and remainder & 26&32&51\\
Regular tetrahedron &25&382&108\\
Signed dictionary solution &23&92&201\\
\bottomrule
\end{tabular}
\end{center}
Indeed, for $r$ gates the total count of nonzero coefficients in
the three slots minus $2r+9$ gives the additions. Each tetrahedral
slot has $3+24\cdot6=147$ entries and each dictionary slot has 49.
The tetrahedron contributes $27+24(3/2)^3=108$ to $\Phi$.
For the dictionary sum the products of the three support sizes
in each term. Thus the shorter dense circuit also takes fewer
additions than the tetrahedron, but has a larger squared weight.
Sections~\ref{gpu:pairs} and~\ref{gpu:structured} compare both
circuits with Strassen and then time them together.

\paragraph{Making the price continuous.}
For the displayed stencil $p_1$ has three forms of norm $\sqrt2$
including its output coefficients. Each remaining gate has two
forms of norm $\sqrt2$ and one of norm one. With separated prices
the total becomes
\[
 N+m\big[(2\sqrt2)^p+6\,2^p-8\big].
\]
The bracket increases strictly from $-1$ and crosses zero at
$p\simeq0.17947835$. Below that value the continuous price selects
a largest packing, above it the empty one, and at equality all
packings tie. An orthogonally placed regular triangle in
\eqref{inv:simplexgates} has $\|y_i\|=\sqrt2/3$ and
$\|x_j-x_i\|=\sqrt6$. Its six peripheral weights are
$(\sqrt2\sqrt6/3)^3=8/(3\sqrt3)$. Replacing the six weights of
two by these gives a crossing at $p\simeq0.2546409$. At smaller
positive powers even the fourteen-term minimum-mass face is
strictly beaten by this thirteen-term witness. The main timing sweep uses the signed stencil. A separate
comparison changes only the seven gates on the selected cube.
Neither threshold is a prediction of elapsed time.

\subsection{A measurement graph including the leftover reads}

Use $a,b,c,d$ now for the four row-major entries of a local right
block. Ground one terminal and give four others potentials
\[
              t=a+d,\qquad u=a,\qquad v=a+b,\qquad w=a-c .
\]
They are free because $(a,b,c,d)=(u,v-u,u-w,t-u)$. The following
differences supply all the right forms of the seven gates as
well as every coordinate that the uncovered paths might request.
\[
\begin{array}{c|ccccccccc}
 \text{Form}&a+d&a&d&b-d&c-a&a+b&c+d&b&c\\ \hline
 \text{Edge}&t-0&u-0&t-u&v-t&0-w&v-0&t-w&v-u&u-w
\end{array}
\]
This is the complete graph on five vertices with edge $vw$ deleted.
Retain only the edges used. The left stencil has the same directions.
On the output coefficients interchange the two off-diagonal entries.
The chosen packing uses disjoint right and output blocks. Left blocks
can repeat, in which case we must reuse their potentials. After this
identification all distinct blocks in each slot are disjoint. Join
their graphs at the common ground and give every remaining coordinate
its own edge to ground.

Applying the independent reconstruction of Section~\ref{cir:tree}
to the order-three gate lists gives the following pairs of counts.
In each pair the ground counts as a vertex and a repeated direction
counts as just one edge.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Inputs & Left $(V,E)$ & Right $(V,E)$ & Output $(V,E)$\\\midrule
Tridiagonal, dense & $(8,12)$ & $(10,13)$ & $(10,13)$\\
Tridiagonal, upper & $(8,11)$ & $(7,10)$ & $(9,11)$\\
\bottomrule
\end{tabular}
\end{center}
Even the left edge count changes with the right mask. Use columns two and three for the tile in both masks, and look at $A_{12}$. In the dense case an uncovered product can ask for
$A_{12}B_{21}$, so we must also read $A_{12}$ by itself. With
upper $B$ that path disappears. The original left index graph
alone cannot tell us about this extra read.

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{Following one gate all the way back.}
Take $p_3=a(f-h)$ in the thirteen-product example.
On the right block the local names $a,b,c,d$ of the graph stand for
$e,f,g,h$ of the multiplication. Thus $v-t=f-h$. The left input
reads its $u-0=a$. In the test matrix for the two-by-two output,
write $z_{rs}$ for the coefficient of $L_{rs}$. The two positive
occurrences of $p_3$ in $L$ give $z_{12}+z_{22}$. After the
off-diagonal swap that is the output edge $t-w$. The three edge
labels, in their respective graphs, specify this whole gate,
including both destinations. A drawing of the three graphs without
the coupling would also allow us to send $p_3$ to the wrong outputs.

\begin{center}
\begin{tikzpicture}[thick,scale=1.06]
\foreach \x/\titletext/\start/\finish/\formula in
 {0/Left/o/u/{a},4.5/Right/t/v/{f-h},9/Output/w/t/{z_{12}+z_{22}}}{
\begin{scope}[xshift=\x cm]
 \coordinate (o) at (0,0);\coordinate (t) at (3,0);
 \coordinate (u) at (1.5,0.72);\coordinate (v) at (1.5,2.05);
 \coordinate (w) at (1.5,-1.25);
 \foreach \s/\e in {o/t,o/u,o/v,o/w,t/u,t/v,t/w,u/v,u/w}{
   \draw[ink!30] (\s)--(\e);}
 \draw[clay,->,line width=1.7pt,shorten >=3pt] (\start)--(\finish);
 \foreach \n/\lab/\pos in {o/0/left,t/t/right,u/u/right,v/v/above,w/w/below}{
  \fill[ink] (\n) circle(2.3pt) node[\pos=1pt] {$\lab$};}
 \node[ink,font=\small\bfseries] at (1.5,3.1) {\titletext};
 \node at (1.5,-2.35) {$\formula$};
\end{scope}}
\end{tikzpicture}

\parbox{.92\linewidth}{\small Each panel shows all available differences
in a local block. Some edges can be unused. The arrow points to
the potential taken with positive sign. An intersection without
a dot is just a crossing.}
\end{center}
\end{minipage}

\begin{center}
\begin{tikzpicture}[x=.355cm,y=-.355cm]
\foreach \shift/\mask/\titletext/\cost in
 {0/0/General/{280\to255},13/1/Upper/{154\to144},26/2/Tridiagonal/{80\to75}}{
\begin{scope}[shift={(\shift,0)}]
 \node[ink,font=\small\bfseries] at (5,-1.25) {\titletext};
 \foreach \i in {0,...,9}{
  \foreach \j in {0,...,9}{
   \pgfmathtruncatemacro{\present}{(\mask==0)||((\mask==1)&&(\i<=\j))||((\mask==2)&&(abs(\i-\j)<=1))}
   \ifnum\present=1
    \fill[sea!30] (\j,\i) rectangle ++(1,1);
   \fi}}
 \draw[thin,ink!25] (0,0) grid[step=.355cm] (10,10);
 \foreach \i in {0,2,4,6,8}{
  \foreach \j in {0,2,4,6,8}{
   \pgfmathtruncatemacro{\takeit}{(\mask==0)||((\mask==1)&&(\j>=\i+2))||((\mask==2)&&(\i==\j))}
   \ifnum\takeit=1
    \pgfmathtruncatemacro{\colstart}{\j-(\mask==1)}
    \draw[clay,line width=.85pt] (\colstart+.06,\i+.06) rectangle ++(1.88,1.88);
   \fi}}
 \node[ink] at (5,11.45) {$\cost$};
\end{scope}}
\end{tikzpicture}

{\small Placements in Section~\ref{gpu:pairs} at outer order ten.
Shading marks available blocks $B_{hj}$. Each outline uses seven
gates, with the two row indices also indexing both axes of the
left block. Counts below give block products before and after substitution.}
\end{center}

In the middle panel the first two rows have nine columns in
common. We take columns $2,3$ through $8,9$ in pairs and leave
column ten unpaired. Even the fully tiled first panel has
leftover paths. For example, $A_{23}B_{31}$ crosses a row-pair
boundary and must be evaluated separately.

\chaptermarking{III \quad What if we impose no list of measurements?}

Allow the support to move over all products of
Section~\ref{inv:dictionary}. Three observations give different
information. The first moment $T$ determines structural sizes.
The mass in a moving ball determines the individual products.
Integrating a power of those readings gives just one number,
whose ability to select products depends on the scale.

Weak convergence on a compact set means convergence of
integrals against every continuous function. Positive measures with a common mass bound on a compact
set have weakly convergent subsequences. One can see the compactness
by taking limits on a countable dense set of continuous test
functions, then extending the bounded positive functional by
continuity and using the representation theorem for measures.
A weak limit can merge two atoms or lose one whose mass tends to
zero. Both effects matter when counting terms.

A semialgebraic set is specified by finitely many polynomial sign
conditions and Boolean operations. We use two standard facts from
real algebraic geometry~\cite{Coste}. Projection preserves this
class, so one may quantify over unknown coordinates. A positive
one-variable semialgebraic function near $0^+$ is bounded below by
a positive constant times a power of its argument. Its graph there
has finitely many algebraic branches with power-law leading terms.
This last fact rules out errors as small as $\exp(-1/x)$ with only
polynomially growing coefficients. It will be the step which allows
the continuum calculation to distinguish exact rank from a limit
of cheaper approximations.

\section{Choosing products with a continuous functional}\label{scan:selection}

Let $0\ne T\in V=V_1\otimes V_2\otimes V_3$ with real Euclidean
factors and $D=\dim V$. On the compact set $X$ of oriented unit
simple tensors, seek a finite positive measure $\mu$ with
\begin{equation}\label{scan:moment}
                 \int_X u\,d\mu(u)=T,\qquad H=\mu(X).
\end{equation}
As in Section~\ref{inv:dictionary}, mass $w$ at
$a\otimes b\otimes c$ gives a gate with output coefficient $wc$.

A ball centered at $x\in V$ sees the mass $\mu(B_s(x))$ within distance $s$. Define
\[
 E_{p,s}(\mu)=\frac1{|B_s|}\int_V \mu(B_s(x))^p\,dx,\qquad 0<p<1 .
\]
One atom costs $w^p$ at every radius. Two atoms cost the sum of their prices when their balls are disjoint. Where the balls overlap, the integrand takes the power of their combined mass.

\begin{lemma}\label{scan:atoms}
At fixed $p,s$, a minimum under \eqref{scan:moment} exists. Every minimizer consists of at most $D$ atoms.
\end{lemma}
\begin{proof}
The inequality $z^p\ge H^{p-1}z$ on $[0,H]$ gives $E_{p,s}\ge H^p$. Measures on compact $X$ with bounded mass are weakly compact. Under weak convergence the ball masses converge for almost every $x$, since Fubini gives zero mass to almost every translated sphere for the limit measure. Dominated convergence gives continuity of the scan. Ball averages distinguish measures. Indeed integrating a monomial $x^\alpha$ against the normalized ball field yields the corresponding measure moment plus a combination of lower moments, by translating the ball. Induction therefore recovers all polynomial moments, which determine the measure on $X$. Strict concavity of $z^p$ gives strict concavity of the scan. If $D+1$ disjoint sets carry positive mass, their first moments are dependent. Rescale their restrictions by $1\pm\delta c_i$ along a nonzero dependence, with $\delta>0$ small. The two resulting measures are distinct, positive and feasible, and average to $\mu$. Strict concavity excludes such a minimizer.
\end{proof}

Let $R$ be the real tensor rank of $T$, and $H_*$ the least mass of a length-$R$ formula. The latter minimum is attained by compactness after bounding the mass by that of one such formula. A vanishing weight or coalescence in the limit would give a shorter formula. We can select both quantities without putting either into the functional. Set
\begin{equation}\label{scan:multiscale}
 \mathcal G_p(\mu)=\sqrt p\,H+\mathcal A_p(\mu),\qquad
 1+\mathcal A_p(\mu)=
 \left(\int_0^1\frac{p\,t^{p-1}\,dt}{1+E_{p,pt}(\mu)}\right)^{-1}.
\end{equation}
The largest radius is $p$, and a fraction $a^p$ of the scans use radii at most $pa$ for $0<a<1$. The shift by one makes the reciprocal integrable even for diffuse measures. The mass term places a price on diverging coefficients. The
relative scales are deliberate. One extra separated atom costs
asymptotically one, while a bounded change of mass costs order
$\sqrt p$. At fixed count the ordinary expansion
$w^p=1+p\log w+O(p^2)$ for fixed $w>0$ acts at a still smaller
scale. The proof has to show that a minimizer cannot defeat this
ordering by moving or splitting its atoms as $p$ changes.

\begin{theorem}\label{scan:select}
For all sufficiently small $p>0$, every global minimizer of \eqref{scan:multiscale} under \eqref{scan:moment} has exactly $R$ atoms, and its mass tends to $H_*$. If $L_*$ is the least $\sum_{i=1}^R\log w_i$ among the mass-$H_*$ shortest formulas, then
\[
             \min\mathcal G_p=R+\sqrt p\,H_*+pL_*+o(p).
\]
Every weak limit attains these three successive optima. The threshold for $p$ can depend on $T$.
\end{theorem}

\begin{proof}
Write $d\nu_p(t)=pt^{p-1}dt$. The harmonic mean of positive $f$ under this probability is $\inf_{\int h\,d\nu_p=1}\int h^2 f\,d\nu_p$, by Cauchy--Schwarz. It is concave and increases strictly if $f$ increases on a set of positive probability and decreases nowhere. The arguments of Lemma~\ref{scan:atoms} give strict concavity, existence and the same support bound for \eqref{scan:multiscale}, using dominated convergence on the reciprocal integral. At a minimizer,
\[
 H^p\le E_{p,s}\le\sum_i w_i^p\le D^{1-p}H^p.
\]
For any $b\le E_{p,pt}$ at every scale the reciprocal formula gives
\begin{equation}\label{scan:excess}
 \mathcal A_p-b=(1+\mathcal A_p)\int_0^1
              \frac{E_{p,pt}-b}{1+E_{p,pt}}\,d\nu_p(t).
\end{equation}

We use two consequences of semialgebraicity \cite{Coste}. First, the distance from $T$ to sums of at most $R-1$ terms with total mass at most $H$ is at least $c(1+H)^{-K}$ for some $c,K>0$. Second, for $R$ weights in a fixed compact subinterval of $(0,\infty)$, a tuple with moment error $q$ can be corrected to an exact tuple by moving the points and weights by $O(q^\theta)$ as $q\to0$, for some $\theta>0$. For both statements the unit-factor, weight and moment constraints are polynomial, and projection and compact minimization preserve semialgebraicity. The first distance is positive by compactness and the definition of $R$. A positive semialgebraic function near $x=0^+$ has a lower bound $c'x^K$ there. Apply this with $x=(1+H)^{-1}$. For the second statement minimize the moment error on the compact set of tuples at distance at least $x$ from the exact fiber. The same power bound, inverted, gives the assertion. One may enlarge the compact tuple box to contain limiting exact tuples.

\emph{Bounding the mass.} A fixed shortest formula gives an upper bound $R+\sqrt p\,H_*+O(p)$, so initially $H=O(p^{-1/2})$. At radius $s$ connect any two atoms whose open scanning balls overlap. Each connected group has diameter at most $2Ds$. Distinct groups have disjoint fields almost everywhere, and a group of mass $M$ costs at least $M^p$. Choose fixed $L>1$ so large that $p^L H=o(p^{K/2})$. At every $s\le p^L$, at least $R$ groups have mass at least $c'p^{K/2}$, for sufficiently small fixed $c'>0$. Otherwise collapsing the large groups onto representatives and dropping the small ones would change the moment by at most $2DsH+Dc'p^{K/2}$, contradicting the distance bound. These scales cost at least $R-O(p|\log p|)$ and have probability $p^{p(L-1)}=1-O(p|\log p|)$. The uniform upper bound on the scans yields the same lower estimate for $\mathcal A_p$ by the reciprocal formula. Thus $H\le H_*+O(\sqrt p\,|\log p|)$.

\emph{Excluding extra atoms.} With $H$ bounded, at scale $p$ the $R$ heaviest groups have masses $M_j$ bounded below independently of $p$, by the same distance argument. The remaining total mass $\tau$ tends to zero. Indeed all smaller scales refine this partition and cost at least $b+\tau^p$, with $b=\sum_{j=1}^R M_j^p\to R$. Take a heaviest atom as anchor within each main group, and write $d_i$ for the distance of atom $i$ to its anchor. Dropping the tail and moving the group masses onto their anchors incurs moment error at most $q=\tau+\sum_{\rm main}w_i d_i\to0$.

We claim $\mathcal A_p\ge b+c_0q^p$ for a fixed $c_0>0$. At $s<d_i/(2D)$ the atom and its anchor are in separate groups, each of mass at least $w_i$. The increase in the group bound is at least $(2-2^p)w_i^p$, since $a^p+b^p-(a+b)^p$ increases in both arguments. Such scales have probability $(d_i/(2Dp))^p$. Apply \eqref{scan:excess}, whose integrand denominator is uniformly bounded. Taking the largest of these individual lower bounds and the tail bound suffices, since $q$ has at most $D+1$ summands. Correcting the anchor tuple now produces an exact competitor costing at most
\[
 b+\sqrt p\,H+O\big((p+\sqrt p)q^\theta\big).
\]
The derivative of the weight power on the compact positive weight interval is $O(p)$. For $p<\theta$ sufficiently small the excess $c_0q^p$ dominates this correction whenever $0<q\le1$. Hence $q=0$.

The resulting shortest minimizers have mass tending to $H_*$. Their weights and mutual distances are uniformly bounded below by compactness and minimal rank. All scans are then the separated sum $R+p\sum_i\log w_i+O(p^2)$, uniformly. Compare with a formula attaining $H_*,L_*$ and use $H\ge H_*$. Taking subsequential limits forces every limiting log sum to equal $L_*$ and gives the expansion.
\end{proof}

For example, take orthonormal $e,f$ and set $W=f\otimes e\otimes e+e\otimes f\otimes e+e\otimes e\otimes f$. Its two matrix slices span $\left(\begin{smallmatrix}a&b\\b&0\end{smallmatrix}\right)$, a plane with only one rank-one direction. A two-term formula could not span it. Thus $W$ has rank three, yet
\[
 W=\frac{(e+hf)^{\otimes3}-(e-hf)^{\otimes3}}{2h}-h^2 f^{\otimes3}.
\]
The first two terms approximate $W$ to error $h^2$ with mass of order $h^{-1}$. The functional still selects three exact terms when $p$ is small.

\subsection{A case where the unrestricted solution can be named}

Theorem~\ref{scan:select} gives a conclusion about global minimizers.
It does not tell us how to find one cheaply. For two-by-two matrices we can finish the inverse using two known results. The rank is seven, by the
seven gates of Section~\ref{cir:tile} and the border rank lower
bound~\cite{Border}. The classification of de Groote~\cite{deGroote,geometry}
puts all seven-gate formulas in the same orbit, up to term ordering
and rescaling of the three factors of a term with product one.
That orbit is obtained from~\eqref{inv:simplexgates} by substituting
\[
          U^{-1}AV,\qquad V^{-1}BW,\qquad W^{-1}CU
\]
for invertible real $U,V,W$. The trace of the product stays fixed.

We can minimize the power sum throughout this orbit by an argument
that also applies to every regular simplex circuit. For a square
matrix $M$ the arithmetic-geometric mean inequality on squared
singular values gives $\norm M\ge\sqrt n|\det M|^{1/n}$.
The central term therefore weighs at least $n^{3/2}$, since the
three determinants cancel. For the peripheral terms normalize both
the vertices and the ordered differences to unit length. In each
list $F$ the average of $ff^\T$ is $I/n$, by the moment identity
and centering. For an invertible map $S$,
\[
 \frac1{|F|}\sum_{f\in F}\log\|Sf\|
 \ \ge\ \frac1{2|F|}\sum_{f\in F} f^\T\log(S^\T S)f
 =\frac1n\log|\det S|.
\]
Indeed diagonalize the positive matrix, take logarithms of its
eigenvalues to define its logarithm, and apply scalar concavity of
$\log$ with weights the squared coordinates of $f$. Each directed
difference and each vertex occurs equally often in its respective
position among the ordered cycles. The effects of $U^{-\T}$ on
vertices in the first form and $U$ on differences in the last
give a nonnegative average change in log weight. The other two
changes cancel in the same bound. Thus the geometric mean of the
peripheral weights cannot decrease. At the regular simplex they
are equal. Applying arithmetic-geometric mean to any positive
power, including power one, proves simultaneous optimality.
Equality forces every vertex to be an eigenvector of the relevant
positive matrix. Their pairwise nonorthogonality and spanning make
it scalar.

In particular the minimum at order two, for all sufficiently small
$p$, is exactly
\[
       (2\sqrt2)^p+6(8/(3\sqrt3))^p+
               \sqrt p\,\big(2\sqrt2+16/\sqrt3\big).
\]
Indeed the selection theorem makes all minimizing supports uniformly
separated as $p$ decreases. The integral then charges exactly the
separated sum, and the regular triangle attains both bounds.
Section~\ref{inv:channels} recovers its three paths of length two
and their common edge. At order three the same orbit argument gives
$(3\sqrt3)^p+24(3\sqrt6/4)^p$ for the minimum separated price
on the tetrahedral orbit. The 23-term example explains why extending
the order-two classification step to this orbit would fail.

\section{Inverting the whole field at a fixed radius}\label{scan:inverse}

Suppose an experiment supplies $g(x)=\mu(B_s(x))/|B_s|$ for every center $x$ at one known radius $s>0$. This retains much more information than its integral power. Assume here that the unknown positive measure has finite support on $X$. With exact polynomial integrals of $g$ one can recover all its atoms and masses, even when all pairs of balls overlap. We give the steps since the reconstruction also detects a failure of a chosen projection.

Fix $a\in V\setminus\{0\}$, let $Y$ be uniform on $B_s(0)$, and set $C_k=\mathbb E(a\cdot Y)^k$. Symmetry gives zero odd moments and $C_0=1$. The cross-section perpendicular to $a$ has volume proportional to $(1-t^2)^{(D-1)/2}$ at normalized height $t$. Integration by parts gives
\[
 C_{2h}=C_{2h-2}(s\|a\|)^2(2h-1)/(D+2h).
\]
For an unknown atom $u_i$ put $z_i=a\cdot u_i$ and define $M_k=\sum_i w_i z_i^k$, $L_k=\sum_i w_i u_i z_i^k$. The measured quantities are $G_k=\int(a\cdot x)^k g(x)\,dx$ and $J_k=\int x(a\cdot x)^k g(x)\,dx$. Translate the ball by each atom and expand to find
\[
 G_k=\sum_{h=0}^k \binom{k}{h}C_{k-h}M_h,\qquad
 J_k=\sum_{h=0}^k \binom{k}{h}
 \left(C_{k-h}L_h+\frac{a}{\|a\|^2}C_{k-h+1}M_h\right).
\]
The second term uses $\mathbb E[Y(a\cdot Y)^l]=a C_{l+1}/\|a\|^2$. Both systems have unit diagonal and can be solved in increasing degree.

Now use the annihilating polynomial of Prony's method \cite{Prony}. The first singular Hankel matrix $(M_{i+j})_{0\le i,j\le r}$ determines the number $r$ of distinct projected nodes. Its quadratic form on a polynomial $f$ equals $\sum_i w_i f(z_i)^2$, so its monic null polynomial $P$ has exactly those $r$ simple roots. For each root $z$, expand $P(t)/((t-z)P'(z))=\sum_k c_k t^k$. Then $m_z=\sum_k c_k M_k$ is the mass above this root and $b_z=\sum_k c_k L_k/m_z$ its barycentre. Scalar moments through degree $2r$ and first mixed moments through degree $r-1$ suffice.

Since every atom has unit norm, $1-\|b_z\|^2$ is precisely the average squared distance to $b_z$ in the corresponding group. If it vanishes at every root, we have recovered every atom. Otherwise choose a new projection. In fixed orthonormal coordinates the sequence $a(t)=(1,t,\ldots,t^{D-1})$, $t=1,2,\ldots$, separates all distinct atoms eventually, since any pair collides only at the roots of a nonzero polynomial. This gives exact termination without supplying the atom count. It makes no conditioning estimate for noisy moments.

\paragraph{Two overlapping disks by hand.}
Take $V=\R^2$, which we can regard as a tensor space with two
one-dimensional slots. Scan with disks of radius one and project
onto $a=e_2$. Suppose the first five measured moments are
\[
 (G_0,G_1,G_2,G_3,G_4)=(3,1,7/4,7/4,23/8).
\]
The disk contributes $C_2=1/4$ and $C_4=1/8$. Thus $M_2=7/4-3/4=1$,
$M_3=7/4-3/4=1$ and $M_4=23/8-6/4-3/8=1$. The first two
moments are unchanged. The two-by-two Hankel determinant is two.
The next matrix has identical last two rows. Its monic null
polynomial is $t^2-t$, so the projected atoms are zero and one.
The polynomials $1-t,t$ give masses $M_0-M_1=2$ and $M_1=1$.
If the first two mixed moments after correction are
$L_0=(2,1)^\T$ and $L_1=(0,1)^\T$, the two barycenters are
$(L_0-L_1)/2=e_1$ and $L_1=e_2$. Both have length one. We have
recovered $2\delta_{e_1}+\delta_{e_2}$. The centers are only
$\sqrt2$ apart, so a procedure that counts connected blobs in the
field would have returned one.

\paragraph{A check at order three.} Rotate the shared row index of the classical trace formula using the orthogonal rows $(3/5,4/5,0),(-4/5,3/5,0),(0,0,1)$. This yields 27 unit atoms in dimension $9^3=729$. They are mutually orthogonal, so every pair of radius-one balls overlaps in positive volume. In the exact integration check, projecting onto the all-ones vector gives three roots and the variance test detects collisions. A fixed integer projection then recovers all 27 weighted atoms from scalar and mixed field integrals. For any recovered atom $u$ with nonzero pivot $u_{i_0j_0k_0}$, the three slices $u_{ij_0k_0}$, $u_{i_0jk_0}$, $u_{i_0j_0k}/u_{i_0j_0k_0}^2$ give its linear forms. Their tensor products recover the 729 coefficients of the trace form. Independent orthogonal changes of the three matrix index bases can move this support while preserving the target and all scalar scan energies. The spatial dependence of $g$ supplies the information used by this decoder.

\section{Amoebas and the loss of resolution}\label{scan:amoeba}

Return to the scalar minimum $M_{p,\varepsilon}=\min_\mu E_{p,\varepsilon}(\mu)$, with just the moment constraint and no mass charge. The limiting price depends on how fast the radius shrinks relative to the power. A convenient coordinate is $\lambda=\lim p\log(1/\varepsilon)$, with $r=e^\lambda$. Write $S_k$ for the set of positive tuples $(d,m_1,\ldots,m_k)$ such that an exact representation by at most $D$ weighted unit atoms can be partitioned into $k$ nonempty packets, each of diameter at most $d$, the $i$th of mass \emph{at most} $m_i$. Distinct packets may have nearby centers. Let $\mathcal L_k$ consist of finite limits of $p_j\log(d,m_1,\ldots,m_k)$ for $p_j\downarrow0$, where the tuple varies in $S_k$ and the logarithm acts coordinatewise. These real logarithmic limit sets, also called non-Archimedean amoebas, are polyhedral by the theorem of Alessandrini \cite{Alessandrini}. Indeed $S_k$ is semialgebraic by projecting the finitely many factor, moment, diameter and mass constraints. Two elementary facts suffice here. The limits form cones under positive dilation, and the last $k$ coordinates can be increased because they describe caps.

\begin{theorem}\label{scan:variational}
If $p,\varepsilon\downarrow0$ and $p\log(1/\varepsilon)\to\lambda\in(0,\infty)$, then
\[
 \lim M_{p,\varepsilon}
 =\inf_{\substack{1\le k\le D\\(-\lambda,y_1,\ldots,y_k)\in\mathcal L_k}}
                      \sum_{i=1}^k e^{y_i}.
\]
The first $k$ for which $(-\lambda,0,\ldots,0)\in\mathcal L_k$ is the exact real rank $R$.
\end{theorem}
\begin{proof}
For the lower bound take connected groups of overlapping balls of a minimizer as in Lemma~\ref{scan:atoms}, now with $d=2D\varepsilon$. Its cost is at least the sum of the group masses to power $p$ and is bounded by any fixed exact formula's price. Raise mass caps smaller than $e^{-K/p}$ to that number. This increases their powered sum by at most $De^{-K}$. Along a subsequence realizing the lower limit the number of groups can be fixed and the resulting scaled logarithms converge after another subsequence. They define a feasible point in the slice. Let $K$ increase.

For the upper bound dilate a feasible limit point by $1+\delta$ so its first coordinate lies strictly below $-\lambda$. Surround the dilated point by a small open rational box with the same strict inequality. It contains scaled logarithms of feasible tuples for \emph{every} sufficiently small $p$. Indeed put $t=e^{-1/p}$. The box inequalities become bounds by rational powers of $t$. The feasible positive $t$ form a semialgebraic subset of the line accumulating at zero, hence contain $(0,t_0)$. The corresponding packets have $d=o(\varepsilon)$. Each packet field has height at most its cap and is supported on a ball of radius $\varepsilon+d$ about any one representative. Subadditivity therefore bounds the price above by $(1+d/\varepsilon)^D\sum_i m_i^p$. Shrink the box and let $\delta\downarrow0$.

For the final assertion take singleton packets from a shortest formula to obtain a flat mass profile. Conversely a flat profile yields $H\le k\exp(o(1/p))$. Moving packets onto representatives changes the moment by at most $dH=\exp((-\lambda+o(1))/p)$. If $k<R$, this is smaller than the semialgebraic distance bound $c(1+H)^{-K}$ in Theorem~\ref{scan:select}. Thus a flat profile detects exact rank even for tensors approximable at smaller rank.
\end{proof}

\subsection{The complete two-packet slice for matrix multiplication}

Write $T_n(A,B,C)=\tr(ABC)$ for the real square product of order $n$. Its ambient dimension is $D=n^6$. An explicit cancellation explains why a single resolution can see only two large groups. Fix any unit simple pole $a\otimes b\otimes c$. For any unit monomial $x\otimes y\otimes z$ the third centered difference gives the exact identity
\begin{equation}\label{scan:cubic}
 x\otimes y\otimes z=\frac1{8h^3}
 \sum_{\alpha,\beta,\gamma=\pm1}\alpha\beta\gamma
 (a+\alpha h x)\otimes(b+\beta h y)\otimes(c+\gamma h z).
\end{equation}
Normalize the terms, putting their signs in their directions and their lengths in their positive weights. Apply this to the $n^3$ monomials of $T_n$. There are at most $8n^3\le D$ terms for $n\ge2$, in two antipodal packets of diameter $O(h)$, each of mass $O(h^{-3})$. Taking $h=p\varepsilon$ shows $\limsup M_{p,\varepsilon}\le 2r^3$ whenever $1\le r=\lim\varepsilon^{-p}<\infty$. The bound counts what the scan sees. Evaluating the expanded finite differences takes many individual products.

\begin{theorem}\label{scan:twopacket}
For $n\ge3$ and $\lambda>0$, the two-packet slice for $T_n$ is exactly
\[
 \big\{(y_1,y_2):(-\lambda,y_1,y_2)\in\mathcal L_2\big\}
                     =[3\lambda,\infty)^2.
\]
In fact both actual packet masses exceed $c_n d^{-3}$ at every sufficiently small feasible diameter $d$. Every unit simple pole can realize the corner.
\end{theorem}
\begin{proof}
Project the three matrix spaces off subspaces of dimensions $2,1,1$, in that order. The norm of the projected tensor is bounded below by some $b_n>0$, uniformly in the subspaces. The first surviving space has dimension $n^2-2$ and contains a matrix $A$ of rank at least two. Indeed any linear subspace of matrices of rank at most one has dimension at most $n$. Two rank-one matrices with independent factors on both sides have rank-two sum, and comparison with a fixed matrix forces the whole subspace into the union of two common-factor spaces, hence into one. The bilinear slice at $A$ has rank $n\rank A\ge2n$ and loses at most two ranks when the other two factors are restricted. It remains nonzero. The Grassmannian here is just the set of subspaces of a fixed
dimension. Identify each subspace with its orthogonal projector.
These matrices form a closed bounded set, by the equations
$P=P^\T=P^2$ and the fixed trace. Compactness and continuity
therefore give the uniform lower bound.

In each packet orient the unit factors toward the factors of an anchor. This can be done consistently because the product of their three inner products is positive and $1-O(d^2)$, so the absolute inner product in each factor is $1-O(d^2)$. Each factor differs from its packet mean by $O(d)$ and each mean has norm $1-O(d^2)$. Let $M_i$ denote the actual masses and $P_i$ the products of their three factor means. The moment of packet $i$ is $M_iP_i+O(M_i d^2)$ because the linear fluctuations average to zero. Its norm is $(1+O(d^2))M_i$.

Write $M=M_1\ge M_2$. Both masses diverge as $d\to0$. Boundedness of the smaller would imply boundedness of the larger by the fixed-target triangle inequality, and a subsequence would express $T_n$ as a sum of at most two simple tensors, contrary to its first-mode flattening rank $n^2$. The same triangle inequality gives $M_2/M\to1$. Project the moment equation off the first mean line in just one mode. The resulting bound on the sine of the angle between the two mean lines is $O(M^{-1}+d^2)$ in each mode.

Now project off both mean lines in the first mode (enlarging to dimension two if necessary) and off the first mean line in each remaining mode. Every projected atom has first-factor norm $O(d)$ and other norms $O(d+M^{-1})$. Consequently
\[
 b_n\le C_n Md(d+M^{-1})^2\le C'_n(Md^3+d^2+d/M).
\]
This forces the asserted lower bound on each mass. For attainment take $h$ a sufficiently small fixed multiple of $d$ in \eqref{scan:cubic}. The two caps can then be taken proportional to $d^{-3}$ and increased independently. This gives the claimed quadrant in logarithmic coordinates.
\end{proof}

\subsection{Which packets minimize the order-three scan?}

The last theorem fixed the number of packets. We now let minimization choose their number as well. For $T_3$, let $r_*>1$ solve $2r_*^3-3r_*^2=3$, so $1.910<r_*<1.911$.

\begin{theorem}\label{scan:three}
For $1\le r=\lim\varepsilon^{-p}\le r_*$ one has $\lim M_{p,\varepsilon}(T_3)=2r^3$. For $1<r<r_*$ the only finite profile attaining the infimum of Theorem~\ref{scan:variational} is $(-\log r,3\log r,3\log r)$. The two dominant packets of scan minimizers approach opposite directions and their masses have ratio tending to one.
\end{theorem}

We need three facts about restrictions of the order-three tensor. Here \emph{real border rank} means the least $s$ such that a tensor is a Euclidean limit of tensors of real rank at most $s$. The codimensions below refer to the subspaces retained in the three matrix arguments.

\begin{lemma}\label{scan:restrict}
For every choice of the subspaces, the restrictions of $T_3$ with codimensions $(0,0,0)$, $(2,1,1)$ and $(3,3,3)$ have border rank at least $14$, $7$ and $3$, respectively.
\end{lemma}
\begin{proof}
In the first mode take slices at $I$, $D_0=\diag(0,1,2)$ and a cyclic permutation matrix $S$. Identifying the output by the trace pairing gives the $9$-dimensional operators of left multiplication. Write $F=L_{D_0},G=L_S$. Form the block matrix
\[
             \begin{pmatrix}0&I&F\\-I&0&G\\-F&-G&0\end{pmatrix}.
\]
Eliminating the first two block rows leaves the commutator $GF-FG$, up to sign. The $3$-dimensional matrix $SD_0-D_0S$ is a cyclic shift with three nonzero entries, so its left multiplication is invertible. The block matrix has rank $27$. A simple tensor gives a scalar $3$-by-$3$ skew matrix tensored with one matrix of rank at most one, hence contributes rank at most two. Matrix-rank upper bounds are closed, giving border rank at least $\lceil27/2\rceil$.

A linear subspace of singular $3$-by-$3$ matrices has dimension at most six. At dimension six it consists of all matrices killing a fixed line or all matrices with image in a fixed plane. To verify this, the rank-at-most-one case has dimension at most three as above. Otherwise put a rank-two element into the form $A=\diag(1,1,0)$ using left and right basis changes. For $B=\left(\begin{smallmatrix}E&v\\w^\T&b\end{smallmatrix}\right)$ in the space, the first two coefficients of $\det(A+tB)=0$ give $b=0$ and $w^\T v=0$. The image in $(v,w)$ is totally isotropic for a split form in dimension four and thus has dimension at most two. The kernel has dimension at most four. At equality the kernel contains every upper-left $E$. Varying that block in $\det B=0$ yields $w^\T\operatorname{adj}(E)v=0$ for every $E$, so $v=0$ or $w=0$ for each image pair. A linear subspace contained in this union lies in one summand. The dimension then forces the stated classification.

A surviving invertible matrix gives a slice of rank nine before restricting the other two arguments. At codimensions $(2,1,1)$ the first space has dimension seven and contains an invertible matrix, giving slice rank at least $9-1-1=7$. At $(3,3,3)$ an invertible in any space gives at least $9-3-3=3$. Otherwise each of the three matrix spaces restricts one of its two index spaces to a plane. At each shared index the effective contraction dimension is the rank of its pairing. A plane facing a full space has rank two, two planes pair in rank at least one, and two full spaces have rank three. If the restrictions fall on three different indices the resulting tensor contains the rectangular product with index sizes $(2,2,2)$. If two fall on the same index, the sizes are $(d,2,3)$ up to order, $d\ge1$. To see this, put each pairing into identity-plus-zero form by independent bases on its two ends. These products have a flattening of rank at least four or six, respectively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scan:three}]
Use the upper bound from \eqref{scan:cubic}. For the lower bound group the at most $729$ atoms of a minimizer by overlap at radius $\varepsilon$. Write their masses in decreasing order as $M_i$, padding the list by zeros. Pass to a subsequence realizing the lower limit, where $M_i^p\to z_i$. Then $\liminf M_{p,\varepsilon}\ge\sum_i z_i$. Groups with $z_i<1$ disappear in norm. If $z_1>1$, its diverging moment has norm asymptotic to $M_1$, and the fixed total moment implies $M_1\le O(1+D M_2)$. Hence $z_2=z_1$. At $r=1$ a cost below two would leave at most one nondisappearing group, necessarily of bounded mass. Its limiting moment would be simple or zero, which settles this endpoint.

Suppose $r>1$ and the lower limit is strictly below $2r^3$. Then $z_1<r^3$. Call a group large if $z_i\ge r^2$, and write $k$ for their number. Four would already cost $4r^2>2r^3$, since $r<2$. One alone is impossible by the preceding cancellation. A group which is not large contributes a simple tensor up to $O(M_i\varepsilon^2)=o(1)$ by the mean-product expansion used in Theorem~\ref{scan:twopacket}.

For $k=0$, at least 14 groups with $z_i\ge1$ are necessary by Lemma~\ref{scan:restrict}. The simple approximants can have diverging individual norms, which is why we use border rank. For $k=3$ project off the three large mean directions in every factor, completing to codimension three if the directions are dependent. Each factor of every atom in a large packet now has norm $O(\varepsilon)$, so all three large moments project to $o(1)$ since $M_1\varepsilon^3\to0$. Pass to convergent subspaces on the Grassmannians. The limiting restricted tensor has border rank at most the number of remaining groups with $z_i\ge1$. At least three such groups are needed.

For $k=2$ a sharper projection retains more of the tensor. Set $M=M_1$, $L=M_3$ (zero if absent), so $M_2\ge cM$. Project off the first mean line in one mode. As in Theorem~\ref{scan:twopacket}, the angle between the two large mean lines in that mode has sine bounded by $C(1+M\varepsilon^2+L)/M$. Here the additional group moments have total norm at most $DL$. Exclude both mean lines in the first mode and the first mean line in each other mode. The projected first packet has norm $O(M\varepsilon^3)$. In the second, the constant term is zero and the linear fluctuations average to zero. Each quadratic term retains one projected mean, whose norm is at most the angle bound or zero. Thus the second projected moment is bounded by
\[
 O\big(M\varepsilon^3+\varepsilon^2+M\varepsilon^4+L\varepsilon^2\big)=o(1).
\]
The $(2,1,1)$ restriction now requires at least seven residual groups with unit or greater limiting cost.

For $k=0,2,3$ the lower bounds just obtained are respectively $14$, $2r^2+7$, $3r^2+3$. The first two exceed $2r^3$ throughout the interval since $2(1.911)^3<14$ and $2(1.911)^2(1.911-1)<7$. The third is at least $2r^3$ by the definition of $r_*$. This proves the limiting value.

For an arbitrary finite profile on the slice, the same estimates apply using the packet diameter bound $d$ in place of $\varepsilon$. Overlap was used only to produce such a bound and to bound the price below by the powered masses. The actual powered masses have limits $z_i\le e^{y_i}$ on a subsequence, after reordering. In the open interval all the cost inequalities for $z_1<r^3$ are strict. Thus equality in the slice requires $z_1=z_2=r^3$ and leaves no room for any further finite cap exponent. The converse follows from \eqref{scan:cubic}. For actual minimizing scans the same argument gives $M_1^p,M_2^p\to r^3$ and $M_i^p\to0$ for $i\ge3$. Those smaller groups vanish in norm. Since the first two diverging moments sum to a bounded tensor up to $o(1)$, they approach antipodal directions with mass ratio tending to one.
\end{proof}

The two visible exponents still carry information about the fluctuations \emph{inside} the packets. For $1<r<r_*$, let $P$ project off the first mean line in each factor, and write $\delta a,\delta b,\delta c$ for deviations from a packet's three factor means. With expectations taken within each of the two dominant packets, one has
\begin{equation}\label{scan:third}
             P T_3=\sum_{i=1}^2 M_i P\,\mathbb E_i[
                    \delta a\otimes\delta b\otimes\delta c]+o(1).
\end{equation}
Indeed projection kills the first packet's means. In the second the projected means are $O(\varepsilon^2+M_1^{-1})$ by the angle estimate now that $M_3=o(1)$. The projected constant and quadratic terms tend to zero since $M_1\varepsilon^4\to0$ and $M_1\to\infty$. The left side has norm bounded away from zero uniformly, by compactness and the invertible-slice argument on three hyperplanes.

In fact $M_1\varepsilon^3\to\infty$ for minimizing scans in this interval. For a dominant packet put $f(x)=\mu_i(B_\varepsilon(x))/M_i$. Its normalized integral is one. Its normalized integral of $f^p$ tends to one as well, because the two lower bounds $M_i^p$ already exhaust the limiting scan. For $0\le f\le1$ concavity of $f^{1-p}$ gives $f^p-f\ge(1-p)f(1-f)$. Integrating $f(1-f)$ and dividing by ball volume gives the expected fraction of one ball missed by another centered at an independent atom from the packet. For center displacement $s$ this fraction is at least $c_D\min(1,s/\varepsilon)$, by slicing the balls parallel to the displacement over the central transverse disk of radius $\varepsilon/2$. A heaviest atom has relative mass at least $1/D$. Keeping pairs with this atom, and using the diameter bound $2D\varepsilon$, gives mean distance $o(\varepsilon)$ to this anchor. Each consistently oriented factor distance is bounded by a constant times its tensor distance. Hence $\mathbb E_i\|\delta a\|=o(\varepsilon)$ while the other two fluctuations are uniformly $O(\varepsilon)$. The mean third fluctuation has norm $o(\varepsilon^3)$. A bounded subsequence of $M_1\varepsilon^3$ would contradict \eqref{scan:third}. The packet law forces this divergence while allowing every unit simple pole in the construction at the logarithmic scale.

\subsection{A comparison at order two}\label{scan:two}

At order two there is an intervening way to spend the mass. In addition to \eqref{scan:cubic}, take poles at the coordinate forms $A_{00},B_{10},C_{11}$, now with indices starting at zero. Each occurs in two trace monomials and no two occur together. In each of those six monomials fix the chosen factor and apply the centered difference only in the other two. This gives two antipodal packets of mass $O(h^{-2})$. The remaining monomials $A_{01}B_{11}C_{10}$ and $A_{10}B_{00}C_{01}$ can be kept individually. A third possibility is the fixed seven-term algorithm. The resulting exact limit is
\[
        \lim M_{p,\varepsilon}(T_2)
        =\min\{2r^3,\ 2r^2+2,\ 7\},\qquad 1\le r\le\infty .
\]
For example, $\varepsilon=p^2$, $(2/3)^{1/p}$, and $2^{-1/p}$ give limits $2$, $6.5$, and $7$ respectively. The fractional price is a measurement of overlap under this potential.

For completeness consider a subsequential cost strictly below the displayed minimum. At $r=1$ use the nonsimplicity argument above. If every group has $z_i<r^2$, each can be replaced by a simple tensor up to $o(1)$. At most six can have $z_i\ge1$. This contradicts border rank seven \cite{Border}, and also settles $r=\infty$. Otherwise $z_1=z_2\ge r^2$, with $z_1<r^3$. A third such group is excluded by $3r^2\ge\min(2r^3,2r^2+2)$. There is room for at most one further group with $z_i\ge1$.

Let $M=M_1$, $L=M_3$ and $E=1+M\varepsilon^2$. Then $M_2/M\to1$, $L/M\to0$, $M\varepsilon^3,L\varepsilon^2\to0$, and hence $E^2/M,EL/M\to0$. Relative to the first packet's three mean lines let $d_i,e_i$ be the sines of the angles made with the second and third packet's means in mode $i$, setting $e_i=0$ for an absent packet. Projecting off the first line in one mode, and then in two distinct modes $i,j$, gives
\[
 Md_i\le C(E+Le_i),\qquad Le_i e_j\le C(E+Md_i d_j).
\]
The first inequality isolates the second mean product, and the second isolates the third. The replacement error in all packets is $O(M\varepsilon^2)$ and the fourth and later groups vanish. Multiplying the first inequalities in two modes and substituting the second gives
\[
 Md_i d_j\le C'\big(E^2/M+EL/M+(L/M)Md_i d_j\big)=o(1)+(o(1))Md_i d_j .
\]
Thus $Md_i d_j\to0$. Also $M\varepsilon^2\max_i d_i=O(\varepsilon^2(E+L))\to0$.

Project off the first line in all three factors. The projected first packet is $O(M\varepsilon^3)$. In the second its mean product tends to zero by the pair bound, its linear terms average to zero, its quadratic terms are $O(M\varepsilon^2\max_i d_i)$, and its cubic error is $O(M\varepsilon^3)$. The third group has a simple approximation up to $O(L\varepsilon^2)$. Passing to convergent lines would therefore give a restriction of $T_2$ to three hyperplanes of border rank at most one. Every hyperplane in the real $2$-by-$2$ matrices contains an invertible matrix, since the determinant has signature $(2,2)$ and a totally null subspace has dimension at most two. Taking that slice and restricting its other two factors leaves rank at least $4-1-1=2$. This contradiction proves the formula. The order-two comparison uses the known border rank precisely when all packets can collapse to single terms. The order-three interval above instead uses lower bounds on the tensor surviving specific projections.

\subsection{Reading the two limits side by side}

\begin{center}
\begin{tikzpicture}[x=9.5cm,y=.32cm]
 \foreach \y in {2,5,7,10,14}{
  \draw[ink!13] (0,\y)--(1.08,\y);
  \node[left,font=\small] at (0,\y) {$\y$};}
 \draw[ink,->] (0,0)--(1.12,0) node[right] {$r$};
 \draw[ink,->] (0,0)--(0,15.6);
 \node[anchor=west,ink,font=\small] at (.025,15) {Limiting scan price};
 \foreach \x/\lab in {0/1,.25/1.25,.5/1.5,.75/1.75,1/2}{
   \draw[ink] (\x,0)--(\x,-.2) node[below,font=\small] {$\lab$};}
 \draw[clay,line width=1.5pt,domain=0:.91082008,samples=90] plot(\x,{2*(1+\x)^3});
 \draw[sea,line width=1.6pt,domain=.46557123:.58113883,samples=30] plot(\x,{2*(1+\x)^2+2});
 \draw[sea,line width=1.6pt] (.58113883,7)--(1.08,7);
 \draw[ink,line width=1.8pt,domain=0:.46557123,samples=70] plot(\x,{2*(1+\x)^3});
 \fill[clay] (.91082008,13.953) circle(2pt);
 \draw[clay,densely dotted] (.91082008,0)--(.91082008,13.953);
 \node[clay,below,font=\small] at (.91082008,-.18) {$r_*$};
 \node[clay,left] at (.84,12.9) {$n=3$};
 \node[sea,above] at (.76,7) {$n=2$};
 \node[ink,above] at (.19,4.05) {Both};
\end{tikzpicture}

\parbox{.92\linewidth}{\small As $r$ increases the scan resolves
finer differences. The curve for order three stops at the proved
endpoint. Only its initial segment is known here.}
\end{center}

For example take $\varepsilon=(2/3)^{1/p}$. At $r=3/2$ two cubic
packets cost $2(3/2)^3=6.75$. In order two we can do a little better.
Two quadratic packets and two singletons cost $2(3/2)^2+2=6.5$.
In order three the projection estimates exclude this improvement.
At $r=2$ the order-two answer has stabilized at seven, while the
order-three theorem has already run out. Extending the orange curve
by the same power law would eventually exceed the price of a fixed
23-product circuit, which is available at every resolution.

The integrated power can reveal a cancellation pattern while losing
the displacements that identify the linear forms. The multiscale
functional also charges for the mass of the cancelling terms.

\chaptermarking{IV \quad Building an algorithm from local pairings}

Prescribe a wiring rule. Every large contraction must sum products
at matching grid points. This forces a local inverse on each digit
but leaves weights free to change the numerical error at fixed
graph, gate count and exact output.

As in Section~\ref{sec:resp}, $H$ denotes harmonic extension, $P$
its interior rows and $\Lambda$ the boundary response. Later $P,D$
will denote a pair of encoding maps.

\section{Which responses admit pointwise multiplication?}\label{sec:inverse}

Let $p_a^\T$ be row $a$ of $P$. We want a diagonal matrix $W$ such that
\[
                  H^\T W H=\Lambda .\tag{D}\label{eq:diag}
\]
The identity must hold on all boundary data. The output must also
annihilate constants. These two requirements give a small inverse
problem, quite different from reconstructing the physical network
from its boundary currents \cite{cim}.

\begin{theorem}[Diagonal realization]\label{th:diag}
For fixed $H$, write the interior weights as $-\lambda_a$.
Equation \eqref{eq:diag} holds precisely when the boundary weights are
$P^\T\lambda$ and
\[
 \Lambda=\sum_a\lambda_a\bigl(\diag(p_a)-p_ap_a^\T\bigr).
 \tag{S}\label{eq:stars}
\]
For a connected passive response, allow the interior and the graph to
change. The least number of interior samples among passive realizations with all $\lambda_a>0$ is the
least number of columns of a nonnegative matrix $U$ satisfying
\[
               (UU^\T)_{ij}=-\Lambda_{ij}\quad(i\ne j).
\]
This is a completely positive factorization with free diagonal.
\end{theorem}
\begin{proof}
Multiply \eqref{eq:diag} by $\one$ and use $H\one=\one$.
Substitution gives \eqref{eq:stars}. Its off-diagonal entries give
columns $u_a=\sqrt{\lambda_a}p_a$. Conversely, discard zero columns,
let $b_a=\one^\T u_a$, $p_a=u_a/b_a$ and $\lambda_a=b_a^2$.
Connect a new center $a$ to terminal $i$ with conductance
$\lambda_a p_{ai}$ whenever positive. Its voltage is $p_a^\T f$.
Elimination adds exactly the indicated summand. The off-diagonal
entries determine the diagonal by zero row sums.
\end{proof}

\paragraph{How many new points?}
If a positive network has $k$ interior vertices and no terminal edges,
$k$ new centers suffice. Eliminate the interior vertices in any order.
At each step let $d$ be the pivot degree and $g$ the vector of
conductances from this vertex to terminals at that step. The new
terminal conductances increase by $g_i g_j/d$. One column
$g/\sqrt d$ records that change. Elimination preserves nonnegative
conductances, and zero columns can be discarded. A direct terminal
edge of weight $c$ costs at most one extra column
$\sqrt c(e_i+e_j)$. All resulting star conductances are rational for
rational inputs, since the square roots cancel in $b_a u_a$.

\paragraph{What sparsity costs.}
The support of each column is a clique of the graph of nonzero terminal
conductances. A triangle-free response needs one column per edge,
which the construction attains. A square with four terminal vertices
therefore needs four centers, whereas the complete graph on the same
vertices with unit edge conductances needs just one, with $p_i=1/4$
and $\lambda=16$. If only opposite corners of the unit square are
terminals, their effective conductance is one and a single center
again suffices. The choice of boundary changes the problem.

\paragraph{Why we may have to move the centers.}
Give every edge of the following tree conductance one.
\begin{center}
\begin{tikzpicture}[thick,ink,scale=.92]
\draw (-2,.55) node[left] {$1$}--(-.75,0)--(-2,-.55) node[left] {$2$};
\draw (2,.55) node[right] {$3$}--(.75,0)--(2,-.55) node[right] {$4$};
\draw (-.75,0)--(.75,0);
\foreach \x in {-2,2}{\foreach \y in {-.55,.55}{\fill (\x,\y) circle(2pt);}}
\fill[clay] (-.75,0) circle(3pt) node[below] {$u$};
\fill[clay] (.75,0) circle(3pt) node[below] {$v$};
\end{tikzpicture}
\end{center}
The two harmonic rows are $(3,3,1,1)/8$ and $(1,1,3,3)/8$.
Within each pair of terminals the reduced conductance is $3/8$.
Across the pairs it is $1/8$. Matching the two within-pair entries
forces $\lambda_u=\lambda_v=12/5$, predicting $9/40$ across the pairs.
No real diagonal weights on these six vertices work.

Yet eliminating $u$ and then $v$ gives
\[
 (\lambda_1,p_1)=\bigl(4/3,(1,1,0,0)/2\bigr),\qquad
 (\lambda_2,p_2)=\bigl(8/3,(1,1,3,3)/8\bigr).
\]
The new network works with the same number of vertices. A single
center would force $c_{12}c_{34}=c_{13}c_{24}$ for the reduced
conductances $c_{ij}$, so two are necessary. This example separates
the freedom to realize a response from the freedom to reweight its
given harmonic extensions.

\section{Solving the inverse on a single digit}\label{sec:filters}

Fix an integer $t\ge2$. Take $N$ points with nonzero real weights $w_y$ of sum zero. Write
$W=\diag(w)$ and $[f,g]=f^\T Wg$. Our working space is
\[
   \mathcal Q= \{f:w^\T f=0\}/\R\one .
\]
The orthogonal complement with respect to $[\cdot,\cdot]$ of the numerator in $\R^N$ is the span
of $\one$. Thus $\mathcal Q$ has a nondegenerate form of dimension $N-2$.
If $W$ has $a$ positive and $b$ negative entries, the quotient has
signature $(a-1,b-1)$. Indeed, pair the null vector $\one$ with a
vector $v$ satisfying $[\one,v]=1$ and subtract $[v,v]\one/2$ from $v$.
These two null vectors span a plane of signature $(1,1)$.

Every such filter has a star interpretation. Choose any center $r$ and
give the edge to $y\ne r$ conductance $w_y$. Harmonicity at $r$ is
exactly $w^\T f=0$. On harmonic potentials the polarized energy is
$[f,g]$, as in the opening example. If some conductances are negative
this is a signed bilinear form. The maximum principle and passive
interpretation no longer apply. The center pivot is $-w_r\ne0$.

\subsection{Two sparse dual bases}

To encode $t$ digits by centered columns $P_i,D_i$ satisfying
$[P_i,D_j]=\delta_{ij}$ we need $N\ge t+2$, since both families
are independent on the quotient. To attain equality take two
distinguished points $r<h$ and list all other points as $v_0,\ldots,v_{t-1}$.
With $e_x$ a point indicator, put
\begin{equation}\label{eq:pd}
 P_i=e_{v_i}-\frac{w_{v_i}}{w_h}e_h,\qquad
 D_i=\frac{e_{v_i}}{w_{v_i}}-\frac{e_r}{w_r}.
\end{equation}
Both weighted means are zero. The supports can meet only at the
digit point. This proves duality. Each column has the smallest possible
support for a nonzero centered vector. Each family as a whole needs
at least $t+1$ points, since centering imposes one equation on its
support. These columns attain that bound as well.

On the star centered at $r$, $LP_i=w_{v_i}(e_{v_i}-e_h)$. Thus $P_i$
is a grounded Green potential for a dipole. Testing the current
against $D_j$ gives $w_{v_i}(D_j(v_i)-D_j(h))$. Adding a constant to
either voltage preserves the pairing. This freedom to choose a
representative is a torsor for addition of constants. It is what lets
us put a zero where a program can use it. When comparing two copies
under a permutation of labels we use the same representative rule
in both. Single-pair invariance alone would not justify arbitrary
independent shifts in a higher product.

For $w=(-3,1,1,1)$ and $(r,h)=(0,1)$, the four columns are
\[
 \begin{array}{c|rr|rr}
 y&P_0&P_1&D_0&D_1\\\hline
 0&0&0&1/3&1/3\\
 1&-1&-1&0&0\\
 2&1&0&1&0\\
 3&0&1&0&1
 \end{array}
\]
For example, $3P_0-2P_1$ and $4D_0+5D_1$ pair to $12-10=2$.
For $w=(1,-1,1,-1)$ the same construction uses signs alone.

\subsection{What one label can cancel}

Suppose several rows use the same label. In each row $i$ choose
primal and dual maps $X_i,Y_i$ with $t$ columns on $\mathcal Q$. We may
want particular matrices of mixed pairings $R_{ij}=X_i^\T JY_j$, where
$J$ represents the quotient form. Every $R_{ii}$ must be $I_t$.

\begin{theorem}[Mixed response]\label{th:mixed}
With no sparsity or grounding restrictions the whole array
$R=(R_{ij})$ is attainable precisely when $\rank R\le N-2$.
Its least point count is
\[
 t+2+\rank\bigl(R_{ij}-R_{i0}R_{0j}\bigr)_{i,j\ne0}.
\]
At the minimum $N=t+2$ one has $R_{ij}=C_i^{-1}C_j$ for invertible
$C_i$. At $N=t+2+d$, every mixed pairing of two full-rank families
has rank at least $t-d$.
\end{theorem}
\begin{proof}
Stack the primal transposes and concatenate the dual maps. Their
product through $J$ factors $R$. Conversely any rank factorization
can be padded to dimension $N-2$ and $J^{-1}$ absorbed in one side.
Lift the quotient vectors to centered representatives. Eliminate
the first identity block to get the rank formula. At minimum size
take $C_i=Y_i$ in quotient coordinates. The last assertion follows
from the dimension of the kernel of $X_i^\T J$.
\end{proof}

It follows that the product of the mixed transition matrices around
a loop at minimum width must be the identity. Killing a whole mixed
pairing locally costs at least $2t+2$ points. This applies even if
one of the two maps is singled out as primal in another pairing.
For simultaneous constraints involving both primal--primal and
dual--dual blocks, form their symmetric Gram matrix. A completion is
possible exactly when its positive and negative indices fit inside
those of $J$, by diagonalization and congruence. Neither test promises
sparse representatives.

\section{Assembling a six-coordinate multiplication circuit}\label{sec:cycle}

We recall the six-coordinate identity of \cite{tt}, with the weights
left open. The form to evaluate is
\[
       \langle AB,Z\rangle=\sum_{i,h,j} A_{ih}B_{hj}Z_{ij}.
\]
Here $Z=C^\T$ in the trace convention. The coefficient of each $Z_{ij}$ gives the corresponding answer.
There are three slots $A,B,Z$ numbered $0,1,2$. Each index has a
block bit and two base-$t$ digits, giving order $q=2t^2$. Write
$i=i_0t^2+i_1t+i_2$ with $i_0\in\{0,1\}$ and $0\le i_1,i_2<t$, and similarly for $h,j$. Put $c=(j_0,i_0,h_0)$. Slot $s$ ignores bit $s$. The eight classical
block products are the eight binary words $c$.

The six labels are numbered $0,\ldots,5$. Each row partitions them
into three ordered pairs $O_0,O_1,O_2$. The slot indexed by $s$
omits $O_s$ and uses the constant one there. Its two active digit
pairs are $(O_1,O_2)$ for $A$, $(O_2,O_0)$ for $B$ and $(O_1,O_0)$
for $Z$. On a label shared by slots $r<h$, use \eqref{eq:pd} in
the following way. Number the $N=t+2$ points starting at zero.
Use point numbers $r,h$ as the distinguished points, $P$ in slot
$r$, $D$ in slot $h$ and the remaining $v_i$ in increasing order.
Apply the tensor product of the four digit maps to the chosen input
block and copy the result across both omitted coordinates. The same $w$
is used on every label. The sign beside each row applies
separately to both inputs. The test has sign $+1$.
\begin{center}
\begin{tabular}{ccccc@{\hspace{2em}}ccccc}
\toprule
$c$&$O_0$&$O_1$&$O_2$&sign&$c$&$O_0$&$O_1$&$O_2$&sign\\
\midrule
000&03&25&41&$+$&100&40&13&25&$-$\\
001&51&03&24&$-$&101&13&24&50&$+$\\
010&41&02&35&$+$&110&12&35&40&$+$\\
011&02&34&51&$+$&111&50&12&34&$+$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{One example.}
For row 000 the left input reads the upper left block.
The row digits go to labels $2,5$ and the two inner digits to $4,1$.
Slot $B$ uses those same inner labels, so the weighted contractions
force the two inner indices to agree. Row 100 reads the very same
left block. Now its row digits go to $1,3$ and the inner digits to $2,5$.
A copy of one transformed block can serve both rows.

\begin{proposition}\label{prop:cycle}
Add the eight encoded contributions in each slot. Multiply the three
sums pointwise and sum over the six coordinates with product weights.
The result is $\langle AB,Z\rangle$ for every admissible $w$.
\end{proposition}
\begin{proof}
In the expansion into $8^3$ choices, a twice-omitted label leaves one
centered column. A triply omitted label leaves a sum of weights.
Both vanish. Since there are six omissions in total, every remaining
choice omits each label exactly once. The eight common-row choices
give the required products by duality.

For completeness the other choices are listed below. Each pair reads
the same blocks and occurs with opposite signs.
\[
\begin{array}{cc}
 (000,101,011)&(100,111,010)\\
 (001,010,111)&(101,000,110)\\
 (010,001,100)&(110,011,101)\\
 (011,110,000)&(111,100,001)
\end{array}
\]
The following short enumeration checks both completeness and equality.
For each triple $(a,b,c)$ concatenate $O_0(a),O_1(b),O_2(c)$ in that
order. Discard the triple if any entry repeats. Replace every label
in all nine pairs of its three rows by its position in this concatenation.
The resulting arrays agree across each displayed pair. For the first
line the label substitution is $(0,1,2,3,4,5)\mapsto(4,5,1,0,2,3)$.
This substitution preserves slot partners, digit positions and weights,
so it identifies the entire unsigned contractions.
\end{proof}

For $t=2$ let the only nonzero matrix entries be
$A_{00}=2,A_{44}=5,B_{44}=3,B_{40}=7$, with indices starting at zero.
Take $Z_{40}=1$ and all other test entries zero. In the alternating
unit weights, row 011 contributes $35$. The first mixed pair gives
$6-6$ from $A_{00}B_{44}Z_{40}$. The answer is $35$.
The two mixed terms are allowed to be large because they cancel exactly.

\paragraph{Execution and cost.}
Let $U,V,W'$ be the three assembled row maps.
With $p$ a grid point and $\omega_p=\prod_j w_{p_j}$, compute
\[
       (W')^\T\diag(\omega)\big((UA)\odot(VB)\big).
\]
The test matrix is formal. Only the two inputs are multiplied.
At block side $k$ each scalar product becomes an ordinary $k\times k$
product in the given order, and the full order is $qk$.

To count the retained points, replace all values $3,\ldots,t+1$ by
one ordinary symbol of multiplicity $z=t-1$. Slot $s$ necessarily
vanishes at value $s$ on each active label. Hence the set of labels
taking value $s$ must lie in one of its omission pairs. Checking this
for each of the $4^6$ patterns and counting by the number of ordinary
symbols gives
\begin{equation}\label{eq:R}
 R=16+168z+372z^2+312z^3+114z^4+18z^5+z^6.
\end{equation}
This is the product budget after structural pruning. It does not use
any further cancellations among present rows. At $t=2$ we keep
1,001 points, more than the 512 ordinary products of order eight.

\section{Choosing the conductances}\label{sec:weights}

The three distinguished points are the slots. On every label give
them weights
\begin{equation}\label{eq:w}
    w=(-m,-m,m,\epsilon_1,\ldots,\epsilon_z),\qquad
    \epsilon_i\in\{-1,1\},\qquad \sum_i\epsilon_i=m.
\end{equation}
Choose $m>0$. Thus $1\le m\le z$ and $m\equiv z\pmod{2}$. No change to the omission
table or product count is needed. The point $y$ used for a sum of
digit entries in \eqref{eq:pd} will be called the pivot of that map.
At the pivot a $P$ row has one coefficient of modulus one and $z$
of modulus $1/m$. A $D$ row has $t$ coefficients of modulus $1/m$.
A large $m$ keeps those sums small. It also gives a large multiplier
to every product taken at an exceptional point. Which effect wins
depends on what we ask of the error.

\subsection{An absolute bound}

For a fixed output entry let $E_{ij}$ be the sum of absolute values
of all its scalar coefficients before any cancellation. Expand the
three row sums separately, keep each grid point separate and expand
the input forms in their entries. Set $E=\max E_{ij}$. If every
path coefficient is perturbed by at most a fraction $\delta$ of its
magnitude and all input entries are bounded by one, the entrywise
error is at most $\delta E$. This metric counts multiple appearances
of an entry. It is sensitive to the expansion chosen.

\begin{theorem}\label{th:path}
For the cycle with \eqref{eq:w}, uniformly in $m$,
\[
                    E=\Theta(t^5/m^3).
\]
In particular $m=z$ gives the smallest possible order of growth, since
the product of all-ones inputs has entries $2t^2$.
\end{theorem}
\begin{proof}
Fix one triple of row choices. The absolute sum factors over the six
labels. For a particular label write $(a,b,c)$ for the three slots
omitting that label in the respective three rows. The first slot
actually omits it if $a=0$, the second if $b=1$, the third if $c=2$.

When $c\ne2$, the weighted test column has absolute sum two and vanishes
at point 2. A surviving input pivot at 1 requires the other input to
omit the label, and likewise at 0. The factor costs $O(t/m)$ if
$(a,b)=(2,1)$ or $(0,2)$ and $O(1)$ otherwise. When $c=2$, the
ordinary points contribute $z$ and the exceptional points cost $O(t)$
unless both inputs pivot at 2. This requires $(a,b)=(1,0)$ and costs
$O(t^2/m)$.

There are exactly two $c=2$ labels. Count one mark for each extra
factor $t/m$ in the preceding rules. Reading the table of eight rows,
the numbers of triples with zero through three marks are
$176,200,96,40$ respectively. These small counts can be reproduced
by looping over all triples, locating each label in each row and
applying the two preceding tests. At most $8\cdot8\cdot2$ triples
read a fixed output block. This proves the upper bound.
For the triple $(000,111,100)$ and test digits $(0,0,1,0)$ the
six local sums, in label order, are bounded below by
\[
                 1,\quad t/m,\quad 2t,\quad t/m,\quad 1,\quad t^2/m .
\]
Their product proves the lower bound. The estimates depend only on
absolute weights, so they also cover alternating signs at $m=1$.
\end{proof}

\subsection{An independent noise calculation}

Write the squared weights of Section~\ref{cir:trade} in terms of
the three coefficient arrays $U_p,V_p,W_p$, including the point
weight in $W_p$. For order $q$ set
\begin{equation}\label{eq:phi}
 \Phi=\sum_p\norm{U_p}^2\norm{V_p}^2\norm{W_p}^2,\qquad
                 \rho=\sqrt{\Phi/q^3}.
\end{equation}
The sum of products of unsquared norms is the mass in the continuous problem and a classical growth measure \cite{dai}. The squared version $\Phi$ is the coefficient functional of Xie et al.~\cite{xie}. We use
a simple noise model to separate it from the rounding errors of a
particular implementation. The two inputs are independent, each with independent centered
entries with variance one. Multiply each scalar product of the two
forms by $1+\xi_p$, where the $\xi_p$ are independent of each other
and the inputs, centered and of variance $v$. All linear maps are
exact. Then
\[
 \mathbb E\norm{\widehat C-AB}^2=v\Phi,\qquad
 \mathbb E\norm{AB}^2=q^3 .
\]
Indeed all cross terms disappear on averaging the noise, and each
linear form has second moment equal to the squared norm of its
coefficient array. Thus $\sqrt v\,\rho$ is a ratio of root mean
squares. It is not a bound for rounding in a GPU matrix product.

The distinction from $E$ is important. Here we add the rows of a
slot \emph{before} squaring its norm. Coefficients of the same block
may interfere. Classical multiplication has $\rho=1$. For any
$R$-term algorithm, pairing its decomposition with the multiplication
tensor gives $q^3\le\sum_p\norm{U_p}\norm{V_p}\norm{W_p}$ by the
Frobenius product inequality. Cauchy--Schwarz gives $\rho\ge\sqrt{q^3/R}$.

\begin{theorem}\label{th:rms}
Uniformly in \eqref{eq:w} as $t$ grows,
\[
                  \rho=\Theta(t/m^2+m^2/t).
\]
In this family the amplification remains bounded exactly when
$m=\Theta(\sqrt t)$.
\end{theorem}
\begin{proof}
Each block occurs twice in a slot, so its squared norm costs at most
twice the sum of the two individual squared norms. Applying this at
all three slots bounds $\Phi$ by eight times a sum over the 512 triples.
Each summand factors into six local sums of squared row norms with
weights $w_y^2$. A pivot row has squared norm $1+z/m^2$ for $P$ and
$t/m^2$ for $D$. Other rows have squared norm at most one.

If $m^2\le t$, a local sum is $O(t)$ unless two slots pivot at one
point. The slot named by that point must omit the label for this to
contribute. The three cases for $(a,b,c)$ are $(0,2,1),(2,1,0),(1,0,2)$.
They cost $O(t^2/m^2)$. Counting these cases over the six labels
gives respectively 296, 144 and 72 triples with zero, one and two
such labels. Thus $\Phi=O(t^8/m^4)$. If $m^2\ge t$, input row norms
are bounded. On a test-active label the weighted squared row norms
of $D$ sum to $2t$ by \eqref{eq:pd}. On an omitted label the sum is
$3m^2+z$. Thus $\Phi=O(t^4m^4)$.

For matching lower bounds take $a,b,c,d$ to be distinct ordinary
symbols, with $(z)_4=z(z-1)(z-2)(z-3)$ choices. The following two
witnesses use the displayed bit order $j_0,i_0,h_0$.
\begin{center}
\begin{tabular}{ccc}
\toprule
Grid values in order & Chosen rows & Contribution at least\\
\midrule
$(0,a,2,b,c,d)$ & $(000,110,001)$ & $m^4(t/m^2)^4$\\
$(a,2,b,c,2,d)$ & $(000,010,000)$ & $m^4$\\
\bottomrule
\end{tabular}
\end{center}
For the first witness the chosen input and test rows have one, two
and one pivots respectively. The other occurrence of each input
block is orthogonal on the second digit of $A$ and third digit of $B$,
since it selects a different ordinary symbol. The other test occurrence
vanishes on label 2. For the second witness $A$ has exceptional
copies and $B$ has $P$ pivots on labels 1 and 4. The companion input
rows are orthogonal on the second and first digit respectively, and
the companion test row vanishes on label 1. These facts are direct
substitutions in the table. Other blocks have disjoint supports.
Multiplying by $(z)_4$ proves both lower bounds for large $t$.
\end{proof}

\subsection{The leading constant}

The two bounds distinguish exponents. They leave an interesting
engineering question. How big should the multiplier of $\sqrt t$ be?

\begin{theorem}\label{th:limit}
If $m^2/t\longrightarrow\lambda>0$, then
\[
 \lim_{t\to\infty}\frac{\Phi}{t^6}
 =F(\lambda)=\frac{216}{\lambda^2}+\frac{1656}{\lambda}
            +5116+4440\lambda+956\lambda^2 .
\]
The unique minimizer gives $m/\sqrt t\to0.80076628\ldots$ and
$\rho\to37.85499\ldots$.
\end{theorem}
\begin{proof}
Use a word of length six with symbols $0,1,2,*$. The asterisk denotes
an ordinary point. If there are $h$ exceptional labels, the squared
weight is $m^{2h}$. The $(z)_{6-h}$ assignments of distinct ordinary
values therefore have total weight tending to $\lambda^h$ after division
by $t^6$. Repeated ordinary values give $o(1)$ since the row norms
stay bounded. It remains to add finitely many limiting Gram entries.

Here are full instructions for the integer calculation. For a slot $s$
and a digit on an axis with omitted slot $b$, the pivot is $p=3-s-b$.
Delete any row with an active label at $s$. For each remaining row
use the following inner products between its axis row and the matching
axis of another occurrence of the same block. Set $x=1/\lambda$ and
$\eta=(-1,-1,1)$.
\begin{center}
\begin{tabular}{lcc}
\toprule
Two physical values & primal $P$ & dual $D$\\
\midrule
Two ordinary values at labels $j,k$& $\mathbf1_{j=k}$&$\mathbf1_{j=k}$\\
Exactly one ordinary&0&0\\
$p,p$&$1+x$&$x$\\
$b,b$&1&0\\
$b,p$ or $p,b$&$-\eta_b\eta_p$&0\\
\bottomrule
\end{tabular}
\end{center}
These are the limits in \eqref{eq:pd}. In particular the ordinary
overlap with a pivot is at most $1/m$. For each slot form a polynomial
$S_s(x)$ by the following loop.
\begin{quote}\small
For every ordered pair of surviving rows reading the same block,
multiply their two signs and the four table entries in digit order.
Add the resulting polynomial to $S_s$.
\end{quote}
For each word add the coefficient of $x^i$ in $S_0 S_1 S_2$ to bin
$h-i$. For the $4^6$ words the nonzero bins are
\[
\begin{array}{c|rrrrr}
h-i&-2&-1&0&1&2\\\hline
 &216&1656&5116&4440&956 .
\end{array}
\]
The independent integer loop in \code{asymptotic.py} also checks
the alternative signs described below.

Finally $F(\exp u)$ is strictly convex and diverges at both ends.
The critical equation is
\[
             239\lambda^4+555\lambda^3-207\lambda-54=0.
\]
Substitution brackets its positive root between $0.641226643104337$
and $0.641226643104338$. Use $\rho^2=\Phi/(8t^6)$ for the stated limit.
The bounds of Theorem~\ref{th:rms} keep finite minimizers in a compact
interval of positive $\lambda$, so their subsequential limits minimize
$F$ as well.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.051cm]
\draw[ink,->] (0,30)--(8.5,30) node[right] {$m/\sqrt t$};
\draw[ink,->] (0,30)--(0,110) node[above] {$\rho$};
\foreach \a in {40,60,80,100}{\draw[gray!35] (0,\a)--(8,\a);\node[left,ink] at (0,\a) {\small \a};}
\foreach \a in {.5,1,1.5,2}{\draw[ink] (4*\a,30)--(4*\a,28) node[below] {\small \a};}
\draw[very thick,sea,domain=.27:2,samples=90,smooth,variable=\u]
 plot ({4*\u},{sqrt(27/(\u^4)+207/(\u^2)+639.5+555*(\u^2)+119.5*(\u^4))});
\fill[clay] (3.203,37.855) circle(2.8pt);
\draw[clay] (3.203,37.855)--(3.203,60) node[above] {\small minimum at $0.801$};
\end{tikzpicture}

{\small The limiting amplification. Both ends of the curve are expensive.}
\end{center}

For example, $t=16$ gives $z=15$. Choose $m=3$ and nine positive
ordinary signs and six negative ones. With the signs in the table
of Section~\ref{sec:cycle}, the absolute bound falls from $22\,050\,240$
for alternating weights to $1\,591\,332$. The corresponding $\rho$
falls from $108.09$ to $34.67$. Taking $m=15$ improves the bound to
$731\,128$ while raising $\rho$ to $163.11$. The two objectives can
make opposite recommendations for the same circuit.

\section{Comparison with binary recursion}\label{sec:compare}

At order two the classical step has $\Phi=8$, the Strassen
signs~\cite{strassen} give $32$ and the sharp real rank-seven
lower bound is $200/9$~\cite{xie} (Section~\ref{cir:trade}).

\begin{corollary}\label{cor:binary}
At each of the four orders in the table there is a real scheme with
both fewer products and smaller $\Phi$ than any full binary tree that
substitutes rank-seven formulas down to scalars. Each node may choose
its own exact real rank-seven formula in its local coordinates.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$t$&$q$&$m$&Grid products&Binary products&Grid $\rho$&Binary $\rho$ floor\\
\midrule
8&128&3&820,325&823,543&32.94&35.72\\
16&512&3&31,969,861&40,353,607&34.67&99.23\\
32&2,048&5&1,517,767,301&1,977,326,743&36.40&275.64\\
64&8,192&7&82,262,699,269&96,889,010,407&37.21&765.66\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
At depth $d$ there are $7^d$ products. In a pure substitution the three
coefficient vectors of any child term are tensor products with its
parent vectors. Squared norms multiply. Summing first over each
child and then over the parent gives $\Phi\ge(200/9)^d$ by induction.
The normalized floor is $(5/3)^d$ at $q=2^d$.

For the grid use \eqref{eq:R} and the following exact version of the
Gram loop. Here the sign convention changes from the displayed table of Section~\ref{sec:cycle}. To allow a shared partial sum, on odd-parity rows use in
each slot $s$ the sign $(-1)^{c_{s-1}\oplus c_{s+1}}$ with cyclic
subscripts. All even rows keep positive signs. Substitution in the
four pairs verifies cancellation and each diagonal has sign one.
Replace the limiting Gram entries by dot products of actual rows of
\eqref{eq:pd}. Ordinary-to-ordinary factors impose equality of their
digit symbols. A pivot-to-ordinary factor can contribute one ordinary
sign. To sum the symbols, merge equalities into components. For each
component of even sign degree multiply by $z$, and for odd degree by
$\sum\epsilon_i=m$. The remaining operations are rational. The table rounds the noise factors. In table
order the four values of $\Phi$ are
\[
 \frac{1658351100184}{729},\quad
 \frac{4356477087752}{27},\quad
 \frac{177804194578132824}{15625},\quad
 \frac{261148942500351208}{343}.
\]
This proves the strict inequalities without rounding. The script
\code{compare.py} tries all admissible $m$ at these orders.
\end{proof}

This comparison persists under tensor powers, since the two measures
multiply. For example $q=512^j$ admits $31\,969\,861^j$ products and
a factor below $34.68^j$ against the binary floor $(5/3)^{9j}$.
The comparison has a precise scope. It does not cover further mixing
of different branches, a larger base tensor or stopping at larger
leaves. One grid on its own eventually loses on product count. At
$t=128$ it already uses $4\,820\,865\,169\,925$ products against
$4\,747\,561\,509\,943$. No exponent record is implied.

\subsection{Paying for the linear maps}

A change of weight could cost one scale per point. The following
implementation pays only $O(t^4)$ extra per scalar grid. Each slot has
four distinct input blocks. Transform a block along its four active
axes once. Its two occurrences differ only by address and sign.
Strip the denominator from every $D$ row and remember one factor
$m^{-1}$ per exceptional $D$ value. At a $P$ pivot, scale the ordinary
subtotal once before adding the exceptional digit. What is left of the
absolute point weight is a power of $m$.

Group the six labels into the pairs $(0,1),(2,3),(4,5)$, one per
slot. Allocate every exceptional hit outside group 2 to slot 2 and
every hit inside group 2 to slot 1. A slot's allocation is independent
of its own group. Rows omitting the same member of that group can
therefore still be added before filling in the missing coordinate.
For each transformed entry, prepare one copy for every required
nonzero net exponent. There are at most a constant number, since
there are only six labels. Apply the sign of the product weight to
the product. Transpose the test circuit to read out the result.

For clarity we give the additional charges for an uncut grid with
$m>1$, relative to the sign-only circuit of \cite{tt}. They include
scales and lost reuse of partial sums. Each row lists coefficients
in increasing powers of $z$.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
Slot & $1$ & $z$ & $z^2$ & $z^3$ & $z^4$\\\midrule
$A$&8&80&68&16&0\\
$B$&12&124&140&56&4\\
$Z$&8&96&136&48&4\\\bottomrule
\end{tabular}
\end{center}
To reproduce the count, enumerate the $4^6$ address patterns, discard
the dead ones and record each tuple (slot, block, four active values,
net exponent) just once. Each ordinary active value gives a factor
$z$. Trace the required entries backwards through the four axis
passes and charge each needed $P$ pivot once. A pair of projected
partial sums previously shared is retained only if the two allocation
counts agree. The order of the passes and all finite address tests
are specified in \code{heavy.py} and \code{routed.py}. The latter
also executes the transposed program on integer matrices.
The charges are upper bounds for a particular schedule.

A side-$k$ classical leaf costs $k^2(2k-1)$, a block addition or
nonunit scale costs $k^2$, and a sign or a copy is free. At $t=16$
and $k=8$, the extra charge is $57\,083\,392$ operations. This
raises the total from $39\,972\,019\,008$ to $40\,029\,102\,400$
for matrices of order $4\,096$. For comparison, take
\[
 T_c(n)=\min\{n^2(2n-1),\ 7T_c(n/2)+c(n/2)^2\},\quad T_c(1)=1.
\]
At the same order $T_{18}=54\,134\,584\,512$ and
$T_{12}=49\,002\,877\,248$. This is an arithmetic comparison with
a stopping rule. The binary noise floor above refers to full depth
on the block indices. These two controls answer different questions.

For readers rebuilding the total, the three map prices before scales at
even $t$ are $L,L,L+R-q^2$, where
\[
\begin{split}
 H_0&=104z+364z^2+376z^3+146z^4+22z^5+z^6,\\
 L&=H_0+4z(2+20z+17z^2+4z^3)-2z^2((z+2)^2-2).
\end{split}
\]
Here $H_0$ counts the partial sums plus the final join. Project each
group of rows by dropping its common omitted label and count one
less than the number of live inputs at each nonempty projected address.
Charge a join at a retained point when both sums are present. The
second term counts required digit sums in pass order $(1,2,0,3)$
for the inputs and $(0,3,1,2)$ for the test, starting at zero.
The final term credits one repeated pair for each of two group
members, two free ordinary symbols and two further symbols avoiding
the slot and simultaneous repetition of either other exceptional
symbol. Reversing the test circuit interchanges input and output
counts, giving the $R-q^2$ correction by summing indegrees minus one.
The total price before the extra charges is
$k^2((2k-1)R+3L+R-q^2)$.

\subsection{A uniform saving for the weighted grid}\label{sec:uniform}

We can now improve the earlier $24.17\%$ guarantee~\cite{tt}.
There are two useful choices. The layout just priced works at
odd as well as even digit lengths, and sometimes the right place
for a single Strassen level is \emph{above} the grid.

Keep the competitor of~\cite{tt}. A tree can stop at a classical
dot product, pad, partition the triples into rectangular boxes
and merge their outputs, or take seven independent children at
least as large as the rounded half dimensions $A,B,C$. A split
pays at least $(c-1)(AB+BC+AC)+3AC$ for its maps. With $c=6$
this counts five additions on each input and eight on the output.
Each child can choose again. On square inputs the lower bound
of~\cite{tt} for such trees is $H_c(n)=D_c(n)-cn^2$, where
\[
 D_c(n)=\min_{j\ge0,\ j\in\mathbb Z}
 \{2n^3(7/8)^j+(c-1)n^2(7/4)^j\}.
\]
Write $H=H_6$. As before we count real operations, including
nonunit scales, with free signs and copies.

\begin{theorem}\label{thm:weightedstop}
At every integer order $n\ge8,192$ there is a dense circuit
using at least \textbf{24.73\%} fewer operations than every such
standard Strassen tree. With the competitors' map charges lowered
to $c=5$ and $c=4$, the same circuits save at least $21.09\%$
and $16.93\%$, respectively.
\end{theorem}

\begin{proof}
Let $b$ be the classical leaf side and $q=2t^2$. Use weight
parameter five for even $t$ and four for odd $t$. Both satisfy
\eqref{eq:w} in the range below. Before the nonunit scales, the
address tests for the additions in $L$ depend only on which
symbols are exceptional. At odd $t$, use $L$ as this unscaled
count, dropping the former odd-weight scales and restoring the
aliases they prevented. Then charge the routed scales and lost
aliases in the three rows above for either parity. This gives the price
for a core of side $s=qb$, namely
\[
 C(t,b)=b^2\big(2bR+3L-q^2+28+300z+344z^2+120z^3+8z^4\big).
\]
Here $R$ is given by~\eqref{eq:R}. In particular the scale bill
applies even when the ordinary signs do not balance to one.

We specify the finite check so that it can be repeated with
integer arithmetic. For $20\le t\le48$ and $4\le b\le16$ retain
the least price at each distinct $s$. At order $n$ try the four
largest sides below $n$ and the four smallest at least $n$.
For $s\ge n$ pay the full padded cost. For $s<n$ write $d=n-s$
and pay
\[
 C(t,b)+s^2+E(d,n,n)+E(s,d,n)+E(s,s,d)-n^2 .
\]
As in~\cite{tt}, the shifted cost $E$ includes the output size
so these three boxes can be summed with the core. They partition
the remaining triples by the first index outside the core. With
$u,v,w$ the floor halves of $x,y,z$, set
\[
 E(x,y,z)=\min\{2xyz,\,
 7E(u,v,w)+5(uv+vw+wu)+2(xyz-8uvw)\}.
\]
Omit the split if a half vanishes. This is an ordinary Strassen
split on the even part and direct multiplication on the remainder.
Shifting the output changes its coefficient from eight to
$8-7+4=5$.

Let $F(n)$ be the least of the eight bills. In the interval
$8,192\le n\le32,764$ use $U(n)=F(n)$, except that we also try
$7F(h)+18h^2$ if $h=\lceil n/2\rceil\ge8,192$. This extra
choice lowers the price at 12,564 of the 24,573 orders.
Here are upper bounds, rounded up in units of $10^{-4}$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
 & $c=6$ & $c=5$ & $c=4$\\
\midrule
$10^4 U(n)/H_c(n)$ &7527&7891&8307\\
$10^4 (U(n)+(205/16)n^2)/D_c(n-1)$ &7540&7910&8325\\
\bottomrule
\end{tabular}
\end{center}
For each argument $x$, start at $j=0$ and increase $j$ while
$2x>6(c-1)2^j$. This compares consecutive terms of $D_c(x)$.
Evaluate the two ratios by cross multiplication and retain the
maxima. For example both standard maxima occur at $11,916$,
where the padded core $(t,b)=(26,9)$ costs $813,344,148,747$.

Above the interval put $h=\lceil n/4\rceil$ and use the
48-product order-four formula with 410 additions given
in~\cite{tt}. Thus $U(n)\le48U(h)+410h^2$. Put
$V(n)=U(n)+(205/16)n^2$. Since $n\le4h$,
\[
 V(n)\le48V(h),\qquad
 D_c(n-1)\ge D_c(4(h-1))=49D_c(h-1).
\]
The equality shifts the minimizing depth by two. Multiplying
the second row of the table by $48/49$ gives less than the
first in each column. Thus after at least one step
$V(n)\le\beta D_c(n-1)$, where $\beta$ is the first entry in
that column divided by $10^4$. Since $205/16\ge c\beta$ and
$D_c$ is increasing, $U(n)\le\beta H_c(n)$.
\end{proof}

\subsection{Carrying the dense arithmetic bound through a mask}\label{sec:through}

Suppose now the competitor also knows the mask. Allow it an
independent such tree for each admissible path and charge only
the additions needed to sum the paths by destination. This
control skips all structural zeros. We can price the improvement
from substituting cubes and using a better inner circuit.

\begin{corollary}\label{cor:masked}
For $N$ paths, $D$ reachable outputs, $m$ signed substitutions
and any certified inner cost $U(k)$, the ratio of our cost to
that of every such path program is at most
\[
 \frac{(N-m)U(k)+(N-D+14m)k^2}{N H(k)+(N-D)k^2}.
 \tag{*}\label{eq:maskedprice}
\]
For outer order ten, tridiagonal left factor and every block
side $k\ge8,192$, the guaranteed savings are at least
$31.42\%$, $29.59\%$ and $29.41\%$ with a general, upper
triangular and tridiagonal right factor respectively.
\end{corollary}
\begin{proof}
The denominator counts the $N$ trees and $N-D$ merges. Apply
Proposition~\ref{cir:frontier} for the numerator. After substituting
$0.7527H(k)$, divide through by $k^2$. The resulting ratio
decreases with $H(k)/k^2$, which is nondecreasing as the minimum
of increasing affine functions of $k$. Thus use
$H(8,192)=379,244,081,472$. The triples $(N,D,m)$ are
$(280,100,25)$, $(154,64,10)$ and $(80,44,5)$ respectively.
\end{proof}

The comparison assumes independent trees. Rectangular calls
combining paths and forms shared across paths can fall outside
this class. The table prices the weighted grids including their maps.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Inputs & $n=10,240$ & $20,480$ & $40,960$ & $81,920$\\
\midrule
General, general & 28.35\%&28.35\%&29.73\%& ---\\
Tridiagonal, general &19.82\%&30.16\%&32.61\%&33.94\%\\
Tridiagonal, upper &17.72\%&28.32\%&30.82\%&32.18\%\\
Tridiagonal, tridiagonal &17.51\%&28.13\%&30.64\%&32.01\%\\
\bottomrule
\end{tabular}

{\small Lower bounds on real operations saved, rounded down.
The first row compares a whole dense product with $H(n)$.
The other rows use ten blocks per side and~\eqref{eq:maskedprice}.}
\end{center}

To reproduce the first row use $t=32$ and weight parameter five in the
formula~\eqref{eq:w}, with leaf sides five and ten. The bills
are $505,508,808,975$ and $3,539,802,536,900$.
At 40,960 take 48 copies of the first circuit and add
$410\cdot10,240^2$ for the outer order-four maps~\cite{tt}.
This gives $24,307,414,446,800$ against $H(40,960)=
34,593,151,672,900$. A single weighted grid with leaf side twenty
saves only 23.96\% after rounding down. Choosing where to stop
still matters.

In the three masked rows set $k=n/10$. For $k=1,024,2,048,4,096$
use $t=16$, weight parameter three, and leaves of side two, four
and eight. At $k=8,192$ use $t=32$, weight parameter five and
leaves of side four. The four inner bills, including the extra
map charges, are respectively
\[
 967,265,572,\quad 5,915,133,392,\quad
 40,029,102,400,\quad 274,957,084,112 .
\]
For example at order 20,480 the tridiagonal by general product
costs $255\cdot5,915,133,392+530\cdot2,048^2$ against a path
lower bound of $2,163,118,456,320$. Section~\ref{gpu:identity} identifies which of these substitutions
the timed programs actually use.

\section{What if the eight products are independent?}\label{sec:indep}

The cycle reuses blocks to cancel four pairs of mixed contractions.
Give every row independent inputs and a test matrix of order $t^2$.
A surviving partition now has distinct block variables and its digit
tensor factors into six pairings up to permutation. One pairing must
vanish. To meet the extra space requirement of Theorem~\ref{th:mixed}
we can widen a single label.

At label 5 take two banks of $t$ digit points and two pivots, with
weights $(+1)^t,(-1)^t,+1,-1$, where exponents denote repetitions.
Give each row a bank. Its two active slots use opposite pivots, with
the lower-numbered slot using the pivot bit in the table. For a digit
point $a$ and pivot $p$ use the centered vector
$e_a-(w_a/w_p)e_p$, multiplying it by $1/w_a$ for the higher slot.
Same-row partners pair to the identity. Different banks with
different pivots have disjoint support.
\begin{center}
\begin{tabular}{cccccc}
\toprule
Row&$O_0$&$O_1$&$O_2$&Bank&Pivot\\\midrule
0&35&02&14&0&0\\
1&12&45&03&1&1\\
2&15&23&04&0&0\\
3&25&04&13&0&1\\
4&24&05&13&1&1\\
5&13&25&04&1&0\\
6&12&34&05&0&1\\
7&34&02&15&1&1\\
\bottomrule
\end{tabular}
\end{center}
Labels 3 and 4 are ordinary weighted filters. At label $s=0,1,2$
the slot $s$ is always active. This allows a shorter filter. Use
$t+1$ unit weights, choose a different pivot $p$ for each of the
two possible partners and enumerate the other points $v_i$.
The always active slot uses $e_{v_i}-e_p$, the partner $e_{v_i}$.
Only the always active slot can ever occur alone, so its zero mean
suffices. A triple omission is impossible there.

The mixed partitions, in row numbers, are
\[
 (070),(166),(225),(334),(443),(552),(611),(707).
\]
At label 5 the two active factors in each use different banks and
different pivots. This proves the identity for arbitrary $t$.
Counting points by occupied slots as before gives
\[
             12+116z+282z^2+274z^3+124z^4+26z^5+2z^6 .
\]
The two programs \code{independent.py} and \code{independent_centers.py}
test the coefficient factorizations and execute small integer examples.
The second also searches this two-bank rule with at least three
always active slots on distinct ordinary labels. It finds 4,022
assignments after its symmetry reductions with three such labels
and none with four or five. Comparing coefficients in $t-2$ certifies
the displayed count as a minimum in that search.

\paragraph{Pricing the remaining two products.}
At $t=16$ the eight independent products have side 256. Our formula
uses $49\,792\,452$ products. The six-row independent grid of \cite{tt}
plus two classical products needs $62\,383\,283$. But giving the two
remaining products to Strassen lowers the control to $40\,358\,453$.

There is a whole-family obstruction here. Restrict to one split label
as above, with the other five using our ordinary or always-active
filters. Charge every structurally live point. In slot $s$ let $n_s$
count the rows omitting the split label. Their other omitted labels
must be distinct. Otherwise a row can replace that slot in a diagonal
without encountering a zero pairing. For the same reason, among rows
using a particular bank the active omission pairs in a given slot
must be distinct. On the shorter filters, a change of partner still
gives an invertible pairing, since the centered space pairs
nondegenerately with any complement of the constants.

Let $r_{bs}$ count the rows of bank $b$ omitting the split label in
slot $s$, and $r_b=\sum_s r_{bs}$. At a digit in bank $b$, at least
\[
 v_{bs}=\max\bigl(n_s,\ \min\{j:\tbinom j2\ge r_b-r_{bs}\}\bigr)
\]
labels can bear a single exceptional value for slot $s$. In that bank
at least $2r_b$ pairs of exceptions can occur in one slot. For two
different slots one can use at least $v_{bs}v_{bu}-\min(v_{bs},v_{bu})$
choices. Enumerating $0\le n_s\le5$, $\sum n_s=8$ and
$0\le r_{0s}\le n_s$ with both banks used gives at least 18 single
and 52 double exceptions across the two banks. In the same bank, two active maps pair to a nonsingular diagonal plus a matrix of rank at most one, which cannot vanish for $t\ge2$. A single bank cannot
remove a mixed partition, which always exists by the six-label
omission bound in \cite{tt}. Ignoring pivots and higher terms therefore
leaves the lower bound $t(2z^5+18z^4+52z^3)$.
Subtract the six-row price $6+93z+232z^2+216z^3+89z^4+16z^5+z^6$
and call the difference $D(t)$. One has $D(16)>2\cdot7^8$, and all
coefficients of $D(2t)-49D(t)$ in $t-16$ are positive. Thus the
hybrid wins for every power of two $t\ge16$ in this model.
This is a reason to preserve the repeated inputs in an actual
matrix multiplication whenever possible.

\chaptermarking{V \quad Which products would we run?}
\section{Two-method tests of the recovered products}\label{gpu:pairs}

Starting at the order tested in~\cite{tt}, we compare general ($G$),
block tridiagonal ($T$) and block upper triangular ($U$) factors.
Write $n=qk$ for $q$ blocks per side of width $k$. Here each mask
has $q=10$ and full diagonal blocks.

\paragraph{Against the same Strassen schedule.}
We test each candidate separately against HS2. The two methods
receive identical dense arrays, zeros included. HS2 applies three
Strassen levels to each of two horizontal strips.
For $GG$ we test the cyclic order-20 schedule D2 on both devices
and its fused change of means on CUDA (Section~\ref{sec:mean}).
For $TG,TU,TT$ we use the signed packing of Section~\ref{cir:tile}.

\begin{center}\small
\begin{tabular}{@{}lrlrrrrr@{}}
\toprule
& & &\multicolumn{2}{c}{GPU time (ms)}&\multicolumn{2}{c}{Time saved}& GPU\\
\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Device & $n$ & Case & Ours & HS2 & GPU & Wall & wins\\
\midrule
M5 & 10,240 & $GG$ D2 & 768.42 & 823.74 & $8.62\%$ & $8.67\%$ & 24/24\\
 & & $TG$ & 357.39 & 844.38 & $57.75\%$ & $57.67\%$ & 16/16\\
 & & $TU$ & 201.46 & 846.25 & $76.37\%$ & $76.11\%$ & 16/16\\
 & & $TT$ & 107.31 & 831.09 & $87.20\%$ & $87.06\%$ & 16/16\\
\addlinespace
A6000 & 10,240 & $GG$ D2 & 93.66 & 87.66 & $-5.93\%$ & $-5.93\%$ & 0/16\\
 & & $TG$ & 37.41 & 88.47 & $57.75\%$ & $57.73\%$ & 16/16\\
 & & $TU$ & 21.21 & 88.37 & $75.96\%$ & $75.92\%$ & 16/16\\
 & & $TT$ & 11.65 & 88.42 & $86.85\%$ & $86.82\%$ & 16/16\\
\addlinespace
A6000 & 20,480 & $GG$ D2 & 565.02 & 626.30 & $9.94\%$ & $9.94\%$ & 16/16\\
 & & $GG$ fused & 588.05 & 631.47 & $6.62\%$ & $6.62\%$ & 16/16\\
 & & $TG$ & 254.72 & 630.72 & $59.65\%$ & $59.65\%$ & 16/16\\
 & & $TU$ & 143.65 & 629.44 & $77.21\%$ & $77.21\%$ & 16/16\\
 & & $TT$ & 76.33 & 630.57 & $87.90\%$ & $87.89\%$ & 16/16\\
\bottomrule
\end{tabular}
\end{center}

For candidate $X$ and control $Y$ we pair times on the same input
within round $r$ and report
\[
  S(X,Y)=100\,\operatorname{median}_{r}\big(1-t_{X,r}/t_{Y,r}\big)
  \quad\text{in percent}.
\]
Time columns give separate medians. A negative saving means the
candidate took longer. After one warm-up per method each input gets
four consecutive pairs of rounds, reversing the order in each pair.
Seeds 20261222 and 20261223 supply two Gaussian input pairs per case.
The M5 dense replay adds the third original seed 20261224.
We use the latest complete session per pair. The package supplies D2
and the M5 masks. The two-seed CUDA mask repeats used card 1,
the dense runs card 0. The fused change of means has its own run.

\paragraph{What did we gain?}
Of 1,000 dense block paths, $TG,TU,TT$ leave 280, 154 and 80.
Signed packing reduces these to 255, 144 and 75 products.
The savings over HS2 include both effects.

\subsection{If both sides know the mask}

To isolate the gain from replacing eight paths by seven gates,
we replace HS2 by all admissible paths in fresh pairs. We keep the
inputs, signed circuit, memory allowance and round orders. Both
methods skip forbidden products and write the full dense answer.

\begin{center}\small
\begin{tabular}{@{}lrlrrrrr@{}}
\toprule
& & &\multicolumn{2}{c}{GPU time (ms)}&\multicolumn{2}{c}{Time saved}& Wins in 16\\
\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Device & $n$ & Inputs & Signed & Paths & GPU & Wall & GPU, wall\\
\midrule
M5 & 10,240 & $TG$ & 385.85 & 402.64 & $5.94\%$ & $5.55\%$ & 14, 14\\
 & & $TU$ & 206.49 & 209.44 & $2.30\%$ & $2.58\%$ & 10, 9\\
 & & $TT$ & 122.09 & 131.73 & $7.12\%$ & $8.16\%$ & 11, 10\\
\addlinespace
A6000 & 10,240 & $TG$ & 37.30 & 38.60 & $3.27\%$ & $3.29\%$ & 16, 16\\
 & & $TU$ & 21.12 & 21.69 & $2.86\%$ & $2.84\%$ & 16, 16\\
 & & $TT$ & 11.52 & 11.63 & $1.05\%$ & $1.10\%$ & 15, 14\\
\addlinespace
A6000 & 20,480 & $TG$ & 254.63 & 270.07 & $5.82\%$ & $5.82\%$ & 16, 16\\
 & & $TU$ & 143.44 & 149.84 & $4.04\%$ & $4.04\%$ & 16, 16\\
 & & $TT$ & 75.47 & 78.63 & $3.89\%$ & $3.89\%$ & 16, 16\\
\bottomrule
\end{tabular}
\end{center}

At 10,240 each seed favored packing in median GPU time for every
mask and device. The lead varied more on Metal. For $TU$ the M5
gave five wins in eight rounds per seed, saving 1.61\% and 3.46\%.
CUDA gave eight wins each and savings of 2.72\% and 2.91\%.
At 20,480, product counts fell by 8.93\%, 6.49\% and 6.25\% for
$TG,TU,TT$. Packing won all 48 CUDA rounds on both clocks.

\paragraph{The execution plan.}
For each of five consecutive output row pairs $i,i+1$, take inner
indices $i,i+1$ and pair their common columns in increasing order.
This gives five substitutions per row pair for $TG$ and one
for $TT$. For $TU$ the successive counts are $4,3,2,1,0$.
Keeping every path outside these cubes realizes the counts of
Corollary~\ref{cor:masked}.

For each pair form two batches of at most 60 blocks, issue one
batched Metal Performance Shaders (MPS) or cuBLAS call and unpack,
writing zeros as needed. Each output belongs to one batch.
The three batch arrays take at most $3\cdot60\cdot4k^2$ bytes,
720 MiB at order 10,240. With inputs and answer they fit the
original 1,993.25 MiB allowance, quadrupled at twice the order.
FP64 references and library allocations are separate.

These calls use whole blocks. Section~\ref{gpu:identity} separates
this choice from the inner grid bound. Other banded kernels remain
possible.

\subsection{Which dense formulas survive the two-method test?}

At $n=3,072$ with no zeros to skip, we separately paired the
25-product tetrahedral law and the 23-product BILR dictionary
formula, both with blocks of side $n/3$, against one Strassen
level (S1), seven products of side 1,536. All three share the
packing, batched multiplication and recovery code. Seeds 29511
and 29513 each gave four reversed pairs.

\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
& &\multicolumn{2}{c}{GPU time (ms)}&\multicolumn{2}{c}{Time saved}& GPU\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
Device & Formula & Ours & S1 & GPU & Wall & wins\\
\midrule
M5 & Tetrahedron &34.095&21.799&$-54.01\%$&$-53.11\%$&0/16\\
   & BILR &22.857&21.271&$-10.59\%$&$-10.25\%$&1/16\\
A6000 & Tetrahedron &5.216&3.057&$-71.54\%$&$-71.05\%$&0/16\\
      & BILR &3.518&3.047&$-16.24\%$&$-16.09\%$&0/16\\
\bottomrule
\end{tabular}
\end{center}

The tetrahedron needs $25n^3/27$ scalar multiplications, more than
S1's $7n^3/8$. BILR needs $23n^3/27$, saving only $5/189$ of
S1's count. S1 won both comparisons on median time.

\paragraph{Clocks and checks for the paired experiments.}
Here and in Section~\ref{gpu:structured} we time resident FP32
arrays in recovered coordinates. The ten-core Apple M5 uses serial
command-buffer timestamps, the NVIDIA RTX A6000 default-stream
events with TF32 disabled. Wall time runs from submission through
synchronization. Both clocks include all operand maps, products and
recovery. They exclude compilation, allocation, transfers, FP64
checks and the one-time maps for disguised inputs
(Section~\ref{str:lift}).

The first checked call overwrites a NaN-filled answer. Compare
every entry, including structural zeros, with the FP64 product $C_{64}$.
We record maximum absolute error and relative Frobenius error
$\norm{\widehat C-C_{64}}/\norm{C_{64}}$.
In the two-method tests a post-timing replay must reproduce the
output digest on Metal or both errors on CUDA. Relative error
limits were $3\cdot10^{-5}$ for order three and the fused comparison,
$2\cdot10^{-4}$ otherwise. Masked maxima were $1.44\cdot10^{-6}$
for signed packing, $1.20\cdot10^{-5}$ for HS2 and
$8.12\cdot10^{-7}$ for paths. Dense order-three errors stayed
below $1.58\cdot10^{-6}$. Wins measure consistency on repeated
inputs and specific machines.

\section{What the four-way comparisons explain}\label{gpu:structured}

In the opening example ($q=3$, left mask $T$, right mask $U$),
replace each entry by a dense $1,024\times1,024$ block, giving
order 3,072. The thirteen gates and fourteen paths skip the same
zeros and differ only inside one eight-path cube.
The dense controls are S1 and a single direct library call.
Pair times within each four-program round for the last two columns.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{4}{c}{Median GPU time (ms)}&\multicolumn{2}{c}{Time saved}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
Device & 13 gates & 14 paths & Strassen & Direct & vs.\ paths & vs.\ direct\\
\midrule
Apple M5 & 14.256 &14.846 &24.748 &23.249 & $2.61\%$ &$36.69\%$\\
RTX A6000 &1.893 &1.945 &3.062 &2.421 &$3.41\%$ &$22.61\%$\\
\bottomrule
\end{tabular}
\end{center}

The thirteen gates beat all three controls in 12 of 16 M5 rounds
and all 16 A6000 rounds. The saving against a single dense library
call includes the mask. Only the path comparison isolates the
substitution.

\subsection{Does it repeat on new inputs?}

After the width sweep we repeated this shape separately on three
independent new inputs per device, seeds 29601--29603, eight
rounds each. These trials do not enter the preceding table.

\begin{center}\small
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
& &\multicolumn{3}{c}{Saving vs.\ paths by seed (\%)}&
\multicolumn{2}{c}{All 24 vs.\ paths}& vs.\ direct\\
\cmidrule(lr){3-5}\cmidrule(lr){6-7}
Device & Clock & 29601 & 29602 & 29603 & Saving & Wins & Saving\\
\midrule
M5 & GPU &2.17&1.53&1.12&$1.99\%$&17/24&$35.56\%$\\
   & Wall &3.73&$-0.16$&5.34&$2.58\%$&15/24&$33.56\%$\\
A6000 & GPU &3.39&3.51&3.40&$3.46\%$&22/24&$22.45\%$\\
      & Wall &3.36&3.50&3.28&$3.42\%$&22/24&$22.20\%$\\
\bottomrule
\end{tabular}
\end{center}

On M5, drift reversed the ordering of the separate GPU medians,
14.431 ms for thirteen gates and 14.395 ms for fourteen paths.
The median paired difference favored thirteen by 0.277 ms.
The A6000 medians were 1.895 and 1.937 ms. On both devices the
signed circuit beat both dense controls in every fresh GPU round.

\subsection{Where is the substitution worth using?}\label{gpu:masks}

Keep the left factor block tridiagonal with full diagonal blocks.
For each outer order $q$ and right factor $G,U$ the table gives
the paired GPU percentage saved by packing
(Section~\ref{cir:packing}) over one product per admissible path.
Both devices use the same circuits and controls, sixteen rounds
per cell.

\begin{center}\small
\begin{tabular}{@{}lrr rrrr@{}}
\toprule
Device & $q$, right & Gates / paths & $k=64$ & $128$ & $512$ & $1,024$\\
\midrule
M5 & 3 G &20/21& $+0.69$&$-3.23$&$+4.01$&$+4.48$\\
   & 3 U &13/14& $-4.67$&$-3.55$&$+6.57$&$+2.61$\\
   & 4 G &36/40& $-10.57$&$-1.80$&$+4.00$&$+6.40$\\
   & 4 U &24/25& $-4.29$&$-5.01$&$+4.81$&$+4.20$\\
\addlinespace
A6000 & 3 G &20/21& $-2.27$&$+0.88$&$-4.31$&$-1.57$\\
      & 3 U &13/14& $-4.51$&$-4.68$&$-4.95$&$+3.41$\\
      & 4 G &36/40& $-1.17$&$+3.31$&$-1.80$&$+3.04$\\
      & 4 U &24/25& $-4.14$&$0.00$&$-3.10$&$+1.49$\\
\bottomrule
\end{tabular}
\end{center}

Packing won all eight M5 comparisons at the two larger widths.
Paths won all four A6000 comparisons at 512. The 4 U circuit
at width 512 saved 26.30\% against direct cuBLAS yet took 3.10\%
longer than paths. Counting omitted zeros cannot decide the
value of the substitution.

\paragraph{Larger leaves and a second band.}
At $k=1,024$ we added two cases with tridiagonal right factors
($T$). Times are median GPU milliseconds. The dense Strassen
control uses \emph{one} level.
The last columns give paired savings on the indicated clocks.

\begin{center}\small
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Device & Shape & Packed & Paths & Strassen & Direct & GPU vs.\ direct & Wall vs.\ paths\\
\midrule
M5 &3 G &22.374&23.417&26.029&24.265&$5.55\%$&$4.23\%$\\
   &4 G &59.699&60.113&81.124&87.431&$31.72\%$&$5.09\%$\\
   &4 U &38.541&40.887&85.317&84.020&$55.32\%$&$4.01\%$\\
   &4 T &38.606&40.472&81.309&82.584&$54.42\%$&$-0.48\%$\\
   &6 T &59.182&60.155&235.196&259.159&$77.52\%$&$3.48\%$\\
\addlinespace
A6000&3 G &2.889&2.839&3.084&2.501&$-15.22\%$&$-1.56\%$\\
   &4 G &5.343&5.505&7.038&5.936&$10.11\%$&$3.03\%$\\
   &4 U &3.493&3.537&6.998&5.887&$40.53\%$&$1.52\%$\\
   &4 T &3.579&3.596&6.975&5.839&$38.90\%$&$0.66\%$\\
   &6 T &6.219&6.236&21.220&18.849&$66.94\%$&$0.52\%$\\
\bottomrule
\end{tabular}
\end{center}

For 4 T, replacing 26 products by 24 saved 3.49\% of GPU time
against paths on M5 and 0.60\% on A6000. For 6 T the count fell
from 44 to 41, saving 2.91\% and 0.84\%. In this last case
packing won 15 of 16 GPU rounds on M5 and 10 of 16 on A6000.
Most of the gain over direct multiplication comes from the masks.

\subsection{Changing the geometry at fixed product count}\label{gpu:triangle}

The thirteen-product circuits of Proposition~\ref{cir:frontier}
differ only on the chosen two-by-two patch. For the regular
triangle take
\[
 v_1=(2,0)^\T,\quad v_2=(-1,\sqrt3)^\T,\quad
 v_3=(-1,-\sqrt3)^\T,\qquad x_i=v_i/\sqrt2.
\]
Use the trace gate and six ordered cycles in
\eqref{inv:simplexgates}. Edge $ij$ has matrix $v_i(v_j-v_i)^\T/6$.
Transpose the third coefficient matrix for output. We check this
formula in $\mathbb Q(\sqrt3)$ before rounding to FP32. Kernels
encode signs in block addresses and multiply each read by its
stored magnitude. The other six products stay fixed. In a separate
3 U trial at $k=1,024$ on both original input pairs, the triangle
replaces the dense Strassen control.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{4}{c}{Median GPU time (ms)}&\multicolumn{2}{c}{Triangle overhead vs.\ signed}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
Device & Signed & Triangle & Paths & Direct & GPU & Wall\\\midrule
M5&14.076&14.440&14.533&22.389&$4.22\%$&$4.03\%$\\
A6000&1.875&1.943&1.935&2.439&$4.80\%$&$4.74\%$\\
\bottomrule
\end{tabular}
\end{center}

The noise model predicts an RMS ratio of $\sqrt{(254/9)/38}\simeq0.862$.
On both devices the relative Frobenius errors fell from
$(9.463,9.476)$ to $(8.179,8.182)$ in units of $10^{-7}$ at the
precision shown. Changing the seven measurements at fixed gate
count thus cut errors by 13.57\% and 13.65\%.
Paths stayed below $5.74\cdot10^{-7}$ at competitive times,
making them useful under strict accuracy limits.

\subsection{General times general at outer order three}

With all 27 paths present, the 25-product tetrahedron halves
each peripheral form in all three slots. The 23-product dictionary
uses signed integers. Times include packing and recovery.
We give GPU milliseconds at $k=1,024$ and maximum relative
errors over both inputs.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Device & Measure & Tetrahedron & Dictionary & Strassen & Direct\\
\midrule
M5 & ms &40.019 &31.062 &29.412 &27.456\\
 & Error $\times10^6$ &1.160 &1.570 &1.406 &0.992\\
A6000 & ms &5.268 &3.593 &3.104 &2.516\\
 & Error $\times10^6$ &1.160 &1.570 &1.406 &0.703\\
\bottomrule
\end{tabular}
\end{center}

The dictionary was faster than the tetrahedron but less accurate.
S1 spends $7(3/2)^3=23.625$ units of cubic work at this scale.
Going from 23.625 to 23 leaves only 2.65\% for transforms and
throughput differences. We would use direct multiplication.
It beat both formulas in paired median GPU time at every tested
width on both devices.

\subsection{What entered the block timings?}\label{gpu:protocol}

\paragraph{Data and controls.}
For each $q,k$ we drew two row-major $qk$-by-$qk$ FP32 standard
normal matrices with NumPy 2.4.4 \code{default_rng}, then zeroed
forbidden blocks. Seeds 29511 and 29513 supplied the main sweep,
two-band extension and triangle test. Widths 64, 128, 512 and
1,024 gave 32 masked and eight general cases per device in the
main sweep, counting inputs separately. Despite identical seeds,
35 and 53 of the first $2\cdot4096^2$ samples of the respective
streams differed by one FP32 step across hosts. We check input
digests separately and pair identical bytes within devices.

The path list contains each admissible triple once. Packed and
path programs form two contiguous batches, issue one batched
product and reconstruct every dense output entry in gate order,
writing zeros at unreachable positions. A signed address stores
the block offset plus one so the first block can carry either sign.
S1 uses the same machinery for seven products of side $qk/2$.
Direct multiplication calls MPS or cuBLAS once on the whole input.
Each method pays only for its own maps. For $r$ products of
side $k$ the three FP32 batches need $12rk^2$ bytes. We allocate once for the largest batch. Specialized band
kernels or implicit packing could change the comparison.

\paragraph{Clocks.}
With the clocks and exclusions of Section~\ref{gpu:pairs}, each
method gets two warm-ups followed by two groups of four rounds.
In each group we randomly assign the four program labels, form
$(0,1,3,2)$ and its three label shifts modulo four, then shuffle
the rows. Each method occupies each position once and each
ordered pair of neighbors occurs once per group. The main sweep totals 640 rounds and 2,560 timed
products across devices. Either host could have other work running.
We draw no hardware comparison from cross-host time ratios.

\paragraph{Checks.}
We expand all signed coefficients exactly, including zeros.
Relative Frobenius error on the full answer must stay within
$3\cdot10^{-5}$.
Metal checks the first warm-up against a CPU reference.
CUDA checks before and after timing against a panelled GPU
reference, requiring both error statistics to repeat.
These small samples describe specific programs on synthetic inputs.

\section{Large general products on the two devices}\label{gpu:crossover}

D2 uses the cyclic order-20 formula of~\cite{tt,lita} with 3,990
products of side $n/20$. HS2 uses two strips of 343 products each,
of shape $(n/16,n/8,n/8)$ in row, inner, column order.

\subsection{Repeating the two-method experiment on M5}

At 10,240 both FP32 programs split the final tiles once more in
registers. We kept the Gaussian inputs (seeds 20261222--20261224),
buffers, shaders, driver and eight round orders per input fixed.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Session & D2 (ms) & HS2 (ms) & GPU saved & Wall saved & GPU wins\\
\midrule
Hexagon v3 &962.51&1079.12&10.83\%&10.59\%&23/24\\
First replay &745.69&827.93&9.79\%&9.65\%&23/24\\
Second replay &671.14&709.61&4.15\%&4.12\%&17/24\\
Package check &768.42&823.74&8.62\%&8.67\%&24/24\\
\bottomrule
\end{tabular}
\end{center}
All four sessions reproduced the six warm-up digests. Two later
checks on 20261222 alone saved $6.74\%$ then $8.11\%$ on the GPU
($6.72\%$ then $8.03\%$ wall), each with eight wins. These checks
reuse one input and stay separate from the 24-round estimates.

\paragraph{What happens with a third method?}
We added one direct MPS call in a separate run, shuffling all
six orders per input.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{3}{c}{Median GPU time (ms)}&\multicolumn{2}{c}{D2 time saved}& D2 wins\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}
Seed & D2 & HS2 & MPS & vs.\ HS2 & vs.\ MPS & vs.\ HS2\\
\midrule
20261222&547.79&542.77&903.24&$-1.70\%$&$38.86\%$&2/6\\
20261223&700.74&778.90&1198.90&$4.84\%$&$41.77\%$&3/6\\
20261224&767.02&830.91&1534.31&$6.44\%$&$50.33\%$&4/6\\
\midrule
All rounds&700.74&777.62&1198.90&$0.64\%$&$40.15\%$&9/18\\
\bottomrule
\end{tabular}
\end{center}

Both fast methods beat MPS every round on both clocks. D2 saved
479 ms of GPU time against MPS. Wall savings were 40.08\% against
MPS and 0.62\% against HS2. Seed and run order are confounded, precluding
attribution of the smaller HS2 margin to MPS or the inputs.

\paragraph{Accuracy and memory.}
Peak relative errors were $3.53\cdot10^{-5}$ (D2),
$7.29\cdot10^{-6}$ (HS2) and $1.81\cdot10^{-6}$ (MPS).
Both fast methods passed the checks of Section~\ref{gpu:pairs}
with their original digests. D2 alone needs 1,975 MiB. The shared
1,993.25 MiB allowance includes inputs and output.

\subsection{How much arithmetic do the timed programs save?}\label{gpu:counts}

CUDA retains the outer schedules and replaces the Metal register
split with batched cuBLAS.
Charge one real operation per addition, subtraction or multiplication,
two per fused multiply-add and $2k-1$ per length-$k$ dot product.
Signs, copies and addressing are free.

\begin{proposition}\label{prop:cudaops}
For integral $m=n/20$ and even $h=n/8$, the CUDA costs including
all maps and classical leaves are
\[
 C_D=(7980m+30121)m^2,\qquad C_H=(686h+1331)h^2 .
\]
D2 saves operations at every compatible $n\ge160$. The fraction
saved increases to $2191/8575$, about $25.55\%$.
\end{proposition}
\begin{proof}
Count binary map operations per active thread across launches,
including updates. In units of $m^2$, D2 spends $1482+1528$ on
initial transforms, $9827+9328$ forming operands, $10241$ on
adjoints and $1705$ on assembly. These $34111$ operations comprise
$32634$ additions and $1477$ nonunit scalings. Each of $3990$
products costs $m^2(2m-1)$.

HS2's two half-height strips give $343h^2$ length-$h$ dots.
Together they pack each left operand and scatter each answer once
in full-block units, sharing right operands. Three Strassen levels
cost $18(4^2+4\cdot7+7^2)=1674$ per position, $930$ for packing
and $744$ for assembly. Thus
\[
 C_D=[3990(2m-1)+34111]m^2,\qquad
 C_H=[343(2h-1)+1674]h^2 .
\]
Subtraction gives
\[
 C_H-C_D=\frac{n^2(2191n-348836)}{6400},\qquad
 \frac{C_H-C_D}{C_H}=\frac{2191n-348836}{8575n+133100}.
\]
The numerator on the right is positive from 160 and the fraction increases
to the ratio of leading coefficients.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Order & D2 operations & HS2 operations & Ops saved & GPU time saved\\
\midrule
10,240 & 1,078,953,508,864 & 1,440,826,982,400 & 25.12\% & $-5.78\%$\\
20,480 & 8,600,043,913,216 & 11,517,893,017,600 & 25.33\% & $10.05\%$\\
30,720 & 28,989,616,029,696 & 38,863,075,737,600 & 25.41\% & $15.41\%$\\
40,960 & 68,674,014,674,944 & 92,108,252,774,400 & 25.44\% & $19.47\%$\\
\bottomrule
\end{tabular}
\end{center}
GPU savings use card 0 of the three-way sweep. At 10,240, ten
Strassen levels with leaves of side ten cost $H(10,240)=705,558,976,900$.
D2 costs $52.92\%$ more and the weighted grid of Section~\ref{sec:through}
$28.35\%$ less than this tree. HS2 stops at three levels.

\subsection{The CUDA crossover}

Time the unmodified LITA schedule~\cite{tt,lita}, HS2 and direct
cuBLAS on resident FP32 inputs, including all maps.

\begin{center}
\begin{tikzpicture}[x=1.44cm,y=.72cm]
\foreach \j in {0,...,6}{
 \draw[ink!14] (\j,-.48)--(\j,2.45);
 \node[below,ink,font=\small] at (\j,-.48){$\j$};}
\foreach \y/\name/\t/\shade in {2/{Cyclic D2}/4.014/sea,1/{Strassen HS2}/4.993/ink,0/{Direct cuBLAS}/6.181/clay}{
 \node[anchor=east,font=\small] at (-.1,\y) {\name};
 \fill[\shade] (0,\y-.29) rectangle (\t,\y+.29);
 \node[anchor=west,font=\small\bfseries,text=\shade] at (\t,\y) {\t};}
\end{tikzpicture}

{\small Median GPU seconds at order 40,960. One input pair, six timed rounds.}
\end{center}

Median within-round GPU savings were $0.972$ seconds against HS2
(minimum $0.935$) and $2.167$ against direct cuBLAS. Wall savings
including submission and synchronization agreed to three decimals.

\begin{center}\small
\begin{tabular}{@{}rr rrr rr@{}}
\toprule
&&\multicolumn{3}{c}{Median GPU time (ms)}&
\multicolumn{2}{c}{D2 time saved against}\\
\cmidrule(lr){3-5}\cmidrule(l){6-7}
Order & Card & D2 & HS2 & cuBLAS & HS2 & cuBLAS\\
\midrule
10,240 & 0 & 93.81 & 88.55 & 90.41 & $-5.78\%$ & $-4.38\%$\\
       & 1 & 94.02 & 89.05 & 90.79 & $-5.59\%$ & $-3.98\%$\\
\addlinespace
20,480 & 0 & 563.60 & 626.88 & 736.57 & $10.05\%$ & $23.38\%$\\
       & 1 & 568.17 & 629.67 & 743.57 & $9.90\%$ & $23.62\%$\\
\addlinespace
30,720 & 0 & 1760.49 & 2083.03 & 2560.88 & $15.41\%$ & $31.15\%$\\
       & 1 & 1768.37 & 2102.07 & 2578.02 & $15.90\%$ & $31.42\%$\\
\addlinespace
40,960 & 0 & 4014.36 & 4992.82 & 6180.99 & $\mathbf{19.47\%}$ & $\mathbf{35.05\%}$\\
\bottomrule
\end{tabular}
\end{center}
Each card ran eighteen rounds on three pairs at 10,240 and
six rounds on one pair at each larger order shown.

\paragraph{How early does D2 win?}
HS2 won all 36 rounds at 10,240. D2 beat both controls in all
30 larger rounds. Separate D2--HS2 trials on card 1 under the
two-seed protocol below gave $-5.53\%$ at 11,520 (0/16),
$11.64\%$ at 12,800 (16/16), $8.22\%$ at 15,360 and $11.48\%$
at 17,920. We added 11,520 after observing the 12,800 win.
These samples establish no unique threshold.

At 12,800 D2 and HS2 took 164.74 and 185.94 ms with peak relative
Frobenius errors $2.76\cdot10^{-5}$ and $5.74\cdot10^{-6}$ respectively.
At 10,240 on card 0, grouping adjacent D2 operand maps into three
batches still lost $3.25\%$ and required 4,320 MiB extra.

\subsection{Where the CUDA time goes}\label{gpu:stages}

We paired D2 with HS2 alone on card 0 for eight rounds per seed
(20261222 and 20261223), then repeated the inputs and run orders.
At 10,240 a third session added five synchronized untimed products
per method and input after the checked warm-up. The standalone
package ran over SSH at both sizes with one warm-up per method.

\begin{center}\small
\begin{tabular}{@{}r l rr rrr@{}}
\toprule
Order & Session & D2 (ms) & HS2 (ms) & GPU saved & Wall saved & GPU wins\\
\midrule
10,240 & Original &94.02&88.42&$-5.82\%$&$-5.78\%$&0/16\\
       & Repeat &93.35&87.66&$-5.99\%$&$-5.98\%$&0/16\\
       & Six warm-ups &93.97&88.36&$-5.91\%$&$-5.90\%$&0/16\\
       & Package check &93.66&87.66&$-5.93\%$&$-5.93\%$&0/16\\
\addlinespace
20,480 & Original &567.86&629.71&$9.83\%$&$9.83\%$&16/16\\
       & Repeat &564.44&625.60&$9.85\%$&$9.85\%$&16/16\\
       & Package check &565.02&626.30&$9.94\%$&$9.94\%$&16/16\\
\bottomrule
\end{tabular}
\end{center}
Extended-session savings were $-5.91\%$ after dropping the first
two rounds per seed, $-5.91\%$ with D2 first and $-5.94\%$ with
HS2 first.

\paragraph{Products versus maps.}
On the same Gaussian inputs, separate CUDA events timed each
launch. We summed durations by function per round and subtracted
HS2 from D2. Positive differences cost D2 time. Column medians
over 16 pairs need not add exactly.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Order & Prepare & Recover & Both maps & Products & Total (ms)\\
\midrule
10,240 & $+14.85$ & $+8.50$ & $+23.35$ & $-17.87$ & $+5.49$\\
20,480 & $+57.11$ & $+32.77$ & $+89.88$ & $-151.64$ & $-61.76$\\
\bottomrule
\end{tabular}

\medskip
\begin{tikzpicture}[x=.062cm,y=.53cm]
\foreach \v in {0,40,80,120,160}{
 \draw[ink!14] (\v,-.45)--(\v,4.45);
 \node[below,ink,font=\footnotesize] at (\v,-.45){$\v$};}
\foreach \y/\v/\labeltext/\shade in {4/23.35/{10,240\quad Extra maps}/clay,3/17.87/{Product saving}/sea,1/89.88/{20,480\quad Extra maps}/clay,0/151.64/{Product saving}/sea}{
 \node[anchor=east,font=\small] at (-1,\y) {\labeltext};
 \fill[\shade] (0,\y-.31) rectangle (\v,\y+.31);
 \node[anchor=west,font=\small\bfseries,text=\shade] at (\v,\y) {\v};}
\end{tikzpicture}

{\small Extra map time and time saved in the products, in milliseconds.}
\end{center}

Doubling the order quadruples map arithmetic and multiplies
leading product work by eight. Extra map time grew $3.85$-fold,
product savings $8.49$-fold. The total changed sign in every pair,
confirming the crossover measured without profiling events.

\subsection{Replication, precision and memory}\label{gpu:replication}

Section~\ref{gpu:pairs} reports the latest complete comparisons
against HS2. Replaying the same inputs and orders checks
sensitivity to the session. Over the complete runs, the M5
dense saving ranged from $4.15\%$ to $10.83\%$. At 10,240 the
CUDA loss persisted even with six warm-ups. At 20,480 every
paired session favored D2. All 144 masked rounds in the latest
complete comparisons favored signed packing on both clocks.
A later CUDA check of seed 20261222 alone at 10,240 gave
$57.90\%$, $75.93\%$ and $86.88\%$ for $TG,TU,TT$ in 24 wins.
Section~\ref{gpu:pairs} also measures the smaller gains over
paths that exploit zeros.

\paragraph{What it costs.}
At 40,960 the common pool occupies about 31 GiB. We kept the
12.5 GiB FP64 reference on the host, computing $4\,096\times8\,192$
tiles on the GPU and checking every output in 1,024-row panels.
Relative Frobenius errors were $4.91\cdot10^{-5}$ (D2),
$1.03\cdot10^{-5}$ (HS2) and $2.56\cdot10^{-6}$ (cuBLAS).
The two-GiB target applied to smaller orders. The best Strassen
depth and strip count remain open.

\paragraph{Inputs and timing.}
The three-way sweep shuffled all six orders per resident FP32
input. Use the clocks of Section~\ref{gpu:pairs}, excluding
generation and warm-up as well. The relative
Frobenius error must recur below $2\cdot10^{-4}$. Paired runs
also check maximum absolute error. Both cards used seeds
20261222--20261224 at 10,240. The five larger rows used 20261222,
20261223, 20261222, 20261226 and 20261225 in order. Some runs
shared host resources.

\paragraph{Repeating the crossover.}
With seed 20261227 on one A6000, D2 lost all six rounds on both
clocks at 10,240 and won all six at each larger order shown.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Order & D2 (ms) & HS2 (ms) & cuBLAS (ms) & vs.\ HS2 & vs.\ cuBLAS\\
\midrule
10,240&93.63&87.43&89.27&$-7.02\%$&$-4.39\%$\\
20,480&564.71&626.75&735.56&$9.81\%$&$23.29\%$\\
40,960&4009.48&4974.01&6158.72&$19.32\%$&$34.88\%$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{General products inside two sparse factors}\label{gpu:sparse}

A path $(i,h,j)$ requires full $L\times L$ blocks $A_{ih},B_{hj}$.
Let $T>0$ count paths and $a,b,D$ count their distinct left, right
and output blocks. Put $X=a+b+D$. Evaluating only these paths costs
$C_0=(2TL-D)L^2$ by Proposition~\ref{prop:cudaops}.

\paragraph{Share the maps.}
Use a bilinear formula of order $s\mid L$ with $R$ products of side
$u=L/s$ and input and output map costs $\alpha,\beta,\gamma$
per leaf position. Transform each input block once. At $(i,j)$
sum each gate over $h$ \emph{before} linear recovery. Products
cost $RT(2u-1)u^2$ and sums $R(T-D)u^2$. Adding the maps gives
\[
 C=2RTu^3+\big[\alpha a+\beta b+(\gamma-R)D\big]u^2 .
\]

\paragraph{Depth of the signed formula.}
At depth $j$, $s=2^j$ and $R=7^j$. Each node uses five additions
per input and eight on recovery. Level $i+1$ has $7^i$ nodes
with $4^{j-1-i}$ leaf positions per quadrant, giving
$(\alpha,\beta,\gamma)=(5,5,8)(7^j-4^j)/3$. Thus
\[
 \frac{C_j}{L^2}=2TL(7/8)^j-D+\frac{5X}{3}\big[(7/4)^j-1\big].
\]
Consecutive costs show that another compatible split saves
arithmetic exactly when $L/2^j>5X/T$. One and two levels remove
$1/8$ and $15/64$ of multiplications. The final operand and product
arrays occupy $4XL^2(7/4)^j$ bytes in FP32.

\paragraph{Does the dense D2 comparison survive?}
For $80\mid L$, Proposition~\ref{prop:cudaops} gives map triples
$(11309,10856,11946)$ for D2 and $(465,465,744)$ for HS2 across
both strips. Hence
\[
 C_H-C_D=\frac{L^2}{6400}
 \big[2191TL-134444a-127196b-87196D\big].
\]
Since $a,b,D\le T$, D2 saves arithmetic on \emph{every} such
support from $L=160$. At $L=2560$ on the cycle below the saving
is $24.57\%$ against HS2 and $49.29\%$ against direct.

\paragraph{Widths that leave a remainder.}
Direct cycle cost is $q(8L-3)L^2$ for $q$ groups. For $L\ge20$,
apply D2 to each leading square of side $F=20\lfloor L/20\rfloor$.
Adding the remaining inner terms costs $8qF^2(L-F)$ and computing
the other entries directly costs $q(8L-3)(L^2-F^2)$. The saving
on the leading squares, $q(1604F-69398)(F/20)^2$ operations, thus
carries over intact. At $L=2048$ D2 saves $48.50\%$ of direct
arithmetic with leaves of side 102. One signed level saves $12.45\%$
with leaves of side 1,024. We have no GPU timing for sparse D2.

\subsection{What did the extra level buy?}\label{gpu:sparsetime}

In each factor row $i$ contains blocks $i,i+1$ modulo 16.
Permute row, inner and column labels independently, sharing the
inner permutation. Then $n=16L$, both inputs are $87.5\%$ sparse
and $(a,b,T,D)=(32,32,64,48)$. Both signed depths use compact
active blocks and batched FP32 cuBLAS on an RTX A6000 with TF32
off. Two levels fuse each map across depths and store 49 products
per destination.

\begin{center}\small
\begin{tabular}{@{}rr rr rr r@{}}
\toprule
&&\multicolumn{2}{c}{Arithmetic saved}&\multicolumn{2}{c}{GPU time saved}&Two-level\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$n$ & $L$ & One level & Two levels & One level & Two levels & wins\\
\midrule
8,192&512&$12.30\%$&$22.87\%$&$-52.08\%$&$-124.16\%$&0/16\\
16,384&1,024&$12.40\%$&$23.15\%$&$-22.77\%$&$-28.60\%$&0/16\\
24,576&1,536&$12.43\%$&$23.25\%$&$-11.59\%$&$-12.22\%$&0/16\\
28,672&1,792&$12.44\%$&$23.27\%$&$-7.69\%$&$-29.90\%$&0/16\\
32,768&2,048&$12.45\%$&$23.29\%$&$-4.21\%$&$-3.25\%$&0/16\\
34,816&2,176&$12.45\%$&$23.30\%$&$-12.19\%$&$-27.87\%$&0/16\\
36,864&2,304&$12.45\%$&$23.31\%$&$-2.31\%$&$-16.37\%$&0/16\\
38,912&2,432&$12.46\%$&$23.32\%$&$-10.04\%$&$-7.15\%$&0/16\\
40,960&2,560&$12.46\%$&$23.32\%$&$-0.76\%$&$0.94\%$&15/16\\
43,008&2,688&$12.46\%$&$23.33\%$&$-7.76\%$&$-18.31\%$&0/16\\
45,056&2,816&$12.46\%$&$23.33\%$&$0.89\%$&$-8.48\%$&0/16\\
47,104&2,944&$12.46\%$&$23.34\%$&$-5.06\%$&$-1.51\%$&0/16\\
49,152&3,072&$12.47\%$&$23.34\%$&$1.54\%$&$5.25\%$&16/16\\
65,536&4,096&$12.47\%$&$23.37\%$&$5.31\%$&$12.05\%$&16/16\\
\bottomrule
\end{tabular}
\end{center}

Each depth used its own 16 matched rounds against direct sparse
paths, eight per Gaussian pair (seeds 20261222 and 20261223).
The one-level result at 4,096 used identical inputs in an earlier
session. We reversed method order in successive pairs of rounds and took
the median fraction saved.
Clocks cover maps and products. Setup, allocation, transfers,
warm-up and full FP64 checks before and after timing are separate.

\paragraph{A narrow win can disappear.}
Two levels went from a $0.94\%$ win at $L=2560$ to losing every
round at $2688$. At $4096$ medians were 382.18 ms against 433.81 ms.
Going from one level to two raised extra storage from 12.25 to
21.44 GiB and maximum relative Frobenius error from $1.62$ to
$2.30$ in units of $10^{-6}$, versus $1.15$ for direct.
On the first input one level spent 8.99 ms on maps to save
6.45 ms in products at $L=2048$, and 35.84 to save 55.55 ms at
$4096$, at fixed density.

\paragraph{Irregular inputs.}
At order 8,192 we drew six distinct uniform columns per input
row (seeds 81411 and 81413). Each support requires all 294,912
direct products in the exact bilinear model
(Section~\ref{gpu:rank}). Grouping paths by destination saved
$23.40\%$ and $24.69\%$ of wall time over 32 fresh CuPy compressed
sparse row products. Both lost at 12 calls. Six paired series per
length include one plan build and synchronized value updates,
excluding compilation and validation.

\subsection{Changing execution at fixed order}\label{gpu:locality}

\paragraph{Dense inputs.}
D2's 2,574 operand-map references per input touch only 517 tiles.
Assigning consecutive CUDA thread blocks to the same 64 positions
in different maps cut a separate left-map timing from 12.72 to
10.51 ms. We packed all 3,990 operand pairs. Two streams alternated
groups of 84 products, ending with 42. A third applied the 29
adjoints in order as their products became ready. The final map
waited for that stream. Three packed arrays added 2.92 GiB at
5,120 and 11.69 GiB at 10,240.

New D2 and HS2 Lt share a cuBLASLt FP32 kernel selected on the
10,240 shapes (algorithm 20, tile 24, stages 26, no library scratch).
The original programs use CuPy's default. We halved block sides at
5,120. Each row pairs new D2 with one control on
the same Gaussian inputs with the seeds, clocks and checks of
Section~\ref{gpu:stages}. Card 0 ran the smaller order, card 1 the
larger. Times are GPU milliseconds.

\begin{center}\small
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
Order & Reference & Ref.\ ms & D2 ms & GPU saved & Wall saved & GPU wins\\
\midrule
5,120 & Original D2 & 18.20 & 15.43 & $15.21\%$ & $15.14\%$ & 16/16\\
      & Original HS2 & 14.70 & 15.45 & $-5.34\%$ & $-5.26\%$ & 0/16\\
      & HS2 Lt & 16.22 & 15.45 & $4.62\%$ & $4.46\%$ & 16/16\\
\addlinespace
10,240 & Original D2 & 93.67 & 79.81 & $14.60\%$ & $14.70\%$ & 16/16\\
       & Original HS2 & 88.86 & 79.84 & $9.94\%$ & $9.77\%$ & 16/16\\
       & HS2 Lt & 80.12 & 79.98 & $0.05\%$ & $1.48\%$ & 8/16\\
\bottomrule
\end{tabular}
\end{center}

The new schedule reproduced D2 outputs exactly and beat original
D2 every round. The faster HS2 variant won at 5,120 and split
the rounds at 10,240.

\paragraph{Sparse inputs.}
On the cycle of Section~\ref{gpu:sparsetime}, we ordered the input
diagonals cyclically while forming the seven operands and transposed
left tiles in shared memory. Six strided batches of
$16,16,15,1,15,1$ paths split at wraparound. Recovery restores
output order. At $L=2048$ one level saved $10.61\%$ over original
direct batches and $4.74\%$ over six direct batches with identical
library settings and all layout changes timed (46.93 versus
49.27 ms, 16/16 wins). Extra storage was 3,136 versus 1,792 MiB.
With its preferred layout free, direct won 43.24 to 47.13 ms.
Original direct won all 16 rounds at $L=1024$.

\subsection{When are all sparse paths necessary?}\label{gpu:rank}

Fix two scalar supports over a field, with independent variables
at all allowed entries. Request all $D$ reachable outputs. Among
$T$ paths let $s$ end at single-path outputs. Call the other
outputs collisions. Let $E_h$ be the collisions reached through
inner index $h$, $c_h=|E_h|$ and $U=\{h:c_h\ge3\}$. The exact
bilinear rank satisfies
\[
 s+\sum_{h\notin U}c_h+\left|\bigcup_{h\in U} E_h\right|
 \ \le\ R\ \le\ T=s+\sum_h c_h.
\]
Thus $R=T$ if the $E_h$ for $h\in U$ are disjoint.

\begin{proof}
The coefficient tensor pairs $A_{ih}$ and $B_{kj}$ to zero for
$h\ne k$ and to the output basis vector $e_{ij}$ otherwise.
The output factors of any rank decomposition span all $D$
coordinates since the monomial sets are disjoint and nonempty.
Choose $s$ terms projecting to a basis on singleton outputs.
Project onto collision coordinates along these factors, killing
those terms and fixing every collision vector.

An inner block with $c_h=1$ or $2$ retains $c_h$ independent
output vectors. Some input flattening has rank at least $c_h$,
since the block is nonzero and two rank-one input flattenings
would force output rank one. The span of the surviving factors
on that input restricted to block $h$ contains the flattening
image. Choose $c_h$ such factors with independent restrictions.
Their span meets the other blocks trivially, so
project along them onto a complement containing those blocks.
Discarding block $h$ on the opposite input removes all changes
while preserving the other blocks. This eliminates at least $c_h$
terms. Repeat and discard empty blocks freely.

The remaining output rank is at least the number of distinct
surviving collision vectors. Direct paths give the upper bound.
\end{proof}

\noindent
For the masks of Section~\ref{gpu:sparsetime}, all $c_h\le3$.
The last column counts distinct surviving outputs.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Seed & $s$ & $c_h=1$ & $c_h=2$ & $c_h=3$ & $\left|\bigcup_{h\in U}E_h\right|$\\
\midrule
81411 & 293,866 & 911 & 66 & 1 & 3\\
81413 & 293,833 & 947 & 63 & 2 & 6\\
\bottomrule
\end{tabular}
\end{center}
Both ranks are 294,912. On the $q\ge3$ cycle, offsets zero and
two give $2q$ singletons and every $c_h=2$, so $R=4q$.
Substituting scalar multiples of the identity extends this bound
to scalar combinations of whole blocks followed by ordinary
block products. Splitting blocks escapes the restriction.

\subsection{A weighted bound when both sides share maps}\label{gpu:shared}

With the notation of Section~\ref{gpu:sparse}, $x=X/T\in(0,3]$
counts distinct blocks transformed per path, including outputs.
Apply the weighted grid of Section~\ref{sec:uniform} to active blocks.

\begin{theorem}\label{thm:shared}
For every pair of block supports with $T>0$ and full square blocks
of side $L=2^k$, $k\ge11$, a weighted circuit saves at least
\textbf{23.24\%} of real operations against every common depth
$j=0,\ldots,k$ of the shared signed formula in Section~\ref{gpu:sparse}.
Both sides use classical leaves and may retain all shared forms.
\end{theorem}
\begin{proof}
Set $P_L=C_L+(D+5X/3)L^2$. One signed level over seven copies
at side $L/2$ costs an extra $(5X+3D)(L/2)^2$, so $P_L=7P_{L/2}$.
Every minimizing signed depth splits above $5x\le15$. Both
sides can therefore use a common prefix down to $S=2048$.
A shifted cost ratio below one persists through that prefix and
can only improve on subtracting the common shift.

At $S$ take an uncut grid $Q=2t^2$, $u=S/Q$ with $m=3$ for
$t=16$ and $m=5$ for $t=32$ (Corollary~\ref{cor:binary}).
Choose $t=32$ at $x=1$. With $R$ gates let
$M=\max\{\alpha,\beta,\gamma-R+Q^2\}$. Each price adds the corresponding
charge of Section~\ref{sec:compare} to the common unscaled input
price, counting nonunit scales. Point signs
are path-independent, permitting summation before recovery.
Section~\ref{gpu:sparse} gives the normalized weighted bound
and signed prices respectively,
\[
 \frac{P_S}{TS^2}\le W(x)=\frac{2uR+Mx}{Q^2}+\frac{5x}{3},
 \qquad B_j(x)=2S(7/8)^j+\frac{5x}{3}(7/4)^j.
\]
\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Range & $t$ & $u$ & $R$ & $M$ & Left ratio & Right ratio\\
\midrule
$[0,1]$ &32&1&1,517,767,301&1,684,024,327&0.767586&0.757296\\
$[1,3]$ &16&4&31,969,861&38,193,927&0.754682&0.767489\\
\bottomrule
\end{tabular}
\end{center}
The last columns round up $W/\min_{0\le j\le11}B_j$ at the
endpoints. At $x=0,1,3$ the minimizing depths are $11,9,8$.
For each $j$, $W-0.7676 B_j$ is affine and negative at both
ends of each indicated interval.
\end{proof}

The condition is on block size regardless of ambient order. The
bound allows unlimited storage and covers only these signed schedules.

\subsection{Which savings come from the support?}\label{gpu:isolate}

\paragraph{Fix the inner circuit.}
Independent paths pay for three maps each and $(T-D)L^2$
operations to assemble outputs. Subtracting the shared cost of
Section~\ref{gpu:sparse} with $L=su$ gives the saving from sharing,
\[
 u^2\big[(T-a)\alpha+(T-b)\beta+(T-D)(\gamma-R+s^2)\big].
\]
For the 16-group cycle at $L=2048$, all figures include maps.
Sharing savings use independent cost as denominator. The last
column compares shared cost with the cheapest shared signed tree,
depth eight at 445,687,890,944 operations.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Circuit & Independent & Shared & Sharing saves & vs.\ depth 8\\
\midrule
Signed 1 &962,877,980,672&962,458,550,272&0.044\%&$-115.95\%$\\
Signed 2 &844,380,504,064&843,227,070,464&0.137\%&$-89.20\%$\\
Weighted &378,635,645,952&329,936,104,704&12.862\%&$25.97\%$\\
\bottomrule
\end{tabular}
\end{center}
D2 with direct strips saves $48.50\%$ over direct paths yet costs
$27.03\%$ more than depth eight. The $(t,u)=(16,4)$ grid saves
$69.99\%$ over direct paths. Its three transformed arrays together
would occupy $4XRu^2$ FP32 bytes, or 213.42 GiB.
Section~\ref{gpu:identity} isolates sharing in the signed formula.
Section~\ref{gpu:selected} executes the grid with smaller buffers.

\paragraph{Fix the degrees.}
For independent scalar entries and all outputs, suppose every row
and column of both inputs has degree at most two. Then $R=T$
exactly when there is no complete two-by-two-by-two box.
Each inner index covers at most a two-by-two rectangle. Two
collisions in one row must share the other inner index by the
degree bound, and likewise in one column. Three collisions are
connected by these steps, so one partner covers all four cells.
Without a box $U$ is empty in Section~\ref{gpu:rank}. With one,
seven products replace eight.

For $q\ge6$ encode each row of $A$ and column of $B$ by an edge
joining its inner labels. Identical $q$-cycles have rank $4q$.
Now take two copies of $\{0,1\}$ in each list and cycles on
$2,\ldots,q-1$, swapping the first two labels in the second cycle.
Both examples have $2q$ singleton and $q$ double outputs since
the smaller cycles share $q-4$ edges. In the second example
the eliminations of Section~\ref{gpu:rank} charge $4q-8$ terms and
leave the complete order-two tensor unchanged. Its real rank
is seven~\cite{Border}, giving rank $4q-1$ with unchanged density
and collision counts.

\subsection{Which construction did the device execute?}\label{gpu:identity}

The \emph{carrier} specifies the selected blocks, linear forms,
coefficients, point products and recursion. We may reuse forms,
reorder independent gates and change batch sizes, provided we
account for every prescribed product and its output coefficients.
An arithmetic bound alone cannot identify the carrier.

\paragraph{The ten-block experiments.}
We regenerated both devices' plans for all 36 masked runs in
Section~\ref{gpu:pairs}. For $TG,TU,TT$ the disjoint cubes attain
the optima $25,10,5$ of Section~\ref{cir:tile} among signed cubes
and single paths. The kernels use $255,144,75$ whole-block products,
saving $8.865\%,6.447\%,6.206\%$ of path arithmetic at $k=1024$.
These runs test only the outer choice. The larger savings in
Section~\ref{sec:through} require a weighted grid inside each product.

\paragraph{Sharing one signed split.}
Keep the library, input layout and order of all $64\cdot7$ cycle
products fixed. Preparing and recovering each path separately takes
192 banks of seven tiles. Sharing both input maps, accumulating by
gate and recovering once per destination takes 112. A dense square
of side $4L$ and a cycle of order $16L$ each use $64L^3$ direct
scalar multiplications or $56L^3$ with this split.

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{Dense vs.\ direct}&\multicolumn{2}{c}{Cycle vs.\ direct}&
\multicolumn{2}{c}{Cycle vs.\ separate}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
$L$&M5&A6000&M5&A6000&M5&A6000\\
\midrule
512&$-9.20\%$&$-23.48\%$&$-32.61\%$&$-52.95\%$&$17.39\%$&$19.69\%$\\
1,024&$4.43\%$&$-11.51\%$&$-15.71\%$&$-22.12\%$&$13.88\%$&$14.93\%$\\
2,048&$19.50\%$&$-13.07\%$&$7.37\%$&$-4.23\%$&$2.27\%$&$8.39\%$\\
\bottomrule
\end{tabular}

{\small GPU time saved by one shared signed level, 16 paired rounds per cell.}
\end{center}

\paragraph{Paired measurements.}
We use Gaussian input pairs from seeds 20261222 and 20261223.
Both methods receive identical bytes within a pair, though some
bytes differ across hosts. Adjacent rounds reverse the order.
Use the paired statistic $S$ of Section~\ref{gpu:pairs} and
separate median GPU milliseconds unless specified.

The signed controls above use eight rounds per seed. CUDA uses
pointer batches here, whereas Section~\ref{gpu:locality} rearranged
blocks. At $L=2048$ sharing saves only $0.044\%$ of arithmetic.
The timings include changes in storage and accumulation and give
no estimate for sharing weighted maps.

\subsection{Timing the selected weighted grids}\label{gpu:selected}

\paragraph{Protocol for the weighted comparisons.}
We retime the full grid against each control on the RTX A6000
unless marked M5. Each seed gives four rounds after two warm-ups.
Time all maps and products on resident FP32 arrays (TF32 off),
excluding setup, profiling and validation. Full FP64 checks and
matching replay hashes are required. Relative grid errors in this
first series stayed below $5.43\cdot10^{-6}$.

\paragraph{One block and a sparse support.}
At $L=2048$, $x=3$ for one dense block and $x=7/4$ for the cycle.
Theorem~\ref{thm:shared} selects $(t,m,u)=(16,3,4)$ for both.
Including nonunit scales, the signed maps of
Section~\ref{sec:compare} cost
$(37\,839\,563,38\,193\,927,69\,873\,320)$ operations per leaf
position. Partition the $31\,969\,861$ point products per path
by their first two digits. Both test omissions lie among the last
two digits, so each projected sum belongs to one piece. Retaining
these sums lets us reuse the piece's storage without repeating
products or maps.

\paragraph{The dense finite selection.}
At 10,240 Section~\ref{sec:uniform} selects $(32,5,5)$ without
outer split, padding or border. One warp per retained point forms
both operands in registers, exchanging entries between lanes.
Both test projections consume each product before buffer reuse.
The $1\,517\,767\,301$ points give exactly the $505\,508\,808\,975$
operations of Section~\ref{sec:through}. A split above seven
$(16,3,10)$ grids also clears $24.73\%$ but changes the carrier.
We exclude that run and the order-20 D2 timings.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&&&\multicolumn{2}{c}{GPU time (ms)}&&\\
\cmidrule(lr){4-5}
Product & Control & Ops saved & Control & Grid & Time saved & Wins\\
\midrule
Dense 2,048 & depth 8 & $23.41\%$ & 23.51 & 38.08 & $-61.70\%$ & 0/8\\
Cycle 32,768 & depth 8 & $25.97\%$ & 1,043.45 & 1,512.53 & $-44.96\%$ & 0/8\\
Dense 10,240 & depth 10 & $28.35\%$ & 2,092.11 & 1,573.46 & $24.79\%$ & 8/8\\
\bottomrule
\end{tabular}
\end{center}

The signed controls minimize arithmetic. Depth ten attains
$H(10,240)$, against which the grid saved $24.81\%$ on the wall
clock. Three levels took only $88.55$ ms in the separate HS2 study.
At $L=2048$, dense and cycle direct evaluations took $0.91$ and
$52.08$ ms against $38.09$ and $1,515.36$ ms. On M5 the dense
grid took $162.94$ ms against $6.15$ ms for direct MPS.

The cycle grid needs $28.71$ GiB of workspace. Writing and reading
the joined inputs and summed products costs at least $8XRu^2$
bytes, or $426.84$ GiB of logical accesses per call. The dense
10,240 plan uses $33.30$ GiB and took $173$ seconds to generate
on the host.

\subsection{Sharing the same carrier on two supports}\label{gpu:reuse}

At $L=2048$ let both the selected grid and the depth-eight tree
keep intermediates on chip. On one block and the permuted cycle
we fix the inputs, maps, scales, products and order of contributions
to each double output.

\paragraph{Join and multiply.}
Sixteen lanes assemble and exchange entries for a $4\times4$
product. Each inner index on the cycle gives a rectangle of two
left and two right blocks. Form its four operands once and use
each twice. Carry one unfinished diagonal to the next rectangle,
retaining the first term to close the cycle. Only summed products
reach the test projections. Avoiding a write and a read of both
joined input arrays saves $8(a+b)Ru^2=243.91$ GiB on the cycle.

\paragraph{Fused signed control.}
A thread block performs the final split, seven products and recovery.
Share input forms and keep seven sums per unfinished diagonal.
Earlier passes may regroup at fixed prefix length and leaf size.
All six pairs below reproduced the original input and output
hashes under the protocol of Section~\ref{gpu:selected}.

\begin{center}\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Support & Control & Control ms & Grid ms & GPU saved & Wins\\
\midrule
One block & Signed &23.52&22.66&$3.66\%$&8/8\\
          & Fused signed &13.30&22.86&$-71.94\%$&0/8\\
          & Direct &0.924&22.88&$-2379.91\%$&0/8\\
Cycle & Shared signed &1043.26&1008.48&$3.34\%$&8/8\\
      & Fused shared signed &529.60&1007.94&$-90.33\%$&0/8\\
      & Direct paths &52.49&1010.74&$-1824.71\%$&0/8\\
\bottomrule
\end{tabular}
\end{center}

Fusing the control reverses the timing advantage on both supports
at unchanged arithmetic savings of $23.41\%$ and $25.97\%$.
On M5, fusing the dense grid reduced $156.96$ to $97.44$ ms,
saving $39.00\%$ in eight wins with identical outputs. In eight
separate rounds it took $95.06$ ms against $4.82$ ms for direct MPS.

\paragraph{Does a longer cycle help?}
For $q\ge3$, $(a,b,T,D)=q(2,2,4,3)$ and $x=7/4$.
Section~\ref{gpu:sparse} gives
\[
 \frac{C_W}{qu^2}=8Ru+2\alpha+2\beta+3(\gamma-R),\qquad
 \frac{C_j}{qL^2}=8L(7/8)^j-3+\tfrac{35}{3}\big[(7/4)^j-1\big].
\]
At fixed $L$ the ratios, including $j=0$, are independent of $q$.
Increasing $qL$ alone supplies no arithmetic reason for a crossover.

\subsection{What the arithmetic price omits}\label{gpu:traffic}

Let $V$ charge four bytes per FP32 data read or write in the
kernels of Section~\ref{gpu:reuse}, counting repeated references
but omitting coefficients, indices, registers and shared memory.
Caching, compiler reuse, spills and transaction sizes affect
physical traffic.

\paragraph{Weighted grid.}
Per block and leaf position each input join reads
$E=60\,519\,016$ entries. Per output, the product kernel writes
$R$ entries and the first projection reads $E$ and writes
$H=3\,420\,706$. For the remaining sparse maps count nonzeros
plus rows. Including layout reads and writes their totals are
\[
 (v_A,v_B,v_C)=(23\,036\,908,23\,264\,128,19\,029\,906).
\]
Thus $V_W=4u^2[a v_A+b v_B+D v_C+XE+D(R+H)]$.
The product array alone costs at least $8DRu^2$ bytes for one
write and one read, or $182.93$ GiB on the cycle.

\paragraph{Signed tree.}
Per child position the seven gates of a streamed split require
$12+7$ accesses per input block and $12+8+12$ per output block,
including eight reads of partial answers. Passes expanding one or
two complete levels cost $(11,16)$ and $(65,100)$ respectively
per position of the smallest square. Multiply by its area and
the parent count. The fused final split visits each parent entry
once. Before it, one block uses one streamed split and three double
passes. The cycle uses two streamed splits then passes of depths
$1,2,2$.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
&\multicolumn{2}{c}{$V$ (GiB)}&\multicolumn{2}{c}{$C/V$ (ops/byte)}&\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Support & Grid & Signed & Grid & Signed & $\lambda_*$\\
\midrule
One block&16.83&7.91&0.327&0.909&0.189\\
Cycle&648.02&325.64&0.474&1.275&0.334\\
\bottomrule
\end{tabular}
\end{center}

Under $C+\lambda V$ the grid loses for
$\lambda>\lambda_*=(C_8-C_W)/(V_W-V_8)$ operations per logical byte.
This prices the schedule without changing the inverse problem.
Section~\ref{gpu:calibration} estimates the price from timings.

\paragraph{Where the time goes.}
CUDA events around groups of calls in a separate cycle replay
gave $121.68$ ms for input maps, $563.23$ for joins, products
and path sums, $208.51$ for their first projection and $115.72$
for remaining recovery. These medians need not add. Even before
projection the product stage alone exceeded the entire fused signed
program (median $530.02$ ms) in all eight rounds.

\subsection{Increasing the order on the same grid}\label{gpu:orders}

The dense rows of Section~\ref{gpu:selected} change both carrier
and kernel. To isolate order, use Section~\ref{sec:uniform} at
six orders from 8,192, each with one uncut $(t,m)=(32,5)$ grid
and $u=n/2048$. We include the shared choice at 2,048 separately.
Signed depth $j$ attains the reference price with leaf side $n/2^j$.

\paragraph{One band at a time.}
Fix the first digit. The left projection omitting it survives
all bands. Each other projection belongs to one band. Segment
each row of the first transposed output map consecutively,
assigning the first term once and resuming at boundaries.
This preserves the addition count and applies each scale once.
A warp exchanges operand entries per live point. At side six
only 36 of its 64 accumulator slots contribute. Arithmetic prices
omit idle lanes, instructions and memory references.

\paragraph{Two controls per order.}
Pair the same grid separately with the original signed tree (A)
and its fused final split (B) from Section~\ref{gpu:reuse}.

\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
&&&&\multicolumn{3}{c}{Original signed}&\multicolumn{3}{c}{Fused signed}\\
\cmidrule(lr){5-7}\cmidrule(lr){8-10}
$n$&$u$&$j$&Ops saved&A&Grid&Saved&B&Grid&Saved\\
\midrule
2,048&4&8&$23.41\%$&23.54&30.27&$-28.56\%$&13.29&30.06&$-126.26\%$\\
\midrule
8,192&4&10&$27.50\%$&1170.7&1186.4&$-1.30\%$&669.7&1189.3&$-77.60\%$\\
10,240&5&10&$28.35\%$&2092.4&1638.4&$+21.69\%$&1087.9&1640.6&$-50.84\%$\\
12,288&6&10&$28.97\%$&2738.0&2379.6&$+13.08\%$&1532.1&2385.0&$-55.64\%$\\
14,336&7&10&$29.44\%$&4033.1&3099.4&$+23.15\%$&2126.2&3100.4&$-45.82\%$\\
16,384&8&11&$29.33\%$&8226.0&3763.6&$+54.25\%$&4716.7&3764.1&$+20.20\%$\\
20,480&10&11&$28.36\%$&14683.8&7047.0&$+52.01\%$&7659.2&7047.6&$+7.99\%$\\
\bottomrule
\end{tabular}
\end{center}

Each sign held in all eight rounds on both clocks. The first
measured wins were at 10,240 against A and 16,384 against B,
where $j$ increases and all 64 accumulator slots contribute.
The narrower margin at 20,480 motivates Section~\ref{gpu:prefix}.
These tests imply no monotone trend. Neither control minimizes
elapsed time across depths.

At 10,240 banding cut weighted workspace from $33.30$ to
$14.97$ GiB. At 20,480 it used $37.84$ GiB. Building the shared
tables took $209$ seconds outside timing. Relative errors stayed
below $5.63\cdot10^{-6}$ for the grid and $1.55\cdot10^{-4}$
for the trees. Grid hashes repeated across controls but differed
from earlier layouts at 2,048 and 10,240.

\subsection{Measuring the traffic of the selected circuits}\label{gpu:dram}

On both RTX A6000s we profile one complete resident product per
CUPTI range. A single pass records \code{dram__bytes_read.sum}
and \code{dram__bytes_write.sum}, whose sum is $D_{\rm mem}$,
and \code{lts__t_bytes.sum}, denoted $B_2$. L2 and DRAM measure
different boundaries and must be reported separately.

\paragraph{Instrument checks.}
A kernel doubled each FP32 entry into an equally sized array.
We ran three trials per card and size at 32, 256 and 512 MiB per
array. Median L2 counts agreed with two array lengths within
$0.35\%$. DRAM totals were $1.108$ to $1.111$ times those
lengths. We apply no correction. Metal exposed only
timestamps on M5. A device statistics byte field failed to track
known compute transfers, precluding a traffic estimate.

\paragraph{Counter protocol.}
Replay the same launch lists for both seeds. After warm-up, time one call
with CUDA events and counters off. Profile separate calls twice
per seed for original and fused block schedules, once for bands.
Both replays must match archived input and full output digests.
The table gives median counters in GiB and GPU times from the
eight ordinary paired rounds.

\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Support & Program & $V$ & Read & Write & $D_{\rm mem}$ & $B_2$ & ms\\
\midrule
One block & Grid &35.88&13.61&8.03&21.65&23.91&38.08\\
& Signed &33.14&7.45&7.43&14.88&12.45&23.51\\
& Fused grid &16.83&9.39&3.64&13.03&16.27&22.86\\
& Fused signed &7.91&4.11&4.20&8.31&7.10&13.30\\
\midrule
Cycle & Grid &1745.62&652.61&300.15&952.75&995.77&1512.53\\
& Signed &1863.15&390.04&280.64&670.68&561.85&1043.45\\
& Fused grid &648.02&465.55&167.12&632.67&621.53&1007.94\\
& Fused signed &325.64&168.65&165.98&334.62&286.14&529.60\\
\bottomrule
\end{tabular}
\end{center}

On the cycle the register-join grid takes $1.903$ times as long and moves
$1.891$ times the DRAM bytes. Reads account for $296.90$ of the
extra $298.04$ GiB. The break-even price in
Section~\ref{gpu:traffic} shifts from $0.334$ operations per
logical byte to $0.362$ per measured DRAM byte.

\subsection{Can measured traffic predict the winner?}\label{gpu:calibration}

For useful arithmetic $C$ and median GPU time $T$, fit
\[
 \widehat T=a C+b D_{\rm mem},\qquad
 \min_{a,b\ge0}\sum_i(\widehat T_i/T_i-1)^2 .
\]
This weights relative errors equally. For $a>0$ the equivalent
price is $C+(b/a)D_{\rm mem}$. We also replace DRAM traffic
with $V$ or $B_2$, or fit $C,D_{\rm mem},B_2$ together.

Use the eight rows of Section~\ref{gpu:dram}, the banded grid
at 2,048 and all three programs at the six larger dense orders.
Reserve the two repeated 2,048 signed controls and two direct
library runs for checks. Omit one matrix order with all its
implementations, fit on the rest and predict the omitted times
\emph{given} their counters. Only $C,V$ are available before
execution.

The table gives full-fit coefficients in picoseconds per operation
or byte, root mean squared relative error on omitted orders and
correct signs in 20 paired comparisons sharing data and controls.

\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Inputs & $C$ & $V$ & $D_{\rm mem}$ & $B_2$ & Error & Signs\\
\midrule
Arithmetic &1.920&---&---&---&$40.14\%$&9/20\\
Logical &1.129&0.438&---&---&$26.08\%$&14/20\\
DRAM &0&---&1.506&---&$7.40\%$&18/20\\
L2 &0.349&---&---&1.294&$12.14\%$&13/20\\
Both counters &0&---&1.163&0.354&$7.16\%$&18/20\\
\bottomrule
\end{tabular}
\end{center}

The logical fit gives $\lambda=0.388$ operations per byte.
With DRAM, $a=0$ in every fold, so no finite $b/a$ exists.
Here $1.506$ ps per DRAM byte suffices to describe the timings
without implying that arithmetic is free. Omitting the cycle
predicts an $89.07\%$ slowdown for the register-join grid against
$90.33\%$ observed.

\paragraph{Before profiling.}
Fit $D_{\rm mem}\simeq kV$ separately for each of five implementations
on training orders by the same relative criterion. Substituting $kV$
gives $11.90\%$ timing error and 18 correct signs. The predicted
cycle slowdown falls to $43.21\%$. Each cycle grid schedule has
just one training example, a single dense block.

The DRAM fit misses the banded grid against the original signed
tree at 2,048 and 8,192. At 2,048 the grid uses fewer operations
and less DRAM traffic ($13.00$ versus $14.88$ GiB), yet takes
$30.27$ versus $23.54$ ms. No nonnegative price on those two
resources can rank the pair correctly. L2 traffic is higher for
the grid, $17.21$ versus $12.45$ GiB.

\clearpage
\subsection{Keeping the first projection on chip}\label{gpu:projection}

On the $q=16$, $L=2048$ cycle, keep $(t,m,u)=(16,3,4)$ and
all 64 paths. We can eliminate both accesses to the product array
of Section~\ref{gpu:traffic}, whose reads cost more than its writes.

\paragraph{Where the two sums meet.}
For fixed first four digits each initial test projection lies
in one row or column of the remaining $18\times18$ square.
Assign each of the $101\,885$ nonempty squares to one CUDA
thread block. Its 36 groups of 16 lanes each visit nine sites,
skipping pruned points. For each cycle rectangle retain the
unfinished diagonal in registers as in Section~\ref{gpu:reuse}.
Three padded planes hold the two singletons and completed diagonal
in $3\cdot18\cdot19\cdot16\cdot4=65\,664$ shared bytes. After
a barrier each group sums one row or column in the original signed
order. Close the first diagonal last. Each path forms each point
product once, with one writer per projected tile.

\paragraph{Logical cost.}
This eliminates $DRu^2$ global stores and $DEu^2$ reads.
Propagate addresses and signs through intermediate input rows
that merely copy or negate a tile, $h_A=2\,955\,488$ and
$h_B=2\,756\,584$ per block. All additions and nonunit scales remain.
\[
 V'_W=V_W-4u^2[D(R+E)+2(ah_A+bh_B)]
      =388\,282\,044\,416\ {\rm bytes}.
\]
Logical volume falls from $648.02$ to $361.62$ GiB with the same
$329\,936\,104\,704$ operations.

\paragraph{Matched comparisons.}
For the original two-seed runs we tuned on the first input
and retained both under Section~\ref{gpu:selected}. The final
comparisons below use fresh inputs. For this projection
all $48\cdot2048^2$ FP32 entries match the earlier grid bit for
bit on each seed.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Control & Control ms & Grid ms & GPU saved & Wins\\
\midrule
Earlier grid &1007.96&483.19&$52.07\%$&8/8\\
Fused signed, depth 8 &529.63&483.34&$8.76\%$&8/8\\
Direct paths &52.93&483.28&$-814.47\%$&0/8\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Test of the price.}
On separate calls under Section~\ref{gpu:dram}, the grid reads
$89.57$ GiB more than the fused tree and writes $125.08$ GiB
less. DRAM totals are $299.10$ and $334.61$ GiB respectively,
with $632.46$ GiB for the earlier grid. Omitting order 32,768
from the fit of Section~\ref{gpu:calibration} gives $1.51274$ ps
per DRAM byte. Given the counters this predicts $485.82$ and
$543.50$ ms, a $10.61\%$ saving against $8.30\%$ to $9.31\%$
measured. Direct paths remain faster.

\clearpage
\subsection{Reusing inputs across CUDA thread blocks}\label{gpu:tiling}

On the order-$32\,768$ cycle, write the four fixed digits of
Section~\ref{gpu:projection} as $(a_0,a_1,b_0,b_1)$. Each left
projection omits one $a_i$ and each right projection one $b_i$.
Partition each axis into six triples. For a fixed suffix each projected address takes
at most $3^3$ values over $3^4$ prefixes in a product of triples.
The other two prefixes along the omitted axis can reuse a tile.
Pruning can limit reuse and execution order affects
cache hits.

\paragraph{Schedule.}
Launch each of the $6^4$ groups of 81 thread blocks separately,
skipping $3\,091$ empty prefixes. Each active block caches 324
tuples of four input addresses in $5\,184$ additional shared bytes.
Group input rows by surviving digit. For recovery each test address
has two unordered prefix digit pairs. Intersect these sets over
each row's terms and group rows by a common pair. All $857\,206$
intersections are nonempty. Sixteen lanes sum each row in order.

In the final four passes store only the $51\,128$ intermediate
tiles with sixteen consumers. Compute each of the $833\,536$
private tiles at its sole use and write the final layout directly.
This removes $8\cdot48\cdot4^2(833\,536+512^2)$ bytes of global
references at fixed arithmetic cost.

\paragraph{Separate diagnostics.}
On the original two inputs, a repeat against the preceding
projection gave $356.91$ versus $483.80$ ms ($26.23\%$ saved).
Four instrumented calls per grid gave median input, product with
projection and recovery times of $(68.89,299.32,115.73)$ ms
before tiling and $(58.11,233.48,64.93)$ afterwards.
Logical volume fell $1.73\%$ from $361.62$ to $355.35$ GiB.
DRAM traffic fell $37.41\%$ from $297.94$ to $186.47$ GiB,
and L2 traffic from $364.33$ to $349.07$ GiB. The tree moved
$334.62$ and $286.15$ GiB respectively. Holding out this order
in Section~\ref{gpu:calibration}, the DRAM fit predicts $302.88$
ms. Adding L2 gives $367.38$ ms, $3.02\%$ above the original
$356.62$ ms, and predicts a $30.41\%$ saving over the tree.

\paragraph{Fresh inputs for both final schedules.}\label{gpu:fresh}
Freeze the carriers, depths and kernels before generating
seeds 64001--64003. Apply Section~\ref{gpu:selected} on identical
inputs separately against the fused tree and direct multiplication.
Reverse execution order in each adjacent pair of rounds. Run
the direct comparison first on the middle seed. We thus obtain
$3$ orders times $2$ controls times $3$ inputs times $4$ rounds,
or 72 paired rounds. The streams overlap across orders. No timing
here enters the traffic fit.

For the cycle each seed also permutes the three index sets,
preserving 32 blocks per factor, 64 paths and 48 output blocks.
On card 0 the tiled grid reproduced the preceding projection
bit for bit. It saved $25.97\%$ of operations against the
depth-eight tree and $69.99\%$ against direct paths.

\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Run & Control & Control ms & Grid ms & GPU saved & Wall saved & Wins\\
\midrule
Fresh & Tree & 529.72 & 355.58 & $32.88\%$ & $32.75\%$ & 12/12\\
      & Paths & 49.58 & 357.08 & $-618.97\%$ & $-620.12\%$ & 0/12\\
SSH & Tree & 529.75 & 355.50 & $32.90\%$ & $32.92\%$ & 12/12\\
    & Paths & 49.75 & 356.29 & $-617.05\%$ & $-615.22\%$ & 0/12\\
\bottomrule
\end{tabular}
\end{center}
The later SSH check repeated these 24 pairs with matching
output hashes. Peak relative Frobenius errors were
$4.11\cdot10^{-6}$ for the grid, $1.88\cdot10^{-5}$ for the
tree and $8.11\cdot10^{-7}$ for paths.

\clearpage
\subsection{Keeping dense leaf products on chip}\label{gpu:prefix}

In the banded sweep of Section~\ref{gpu:orders}, GPU savings
fell from $20.20\%$ at 16,384 to $7.99\%$ at 20,480 with similar
arithmetic savings. Point products grew from 2499.63 to 5028.96 ms,
other stages by a factor of $1.60$. Warps filled 64 of 64 slots at
$u=8$ but only 100 of 128 at $u=10$. Writing every product to
global memory also required rereading it for each incident test.

\paragraph{Preserve the circuit.}
Keep the $(t,m)=(32,5)$ grid, maps and first-digit bands.
For each four-digit prefix, warp $w<17$ owns columns $w,w+17$
of the remaining $34\times34$ square. Load adjacent pairs and
form each live product once, retaining the rounded first multiply
and the order of fused multiply-adds. Sign once. Sum columns in
registers in row order, then rows in column order through a shared
strip of $4h\cdot34u^2$ bytes, $(u,h)=(8,4)$ or $(10,6)$.

Each projection retains its ordered signed terms and initial
assignment. Eliminating $R=1\,517\,767\,301$ product stores and
$E=2\,948\,384\,968$ incident reads per leaf position saves
$4u^2(R+E)$ bytes, $36.92\%$ of logical FP32 traffic. Physical
traffic depends on cache hits.

Group each band's three free prefix digits into cubes of side
eight, truncating at boundaries. Each of three input addresses
omits one digit, hence takes at most $8^2$ values per suffix
over $8^3$ prefixes. Moving both output address lists with their
prefix permutes independent blocks and preserves every sum.

Two instrumented calls on the first tuning input gave median
product and projection times of $3201.16,1612.40,1276.36$ ms
at 16,384 and $6130.39,2641.86,2330.43$ ms at 20,480 (original,
fused, grouped). Output hashes agreed.

\paragraph{Fresh pairs.}
Apply Section~\ref{gpu:fresh} on cards 0 and 1 respectively,
swapped since tuning. Compare with the fused depth-eleven
tree and one cuBLAS call, using Section~\ref{gpu:pairs} for medians.

\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$n$ & Control & Ops saved & Control ms & Grid ms & GPU saved & Wall saved & Wins\\
\midrule
16,384 & Tree & $29.33\%$ & 4716.26 & 1844.58 & $60.88\%$ & $60.84\%$ & 12/12\\
 & cuBLAS & $78.66\%$ & 360.12 & 1843.19 & $-412.19\%$ & $-408.51\%$ & 0/12\\
20,480 & Tree & $28.36\%$ & 7659.33 & 3272.81 & $57.27\%$ & $57.26\%$ & 12/12\\
 & cuBLAS & $79.40\%$ & 759.46 & 3268.38 & $-330.28\%$ & $-329.97\%$ & 0/12\\
\bottomrule
\end{tabular}
\end{center}

Relative errors stayed below $5.63\cdot10^{-6}$ (grid),
$1.55\cdot10^{-4}$ (tree) and $2.30\cdot10^{-6}$ (cuBLAS).
The grid took $5.12$ and $4.30$ times the direct time. We
minimized tree arithmetic, leaving latency tuning open.
Excluded setup took 311 s for the shared plan before serialization
and 368 and 239 s for the concurrent grid builds.

\section{A grid with lower error and slow leaves}\label{gpu:grid}

To test Section~\ref{sec:weights}, vary $w$ with every address in
the six-coordinate grid of Section~\ref{sec:cycle} fixed. On an
RTX A6000, four one-dimensional passes per slot and a signed gather
feed batched FP32 cuBLAS leaves. A weighted reduction and transposed
digit maps recover the output. Here we materialize the point arrays
and weight them directly. Section~\ref{gpu:selected} times the routed
partial sums priced in Section~\ref{sec:compare}.

\paragraph{The four choices.}
Positive denotes the passive star with weights $(-(t+1),1,\ldots,1)$.
The reference is alternating signs for even $t$. For odd $t$ it uses
$(-2,1,1)$ followed by equally many positive and negative unit weights.
Heavy chooses $m=t-1$. Root chooses the admissible integer nearest
$\sqrt{t-1}$, breaking ties downwards. This simple rule preceded the
optimization of the leading constant. It gives $m=2,1,2,3,2,3$ in order
for $t=3,\ldots,8$.

\begin{center}
\begin{tabular}{rrr|rrrr|rr}
\toprule
$t$ & $k$ & $n$ & Positive & Reference & Heavy & Root & S1 & cuBLAS\\\midrule
3&128&2304&10.47&5.84&5.12&5.12&1.22&0.86\\
4&128&4096&15.81&7.26&7.48&7.32&1.62&1.14\\
5&64&3200&17.32&7.02&7.66&4.99&1.43&1.01\\
6&32&2304&19.83&7.59&8.20&5.20&1.22&0.86\\
7&32&3136&25.55&8.65&10.15&5.25&1.42&1.00\\
8&32&4096&32.87&11.37&12.22&5.84&1.62&1.15\\
\bottomrule
\end{tabular}

{\small Relative Frobenius errors in units of $10^{-6}$ on centered
Gaussian inputs. S1 is one level of conventional Strassen with
cuBLAS leaves. The last row takes the median over three input pairs.
The other rows each use one pair.}
\end{center}

At $t=8$ the model predicts a ratio $32.94/58.91=0.559$ between
Root and the reference. The observed ratio was $0.513$. At $t=4$
neither calculation gives a meaningful advantage. The choice
of weights has little effect on time.
\begin{center}
\begin{tabular}{rrr|rrrr}
\toprule
$t$&$k$&$n$&Reference&Root&S1&cuBLAS\\\midrule
4&128&4096&48.89&48.90&6.21&5.47\\
5&64&3200&35.54&35.53&3.42&2.72\\
7&32&3136&59.83&59.31&3.28&2.58\\
8&32&4096&120.98&121.37&6.21&5.47\\
\bottomrule
\end{tabular}

{\small Median CUDA event times in milliseconds, including both
input maps and reconstruction.}
\end{center}

At $t=8$ each of three point arrays holds $820\,325\cdot32^2$
floats, over three GiB. Each leaf performs only 64 operations per
output counting a multiply-add twice. Moving those arrays costs
more than the arithmetic saving.

Adding one to both Gaussian matrices at $t=8$ reversed the error
ordering, giving $0.76$ for the reference and $1.01$ for Root in
the same units. Scaling the two halves of the columns of $A$ by
$16$ and $1/16$ and the rows of $B$ reciprocally preserved the
exact product but raised the errors to $1.65\cdot10^{-3}$ and
$7.89\cdot10^{-4}$, respectively. Large unrelated terms meet
before the corresponding column and row are paired.

\section{What extra accuracy costs on the fast schedule}\label{sec:mean}

Can harmonic extension reduce the error of D2
(Section~\ref{gpu:crossover}) while retaining its speed advantage?
The two groups of ten indices in the order-20 tensor give us
two center potentials to adjust.

For ten equal spokes write $J=\one\one^\T$ and $\Pi=J/10$.
Harmonic extension to the center and copying the center voltage back
to all terminals is $\Pi$. The normalized current response is
$I-\Pi$. Let
\[
 D=\begin{pmatrix}2&0\\ a&1\end{pmatrix},\quad
 u=\binom{-1}{p},\quad v=\binom p1,\qquad
 H=(D\otimes I_{10})(I_{20}+c\,uv^\T\otimes J).
\]
Here $H$ is a change of basis. With leaf matrices of side $k$, use
$H\otimes I_k$. The second factor acts only on the two means.
Since $v^\T u=0$,
\[
 H^{-1}=(I_{20}-c\,uv^\T\otimes J)(D^{-1}\otimes I_{10}).
\]
For any inputs we have the exact algorithm
\begin{equation}\label{eq:sim}
 AB=H^{-1}\big[(HAH^{-1})(HBH^{-1})\big]H .
\end{equation}
The middle product uses D2 unchanged. This is an instance of
basis optimization for matrix multiplication \cite{dps,dps2,xie}.
The network supplies a low-dimensional family with a cheap inverse.

\paragraph{An example one can program.}
Take $p=1,c=1/16,a=1/8$. For two ten-vectors $x,y$ calculate
$s=\sum_i(x_i+y_i)/16$. The new pair is
\[
   x_i'=2(x_i-s),\qquad y_i'=y_i+s+(x_i-s)/8.
\]
The same $s$ serves all twenty outputs. For the inverse first apply
$D^{-1}$ to each pair, and then repeat the mean operation with
the sign reversed. Every constant in these two maps is dyadic.

\paragraph{Choosing the parameters.}
Write a term of the trilinear form $\tr(ABC)$ using its three
coefficient matrices $F_1,F_2,F_3$ with the Frobenius pairing.
The test input here is $C=Z^\T$. In all three slots the coefficient
becomes $H^\T F_i H^{-\T}$. We evaluate \eqref{eq:phi} exactly by
splitting each of the four ten-by-ten blocks into the four orthogonal
parts
\[
   \Pi F\Pi,\quad \Pi F(I-\Pi),\quad (I-\Pi)F\Pi,\quad
   (I-\Pi)F(I-\Pi).
\]
For each part store the $4\times4$ Gram matrix of the four blocks.
The two-dimensional matrices acting on the mean and its orthogonal
complement are $D(I_2+10cuv^\T)$ and $D$. If the left and right
matrices on one part are $L,R$, contract its Gram matrix in row-major
block order with $(LL^\T)\otimes(RR^\T)^{-1}$. This gives the
squared norm of that part. Equal triples of Gram records reduce
3,990 evaluations to 60 classes with multiplicities.

We searched $a=i/16$, $p=j/4$, $c=l/256$ with
$0\le i\le5,\ 0\le j\le8,\ 0\le l\le24$. The 1,350 comparisons use
integers with a common denominator per evaluation.
\begin{center}
\begin{tabular}{lrr}
\toprule
Change of coordinates&$\Phi$ (rounded)&$\sqrt{\Phi/\Phi_{\rm D2}}$\\\midrule
Identity&29,278,484&1.0000\\
$D$ alone, $a=0$&28,633,483&0.9889\\
$p=1,c=1/16,a=0$&14,228,830&0.6971\\
$p=1,c=1/16,a=1/8$&13,038,494&0.6673\\
Best in the box, $(i,j,l)=(2,5,13)$&12,990,309&0.6661\\
\bottomrule
\end{tabular}
\end{center}
The hardware tests use the penultimate row. We keep $p=1$ and a
single shift by four binary places. This choice sacrifices very
little in the model. We do not claim a global minimum for LITA.

\subsection{A timing comparison with all maps included}

The split implementation makes a row pass and a column pass over
each matrix. The fused implementation lets one group of 160 threads
own all twenty-by-twenty block positions at eight neighboring fine
coordinates. After the first pass it transposes those data through
shared memory. A barrier suffices before the second pass, and the
inverse can overwrite the answer in place. The two transformed
inputs still need two extra $n\times n$ buffers.

Each round times the three controls of Section~\ref{gpu:crossover}
and both transforms on the same new inputs.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$&cuBLAS&HS2&D2&Split&Fused\\\midrule
10,240&90.06&90.08&93.95&101.44&97.87\\
20,480&749.72&632.97&570.82&604.08&590.76\\
30,720&2590.50&2111.02&1779.62&1861.85&1831.25\\
\bottomrule
\end{tabular}

\smallskip
{\small Median GPU milliseconds. One input pair at each end, three in
the middle. Each input has five timed rounds.}
\end{center}

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$&cuBLAS&HS2&D2&Fused&Fused / D2\\\midrule
10,240&1.81&5.14&24.79&16.50&0.666\\
20,480&1.81&7.26&34.84&23.24&0.667\\
30,720&2.22&8.88&42.60&28.44&0.668\\
\bottomrule
\end{tabular}

\smallskip
{\small Median relative Frobenius errors in units of $10^{-6}$ and
their ratio. Split and fused returned identical error norms.}
\end{center}

At 20,480 the fused change costs 3.66\% over D2 and saves 6.69\%
against HS2 and 21.09\% against cuBLAS (medians of paired ratios).
At 30,720 the saving over cuBLAS reaches 29.33\%. The transform
removes about one third of D2's error. Both HS2 and cuBLAS remain
more accurate.

\paragraph{Does one input account for the win?}
At each seed take the median over its five paired rounds.
Positive numbers in the table mean time saved by the fused method.
\begin{center}\small
\begin{tabular}{@{}rrrcrr@{}}
\toprule
Order & Seed & vs.\ HS2 & Wins vs.\ HS2 & vs.\ D2 & Error / D2\\
\midrule
10,240 &95101 &$-8.60\%$ & $0/5$ & $-4.19\%$ & $0.666$\\
20,480 &94701 &$+6.98\%$ & $5/5$ & $-3.53\%$ & $0.667$\\
       &94702 &$+6.67\%$ & $5/5$ & $-3.52\%$ & $0.668$\\
       &94703 &$+6.58\%$ & $5/5$ & $-3.80\%$ & $0.667$\\
30,720 &95102 &$+13.58\%$& $5/5$ & $-2.92\%$ & $0.668$\\
\bottomrule
\end{tabular}
\end{center}
At 20,480 all fifteen paired rounds contributed to the pooled
medians. Fused saved $6.15\%$ to $7.77\%$ against HS2 and lost
$3.00\%$ to $4.13\%$ against D2. Only three pairs test input
variability.

\paragraph{An accuracy requirement can change the winner.}
Set a relative error ceiling of $3\cdot10^{-5}$, chosen
retrospectively. At 20,480 the fused errors ranged from
$2.3238\cdot10^{-5}$ to $2.3270\cdot10^{-5}$ and the smallest
D2 error exceeded $3.482\cdot10^{-5}$. Throughout the interval
of ceilings between $2.327\cdot10^{-5}$ and $3.482\cdot10^{-5}$,
fused led the four eligible methods on both clocks in all fifteen
rounds. At the stated ceiling it also led in all five rounds on
one input at 30,720. At 10,240 cuBLAS and HS2 remain faster.
Accepting D2's error at the larger orders saves time and two buffers.

\paragraph{Checking the choice on two other inputs.}
Return to the two-method trials of Section~\ref{gpu:pairs}
at 20,480. With seeds 20261222 and 20261223, the original and
fused circuits used the same input bytes and the same HS2
control in separate sessions. The change reduced relative error
by 33.33\% and 33.24\%. Both original errors exceeded the
ceiling. The fused and HS2 errors were below
$2.326\cdot10^{-5}$ and $7.257\cdot10^{-6}$ respectively.
The fused program saved a paired median 41.81 ms over HS2 and
needed 3.125 GiB for the two transformed inputs. The paired
experiment measures the advantage over HS2. The five-method
experiment measures the cost over D2 directly.

\section{When the input distribution changes}\label{sec:stress}

At 10,240, D2's relative error was $2.48\cdot10^{-5}$ on centered
Gaussian entries and $3.37\cdot10^{-5}$ on a separate draw shifted
by one. The mean change raised the latter to $3.87\cdot10^{-5}$.
The mean is now part of the signal.

Two remedies preserve the exact product. First split the inner
dimension in half. For each half $h$ let $a_h,b_h$ be the Frobenius
norms of the corresponding columns of $A$ and rows of $B$. The energy
\[
                 a_h^2 d_h^2 + b_h^2 d_h^{-2}
\]
is minimized at $d_h=\sqrt{b_h/a_h}$ when both norms are positive.
Use the nearest power of two in log scale, limiting the exponent
to $[-30,30]$ and choosing one for a zero norm. Multiply the columns
by $d_h$ and divide the rows by it. This is a block version of inside
scaling \cite{ballard}. Norms are accumulated in double precision
on the device. The two reductions and the scaling are timed.

Second, for independent diagonal sign matrices $R,S,T$, compute
$(RAS)(SBT)$ and undo $R,T$ on the output. The shared signs in
$S$ introduce a correlation.

\begin{proposition}
For fixed inputs and any pair of real coefficient arrays $U,V$ let
$X=U\odot A$, $Y=V\odot B$, $M=X^\T X$ and $N=YY^\T$.
For independent uniform signs the expected square of the product
of the two signed linear forms is
\[
 \mathbb E\big[\langle U,RAS\rangle^2\langle V,SBT\rangle^2\big]
 =\tr M\tr N+2\sum_{i\ne j}M_{ij}N_{ij}
 \ \le\ 3\tr M\tr N .
\]
\end{proposition}
\begin{proof}
Condition on the diagonal $s$ of $S$. Averaging the outer signs gives
$(s^\T Ms)(s^\T Ns)$. Only even multiplicities survive on expanding
the four signs. The bound follows by Cauchy--Schwarz and
$\norm M\le\tr M$ for a positive semidefinite matrix.
\end{proof}

With independent point noise, weight each bound by
$v\norm{W_p}^2$ and sum to bound expected squared error for fixed
inputs. This excludes underflow, overflow and transform errors.
A single sign draw may still increase error.

\paragraph{Matched controls.}
On the opposed-scale pair at 10,240, the same two norm reductions
and scalings cut errors (units of $10^{-6}$) from 2086.5 to 16.56
for fused, 4050.2 to 24.75 for D2 and 569.7 to 5.14 for HS2.
Direct cuBLAS gave 1.81. Inner scaling accounts for most of the
gain. The mean change removes another third of balanced D2's error.

\paragraph{Nonzero means.}
On three shifted pairs at 10,240, signs lowered the median error
of the balanced mean change from 38.70 to 1.17 at 101.29 ms
against 90.74 ms for cuBLAS. The next comparison omits balancing.
The fast methods share three sign vectors per order, with one input
pair and six timed rounds.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
&\multicolumn{2}{c}{Order 10,240}&\multicolumn{2}{c}{Order 20,480}\\
&Error $\times10^6$&ms&Error $\times10^6$&ms\\\midrule
Direct cuBLAS&1.561&89.08&1.105&736.15\\
HS2 with signs&0.769&93.06&1.089&645.19\\
D2 with signs&1.858&97.11&2.566&584.50\\
D2 with signs and mean change&1.164&99.21&1.605&588.51\\
\bottomrule
\end{tabular}
\end{center}
At 20,480 the mean change reduced signed D2's error by 37.4\%
for 0.78\% more time in paired trials. With signs folded into
loads and stores, it took 8.88\% less time than the more accurate
signed HS2. The benefit depends on the input law. On a further
centered pair at 20,480 with norm reductions, signed and unsigned
changes gave 23.21 and 23.23.

\section{Protocol for the grid and accuracy experiments}\label{sec:protocol}

Sections~\ref{gpu:grid}--\ref{sec:stress} use a separate set of
38 CUDA records covering 28 input pairs and 1,250 timed products in
220 rounds, excluding warm-ups and validation. Each process used one
of two RTX A6000s on a shared Ubuntu host. The cards could run
concurrently, with one timed method per GPU. Each call took the
original resident row-major FP32 matrices through all data-dependent
maps to an ordinary output with TF32 disabled. Both clocks excluded
compilation, plan construction, input generation and the reference.
We drew signs once per input pair before timing.

The driver generated 128-row panels using NumPy's default generator
and standard normal single-precision samples. The integer checks
use independent entries uniform in $\{-1,0,1\}$. A full FP64
cuBLAS reference was formed in panels of at most 1,024 rows on
the GPU. After the checked call on a NaN-filled destination we ran
one more warm-up. A post-timing check had to reproduce both errors
of Section~\ref{gpu:pairs} exactly. Nonfinite results fail the run.
We retain large finite stress errors.

Shuffle all rotations of a random method order for each group of
rounds. Each method occupies each position once. The default-stream events, synchronized wall clock and paired
savings follow Section~\ref{gpu:pairs}.

\begin{center}
\begin{tabular}{llrr}
\toprule
Experiment & Input seeds & GPU & Rounds per pair\\\midrule
Six labels & 5301--5315 &1&6\\
Two-pass parameter comparison &94701--94706&0&5 or 10\\
Fused, order 10,240 &95101&1&5\\
Fused, order 20,480 &94701--94703&0&5\\
Fused, order 30,720 &95102&1&5\\
Sign and balance tests &94704--94706&0&6\\
Sign and balance tests &96441--96443, 94707--94708&1&6\\
Balance controls &94705, 96441&0&5\\
Sign controls &94706, 96443&0&6\\
\bottomrule
\end{tabular}
\end{center}
At 20,480 the two-pass and fused trials share three inputs but
have separate timings. D2 and HS2 share buffers. The basis change
adds $8n^2$ bytes for two FP32 inputs. CuPy pool limits were 18 GiB
for six labels and 9, 24 and 41 GiB for increasing large orders,
with at least 3 GiB free beyond each limit at entry. At 30,720
the pool peaked at 38.85 GiB including reference and competitors.
Each process used low CPU priority, a 1.5 GiB host memory limit,
no swap and single-threaded host BLAS.

We used Python 3.12, NumPy 2.4.4, CuPy 14.3.0, cuBLAS 12.9.2 and
driver 580.196.07. The records include both clocks, seeds and input
digests. Offline, \code{verify.py} regenerates the mathematical tables and CUDA
plans and checks source digests, input agreement, memory limits,
round balance and comparisons.

\section{What we can recover}\label{inv:summary}

For the opening example of dimensions $28,24,32$, the transfer
equations and traces recover three classes of size two per layer
and their incidences under the independent-entry promise
(Section~\ref{str:examples}). Fourteen paths account for
$14\cdot2^3=112$ scalar paths. Unobserved coordinates remain invisible.

Minimum mass locates the patch on rows and inner indices $1,2$
and columns $2,3$. Seven gates there and six remaining paths give
thirteen products, optimal for the packing of Section~\ref{cir:tile}
and an upper bound on outer bilinear rank. Section~\ref{gpu:pairs}
isolates the saving over paths with the same mask.

The selected weighted grids beat fused Strassen in 36 of 36
fresh pairs at the arithmetic-minimizing depths. They lost
all 36 pairs against direct cuBLAS or direct paths despite
using fewer operations (Sections~\ref{gpu:tiling}
and~\ref{gpu:prefix}). Theorems~\ref{thm:weightedstop} and
\ref{thm:shared} concern arithmetic. Reuse, memory traffic
and the efficiency of the leaves affect elapsed time.

At dense order three the simplex gives 25 products and the informed
dictionary of Section~\ref{cir:lp} recovers 23. How can we locate a
shortest formula without prescribing directions? The full ball field
identifies overlapping atoms, yet the logarithmic profile can keep the
rank threshold and lose every direction (Sections~\ref{scan:inverse}
and~\ref{scan:amoeba}). How stable are the transfer algebras and
scan moments under noise near a change in rank?

\subsection*{Reproducing the checks}
\begingroup\raggedright\small
In \code{matrix-multiplication/networks/} use Python 3.11 or later
and fresh output paths. The first command checks the archive
offline. The second regenerates all 18 inputs with NumPy on the
intended CUDA host. Library versions alone do not guarantee
identical streams across platforms.\par\smallskip
\code{python3 -B -S t-two-repro.pyz verify --output tables}\\
\code{python3 -B t-two-repro.pyz inputs}\\
\code{python3 -B t-two-repro.pyz cuda --suite confirm --output live}\\
\code{python3 -B t-two-repro.pyz cuda --suite tiled --output fresh}\\
\code{python3 -B t-two-repro.pyz metal --output m5}\\
\code{python3 -B t-two-repro.pyz cuda --output pairs}
\par\smallskip
Read \code{tables/latest-hs2.csv} for Section~\ref{gpu:pairs}.
For Sections~\ref{gpu:tiling}--\ref{gpu:prefix} compare
\code{confirm.csv}, \code{confirm-seeds.csv} and
\code{confirm-rounds.csv} under \code{tables/selected/} and
\code{live/}. The later cycle repeat is in \code{tables/confirm-ssh/}.
For SSH append \code{--ssh user@host --remote-dir t-two}.
Timing needs NumPy and either CuPy or macOS developer tools.
Add \code{--suite masks} to the last two commands for the masks.
\par\smallskip
\begin{minipage}{\linewidth}
For a separate CUPTI profile on the same card, run this as one command.
Use \code{--card} if needed.\par
\code{python3 bridge/selected-grids.pyz --run tiled-traffic}\\
\hspace*{1em}\code{--events fresh/tiled-events.json --output counters}
\end{minipage}
\par\smallskip
For the earlier stage checks use \code{--run prefix} or \code{--run projection}. Other choices
include \code{dense}, \code{single},
\code{cycle}, \code{m5}, \code{joins}, \code{joins-cycle},
\code{m5-shuffle}, \code{sweep} and \code{traffic}.
\par\medskip
\textbf{Further checks in the source tree.}
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item In \code{networks/} run \code{check_structure.py} (SymPy),
\code{structured_cubes.py} and \code{measurement_inverse.py} for
basis changes, both masks through order nine and 48 shuffled lists.
\code{order_three_cubature.py} checks restricted ranks.
\code{order_three_dictionary.py} checks the integer certificate.
Add \code{--discover} for the LP (SciPy). Use \code{scan_inverse.py}
for the 27-atom test.
\item Check the 38 accuracy records with \code{verify.py}, the 424
original pairs with \code{pair_report.py}, the masks with
\code{check_masked_pairs.py}, the 200 repeats with
\code{repeat-hs2/check_repeat.py} and the three-way replay with
\code{check_cuda_replay.py}. For Section~\ref{sec:through} and
Theorem~\ref{thm:weightedstop} use \code{hexagon_bounds.py} and
\code{weighted_bound.py}. Run \code{orders/report.py} for all orders.
\item Check packing and coefficients with \code{mask_tradeoffs.py},
the triangle identity with \code{triangle.py}, and the measurements
with \code{check_blocks.py}, \code{confirm_thirteen.py},
\code{band_cuda.py} and \code{triangle_cuda.py}. Use
\code{m5_trials.py --check} for the Metal block plans.
\item For sparse timing and arithmetic use \code{locality/audit.py},
\code{sparse/compact/audit.py} and, in \code{sparse/},
\code{check_variants.py}, \code{depths.py}, \code{rank_certificate.py},
\code{degree_two.py}, \code{csr_series.py}, \code{weighted_cycle.py}
and \code{shared_bound.py}. In \code{bridge/} run \code{audit_masks.py},
\code{verify.py} and \code{grid/replay.py} for the selected circuits.
\item For the block sweep use \code{structured_metal.py} and
\code{m5_trials.py --large} on Metal or \code{structured_cuda.py}
on CUDA. Give \code{--output} a fresh JSON path. For extensions
use the \code{band} and \code{triangle} drivers or
\code{confirm_thirteen.py} with \code{--device M5} or \code{--device A6000}.
\end{itemize}
\endgroup
\end{document}